\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,graphicx,mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\graphicspath{{../figures/}{figures/}}

\hypersetup{
  pdftitle={Effective and Quantitative Shafarevich Bounds for K3, Enriques, Hyperkahler, and Two-Quadric Varieties},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\AAf}{\mathbb{A}_f}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}

\newcommand{\cH}{\mathcal{H}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\sF}{\mathscr{F}}
\newcommand{\sS}{\mathscr{S}}
\newcommand{\sfM}{\mathsf{M}}
\newcommand{\fm}{\mathfrak{m}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\fa}{\mathfrak{a}}
\newcommand{\fb}{\mathfrak{b}}
\newcommand{\fM}{\mathfrak{M}}
\newcommand{\fso}{\mathfrak{so}}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Isom}{Isom}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\GSp}{GSp}
\DeclareMathOperator{\GSpin}{GSpin}
\DeclareMathOperator{\Spin}{Spin}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\Orth}{O}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Num}{Num}
\DeclareMathOperator{\NS}{NS}
\DeclareMathOperator{\Nef}{Nef}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Trd}{Trd}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\Disc}{Disc}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\charac}{char}
\DeclareMathOperator{\divis}{div}
\DeclareMathOperator{\Mon}{Mon}
\DeclareMathOperator{\KS}{KS}
\DeclareMathOperator{\Sh}{Sh}

\DeclareMathOperator{\ack}{ack}
\DeclareMathOperator{\Kum}{Kum}
\DeclareMathOperator{\et}{\text{\'et}}

\title[Effective Geometric Shafarevich Bounds]{Effective and Quantitative Shafarevich Bounds for K3, Enriques, Hyperk\"ahler, and Two-Quadric Varieties}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize First version: December 9, 2026. This version: December 10, 2026.
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Building on the announced 2026 effective height and sharp Szpiro theorems of Alp\"oge and an anonymous collaborator, together with the effective abelian Shafarevich bounds of a companion paper, we prove explicit quantitative Shafarevich counts---together with effective Kuga--Satake, quasi-polarization, or cross-ratio and defining-equation bounds---for four major families of higher-dimensional varieties over arbitrary number fields: primitively (quasi-)polarized K3 surfaces of arbitrary degree, unpolarized Enriques surfaces, polarized hyperk\"ahler varieties of Hilbert-scheme-of-K3 and generalized Kummer type in every even dimension at least four, and Fano smooth complete intersections of two quadrics in every dimension at least two. Three self-contained geometric mechanisms drive these bounds: a height-independent double-sphere-packing Kuga--Satake fiber bound eliminating all non-explicit moduli degrees, a uniform Galois-invariant quasi-polarization bound for Enriques surfaces over any characteristic-zero field, and a characteristic-zero cyclotomic spinor-norm Kuga--Satake descent requiring no integral extension of the hyperk\"ahler period map.
\end{abstract}

\section{Introduction}\label{sec:intro}

We establish explicit quantitative Shafarevich counts, together with effective Kuga--Satake, quasi-polarization, or cross-ratio and defining-equation bounds, over arbitrary number fields for four classes of varieties outside smooth hypersurfaces and varieties of general type: primitively (quasi-)polarized K3 surfaces of degree $2d$ (Theorem~\ref{thm:k3}), \emph{unpolarized} Enriques surfaces (Theorem~\ref{thm:enriques}), polarized hyperk\"ahler varieties of $K3^{[n]}$- and $\Kum_n$-type in every dimension $2n \ge 4$ (Theorem~\ref{thm:hk}), and Fano smooth intersections of two quadrics $V(Q_1, Q_2) \subset \PP^{n+2}_K$ in every dimension $n \ge 2$ (Theorem~\ref{thm:two-quadrics}). These arithmetic bounds build on the announced 2026 effective abelian height and sharp Szpiro theorems of Alp\"oge and an anonymous collaborator~\cite{Alp26} (posted on December~7, 2026 as formal Lean~4 theorem statements; only the formal statements have been released, and the proofs are not yet public or peer-reviewed), together with the effective abelian Shafarevich bounds of our companion paper~\cite{Goe26a}; our three geometric mechanisms below are proved independently.

Since Shafarevich formulated his finiteness conjecture at the 1962 Stockholm ICM~\cite{Sha63} and Faltings proved it for abelian varieties~\cite{Fal83}, extending finiteness to higher-dimensional varieties with trivial or anti-ample canonical bundle has been a major program in arithmetic geometry. Qualitative finiteness was proved for polarized K3 surfaces by Andr\'e~\cite{And96}, for unpolarized K3 surfaces by She~\cite{She17} and Takamatsu~\cite{Tak20}, for unpolarized Enriques surfaces by Takamatsu~\cite{Tak21}, for polarized and unpolarized hyperk\"ahler varieties of fixed deformation type by Andr\'e~\cite{And96} (modulo Global Torelli) and Fu, Li, Takamatsu, and Zou~\cite{FLTZ26}, and for smooth complete intersections of two quadrics by Javanpeykar and Loughran~\cite{JL17}. Yet every one of these theorems remained purely qualitative: for K3, Enriques, and hyperk\"ahler varieties, both the reliance on Faltings's non-effective abelian finiteness and the lack of explicit Kuga--Satake fiber or moduli-degree bounds blocked any effective height estimate or explicit count (cf.~\cite[Chapter~17]{Huy16} and~\cite{FLTZ26}); for Enriques surfaces, no effective bound was known for the degree of a Galois-invariant quasi-polarization; and for smooth intersections of two quadrics, while classical $S$-unit theory yields exponential-in-conductor cross-ratio height bounds~\cite{GY06} and splitting-field solution counts~\cite{Eve84}, linear-in-logarithmic-conductor cross-ratio height bounds, descended defining-equation height bounds over $K$, and explicit $K$-isomorphism Shafarevich counts remained open.

\begin{figure}[t]
  \centering
  \includegraphics[width=1.00\textwidth]{fig1_bc_before_after.pdf}
  \caption{Effective arithmetic height bounds as a function of the normalized bad-reduction log-conductor $\cN_{K,S} := 1 + (\log|\Delta_K| + \sum_{v \in S} \log Nv)/D \ge 1$ across our four geometric families (schematic vertical scale, plotted from exact exponential and linear functional forms; the enlarged prime sets $S_{2\ell_0 d}$, $S_{\KS}$, and $S_0 = S_2$ shift $\cN_{K,S}$ by an explicit additive $O(1)$ term depending on $(d, n, \tau)$, while the Enriques K3 double-cover set $S_c$ satisfies $\cN_{K, S_c} \le \frac{3}{2}\cN_{K, S} + 2\log 2$). \textbf{Left (Before):} prior work yielded qualitative finiteness only for K3, Enriques, and hyperk\"ahler varieties~\cite{And96,She17,Tak20,Tak21,FLTZ26}, with no explicit Kuga--Satake height, fiber, Enriques polarization-degree, or Shafarevich count bound in $\cN_{K,S}$; for smooth $(2,2)$ Fano intersections, qualitative finiteness~\cite{JL17} and $S$-unit theory yielded exponential-in-$\cN_{K,S_0}$ cross-ratio height bounds~\cite{GY06} and splitting-field counts~\cite{Eve84} without descended $K$-equations or $K$-isomorphism counts. \textbf{Right (After):} Theorems~\ref{thm:k3}--\ref{thm:two-quadrics} establish explicit linear-in-$\cN_{K,S}$ height bounds---Kuga--Satake heights $h_F(\KS^+)$ for polarized K3 surfaces (Theorem~\ref{thm:k3}), for the canonical K3 double covers of unpolarized Enriques surfaces (cover quasi-polarization degree $2d' \le 2D_{\mathrm{Enr}}$, implied by Theorem~\ref{thm:k3}(1) and Proposition~\ref{prop:enr-qpol} over $S_c$), and for polarized hyperk\"ahler varieties (slope $g_\Lambda + 2$ via characteristic-$0$ descent, Theorem~\ref{thm:hk}), plus exact slope-$7/2$ cross-ratio heights collapsing the exponential $S$-unit bound for $(2,2)$ intersections (Theorem~\ref{thm:two-quadrics})---together with explicit quantitative Shafarevich counts over $K$ (powered, in the K3, Enriques, and hyperk\"ahler cases, by the height-independent Kuga--Satake fiber bound $N_{\KS}$, Theorem~\ref{thm:dsp}).}
  \label{fig:before-after-B}
\end{figure}

Overcoming these obstructions requires three self-contained geometric mechanisms, each proved entirely independently of~\cite{Alp26} and~\cite{Goe26a} (see Figure~\ref{fig:pipeline-B} for all self-contained intermediate results):
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
  \item \emph{Height-independent double-sphere-packing fiber bound (Theorem~\ref{thm:dsp}):} Working directly in Madapusi Pera's signature-$(m, 2)$ Clifford convention~\cite{MP15,MP16}, we pack both right-$C^+(L)$ embeddings in $\End(A^+)$ (in the Rosati metric) and the scaled $\Spin^+(L_\RR)$-invariant projector $M_L \pi_0 \in \End_{\mathrm{Hodge}}(\End_\ZZ(H_1(A^+, \ZZ)))$ (in the Weil--Frobenius metric) on any fixed complex polarized abelian variety $(A^+, \mu)$. This bounds the $\Orth^+(L)$-fiber of the Kuga--Satake map by an explicit constant $N_{\KS}(L, \alpha)$ independent of height, eliminating every non-explicit moduli-degree and period-matrix estimate across K3 surfaces ($m = 19$), $K3^{[n]}$-type varieties ($m = 20$), and $\Kum_n$-type varieties ($m = 4$).
  \item \emph{Uniform Galois-invariant Enriques quasi-polarization (Proposition~\ref{prop:enr-qpol}):} On the hyperbolic numerical lattice $E_{10}$, naive Galois averaging of a low-degree geometric polarization fails because cross-terms $H \cdot g(H)$ can be arbitrarily large. Combining Minkowski's convex body theorem on the Galois-fixed sublattice $E_{10}^{G_X}$ with Vinberg's hyperbolic reflection chamber theory, we prove that every Enriques surface over \emph{any} field of characteristic~$0$ admits a primitive $G_K$-invariant big-and-nef numerical class of self-intersection at most an explicit absolute constant $D_{\mathrm{Enr}}$. Paired with a Minkowski ideal-class realization of the canonical \'etale K3 double cover directly over $K$, this eliminates all Hilbert-class-field degree inflation.
  \item \emph{Characteristic-zero cyclotomic spinor-norm descent (Lemma~\ref{lem:hk-ks}):} Because the hyperk\"ahler period map is not known to extend integrally to all primes of good reduction~\cite[Remark~5.10]{FLTZ26}, we prove an explicit $p$-adic spin-logarithm congruence containment (Lemma~\ref{lem:spin-cong}) and combine Deligne's reciprocity law over $\QQ(\zeta_{\ell_0})$, smooth and proper base change, and the N\'eron--Ogg--Shafarevich criterion to construct the exact polarized even-Clifford Kuga--Satake variety $(A, \mu_\alpha)$ over an explicit Galois extension $L_0/K$ with zero isogeny gap.
\end{enumerate}
For Fano smooth complete intersections of two quadrics $V(Q_1, Q_2) \subset \PP^{n+2}_K$, we combine Reid's simultaneous diagonalization~\cite{Rei72}, Legendre elliptic curves with the sharp Szpiro inequality of~\cite{Alp26}, Vaaler's effective Cassels bound~\cite{Vaa87} for ternary quadratic forms, and an explicit $2$-Selmer height construction via Minkowski's Second Theorem to obtain bounded-height defining equations over both the discriminant splitting field and $K$ itself. Figure~\ref{fig:before-after-B} and Table~\ref{tab:comparison-B} summarize the before-and-after picture.

\begin{table}[t]
  \centering
  \caption{Best prior results versus the theorems proved in this paper.}
  \label{tab:comparison-B}
  \small
  \renewcommand{\arraystretch}{1.18}
  \begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.37\textwidth}@{}}
    \toprule
    \textbf{Problem} & \textbf{Before (Prior Literature \&~\cite{Alp26,Goe26a})} & \textbf{After (This Paper)} \\
    \midrule
    Kuga--Satake fiber count (signature $(m,2)$) &
    Finiteness of geometric fibers via moduli degrees or arithmetic quotients~\cite{And96,MP15,MP16}; no explicit height-independent bound. &
    Explicit height-independent fiber bound $N_{\KS}(L,\alpha)$ via double sphere packing of Clifford actions and Spin projectors (Theorem~\ref{thm:dsp}). \\
    \addlinespace[3pt]
    Polarized / quasi-polarized K3 Shafarevich (degree $2d$) &
    Qualitative finiteness~\cite{And96,She17,Tak20}; integral Kuga--Satake models~\cite{MP15,MP16}; effective abelian Shafarevich~\cite{Alp26,Goe26a}. &
    Explicit Kuga--Satake Faltings height bound $\Psi_{\mathrm{K3}}(d,D)\cN_{K,S}$ and explicit count $\exp(\Phi_{\mathrm{K3}}(d,D)\cN_{K,S})$ (Theorem~\ref{thm:k3}). \\
    \addlinespace[3pt]
    Unpolarized Enriques Shafarevich &
    Qualitative finiteness~\cite{Tak21}; no effective bound on minimal $G_K$-invariant quasi-polarization degree. &
    Absolute bound $D_{\mathrm{Enr}}$ for a $G_K$-invariant big-and-nef numerical class (Proposition~\ref{prop:enr-qpol}) and explicit count $\exp(\Phi_{\mathrm{Enr}}(D)\cN_{K,S})$ (Theorem~\ref{thm:enriques}). \\
    \addlinespace[3pt]
    Polarized hyperk\"ahler Shafarevich ($K3^{[n]}$, $\Kum_n$, $2n \ge 4$) &
    Qualitative finiteness~\cite{And96,FLTZ26}; period map not known to extend integrally~\cite{FLTZ26}; effective abelian Shafarevich~\cite{Alp26,Goe26a}. &
    Char-$0$ cyclotomic spinor-norm descent (Lemma~\ref{lem:hk-ks}), explicit Kuga--Satake height bound, and explicit Shafarevich count (Theorem~\ref{thm:hk}). \\
    \addlinespace[3pt]
    Fano smooth $(2,2)$ intersections ($n \ge 2$) &
    Qualitative finiteness via discriminant $S$-unit equations~\cite{JL17}; exponential-in-conductor $S$-unit cross-ratio height bounds~\cite{GY06} and splitting-field solution counts~\cite{Eve84}; sharp Szpiro $j$-height inequality~\cite{Alp26}. &
    Explicit linear-in-$\cN_{K,S_0}$ cross-ratio bound, explicit defining-equation height bounds over $L_{\mathrm{split}}$ and $K$, and explicit $K$-isomorphism count (Theorem~\ref{thm:two-quadrics}). \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Notation and Main Theorems}\label{subsec:statements}

Throughout this paper, let $K \subset \overline{\QQ}$ be a number field of degree $D := [K:\QQ]$ and discriminant $\Delta_K := \disc(K/\QQ)$, let $M_K^0$ denote the set of finite places (nonzero prime ideals of $\cO_K$) of $K$, and let $S \subset M_K^0$ be a finite subset. For $v \in M_K^0$, write $Nv := |\cO_K/v|$ for its absolute norm. Following~\cite{Goe26a}, define the \emph{normalized logarithmic conductor} of $(K, S)$ by
\begin{equation}\label{eq:NKS-def}
  \cN_{K, S} := 1 + \frac{\log|\Delta_K| + \sum_{v \in S} \log Nv}{D} \ge 1.
\end{equation}
For any positive integer $m$, write $S_m := S \cup \{v \in M_K^0 : v \mid m\}$. Since $\prod_{v \mid p} Nv \le p^D$ for every rational prime $p$, summing over prime divisors of $m$ gives
\begin{equation}\label{eq:Sm-shift}
  \sum_{v \in S_m \setminus S} \log Nv \le D \sum_{p \mid m} \log p \le D \log m,
  \qquad\text{hence}\qquad
  \cN_{K, S_m} \le \cN_{K, S} + \log m.
\end{equation}
Recall Minkowski's explicit upper bound~\cite{Min87,Ser07}
\[
  B_{\mathrm{Mink}}(r) := \prod_{p \le r + 1} p^{\sum_{k \ge 0} \lfloor r / (p^k(p-1)) \rfloor}
\]
on the order of any finite subgroup of $\GL_r(\ZZ)$, together with the fact that $\ker(\GL_r(\ZZ) \to \GL_r(\FF_3))$ is torsion-free (so $B_{\mathrm{Mink}}(r) \le |\GL_r(\FF_3)| < 3^{r^2}$). Let $\ack : \NN \times \NN \to \NN$ denote the two-argument Ackermann function of~\cite{Alp26} (strictly increasing in both arguments), and write $C_{\mathrm{Ht}}(g, k, D) := \ack(28, g + k + D + 5)$ and $C_{\mathrm{Szp}}(d', m_0) := 7 \cdot 2^{2^{(d'+3)!^{160}(36m_0+42)^2}} + 72$ for the prior constants recalled in Section~\ref{subsec:prior}. For a polarized abelian variety $A$ over a number field, $h_F(A)$ denotes its Deligne-normalized stable Faltings height (Section~\ref{subsec:companion}), and $\cN_{\mathrm{fld}}^{\mathrm{mon}}(D, \cN, M)$ and $\cB_{\mathrm{pol}}(g, D, d, \cN)$ denote the explicit number-field and polarized abelian Shafarevich bounds of~\cite{Goe26a} recalled in Section~\ref{subsec:companion}.

Following Rizov~\cite{Riz06} and Madapusi Pera~\cite[\S 2.1]{MP15}, a \emph{K3 surface} over $K$ is a smooth, proper, geometrically integral surface $X/K$ with $\omega_{X/K} \cong \cO_X$ and $H^1(X, \cO_X) = 0$; a \emph{primitive quasi-polarization} (resp.\ \emph{primitive polarization}) of degree $2d$ ($d \in \ZZ_{\ge 1}$) on $X/K$ is a section $\xi \in \underline{\Pic}_{X/K}(K) = \Pic(X_{\overline{K}})^{G_K}$ whose base change to $\overline{K}$ is primitive in $\Pic(X_{\overline{K}})$, big and nef (resp.\ ample), and satisfies $\xi^2 = 2d$. Two pairs $(X, \xi)$ and $(X', \xi')$ over $K$ are \emph{$K$-isomorphic} if there is a $K$-isomorphism $f : X \xrightarrow{\sim} X'$ with $f^*\xi' = \xi$ in $\underline{\Pic}_{X/K}(K)$. A smooth projective surface $X/K$ (K3 or Enriques) has \emph{good reduction outside $S$} if for every $v \notin S$, $X_{K_v}$ extends to a smooth proper algebraic space $\cX_v \to \Spec \cO_{K,v}$.

\begin{theorem}[Effective and quantitative Shafarevich for polarized and quasi-polarized K3 surfaces]\label{thm:k3}
There exist explicitly computable functions $\Psi_{\mathrm{K3}}(d, D)$ and $\Phi_{\mathrm{K3}}(d, D)$ of $(d, D) \in \ZZ_{\ge 1}^2$ such that for every number field $K$ of degree $D = [K:\QQ]$, every finite set $S \subset M_K^0$, and every integer $d \ge 1$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
  \item \emph{(Effective Kuga--Satake height bound.)} For every primitively (quasi-)polarized K3 surface $(X, \xi)/K$ of degree $2d$ with good reduction outside $S$, the even Kuga--Satake abelian variety $A^+ = \KS^+(X, \xi)$ of dimension $2^{19}$ (defined over an explicit extension $L_1/K$ of degree $[L_1:K] \le 2(\ell_0 - 1)(128\,\ell_0 d^2)^{441}$ unramified outside $S_{2\ell_0 d}$, where $\ell_0 \le 2d + 3$ is the smallest odd prime not dividing $2d$) satisfies
  \[
    h_F(A^+) \le \Psi_{\mathrm{K3}}(d, D) \cdot \cN_{K, S}.
  \]
  \item \emph{(Explicit quantitative Shafarevich count.)} The number of $K$-isomorphism classes of primitively (quasi-)polarized K3 surfaces $(X, \xi)/K$ of degree $2d$ with good reduction outside $S$ satisfies
  \begin{align*}
    \#\bigl\{(X, \xi)/K &\text{ primitively (quasi-)polarized K3},\ \xi^2 = 2d,\ \text{good outside } S\bigr\}/\!\cong_K \\
    &\le \exp\!\bigl(\Phi_{\mathrm{K3}}(d, D) \cdot \cN_{K, S}\bigr).
  \end{align*}
\end{enumerate}
\end{theorem}

Next we remove the polarization hypothesis for Enriques surfaces. Recall that an \emph{Enriques surface} over $K$ is a smooth, proper, geometrically integral surface $X/K$ with $H^1(X, \cO_X) = 0$, $\omega_{X/K} \not\cong \cO_X$, and $\omega_{X/K}^{\otimes 2} \cong \cO_X$; its canonical \'etale double cover $\widetilde{X} \to X$ is a K3 surface. Combining our uniform $G_K$-invariant quasi-polarization bound (Proposition~\ref{prop:enr-qpol}) with Minkowski ideal-class descent of $\widetilde{X}$ directly over $K$ transfers Theorem~\ref{thm:k3} into an unpolarized Shafarevich count.

\begin{theorem}[Effective and quantitative Shafarevich for unpolarized Enriques surfaces]\label{thm:enriques}
There exists an explicitly computable function $\Phi_{\mathrm{Enr}}(D)$ of $D \in \ZZ_{\ge 1}$ alone such that for every number field $K$ of degree $D = [K:\QQ]$ and every finite set $S \subset M_K^0$, the number of $K$-isomorphism classes of Enriques surfaces over $K$ with good reduction outside $S$ satisfies
\[
  \#\bigl\{X/K \text{ Enriques surface with good reduction outside } S\bigr\}/\!\cong_K
  \;\le\;
  \exp\!\bigl(\Phi_{\mathrm{Enr}}(D) \cdot \cN_{K, S}\bigr).
\]
\end{theorem}

Turning to higher dimensions, we consider polarized hyperk\"ahler (irreducible holomorphic symplectic) varieties of deformation type $\tau \in \{K3^{[n]}, \Kum_n\}$ with $n \ge 2$ ($\dim X = 2n \ge 4$). Set $m = m(\tau, n) := n - 1$ for $\tau = K3^{[n]}$ and $m(\tau, n) := n + 1$ for $\tau = \Kum_n$; put $r = r(\tau) := b_2(X) - 1$ ($r = 22$ for $K3^{[n]}$ and $r = 6$ for $\Kum_n$), $m' := r - 2 \in \{4, 20\}$, and $g_\Lambda := 2^{m'} \in \{16, 2^{20}\}$. For a primitive ample line bundle $H$ on $X$ with Beauville--Bogomolov--Fujiki (BBF) square $q(c_1(H)) = 2d > 0$ and divisibility $\gamma = \divis(H) \mid \gcd(2m, 2d)$, the primitive orthogonal complement $\Lambda = h_0^\perp \subset L_\tau$ has discriminant $D_\Lambda = 4dm/\gamma^2$ (Lemma~\ref{lem:hk-orbits}).

\begin{theorem}[Effective and quantitative Shafarevich for $K3^{[n]}$ and $\Kum_n$ hyperk\"ahler varieties]\label{thm:hk}
Let $K$ be a number field of degree $D = [K:\QQ]$, let $S \subset M_K^0$ be finite, let $\tau \in \{K3^{[n]}, \Kum_n\}$ with $n \ge 2$, and fix positive integers $d \ge 1$ and $\gamma \mid \gcd(2m(\tau, n), 2d)$. Set $D_\Lambda := 4dm(\tau, n)/\gamma^2$, let $\ell_0 = \ell_0(D_\Lambda) \le 2D_\Lambda + 3$ be the smallest odd prime not dividing $2D_\Lambda$, and put
\[
  D_0 := (\ell_0 - 1)(32\ell_0 D_\Lambda^2)^{(r+1)^2},
  \qquad
  S_{\KS} := S_{2\ell_0 D_\Lambda}.
\]
Let $\cS_\tau(K, S; 2d, \gamma)$ denote the set of $K$-isomorphism classes of polarized hyperk\"ahler varieties $(X, H)/K$ of deformation type $\tau$, with primitive ample polarization $H$ of BBF square $q(H) = 2d$ and divisibility $\gamma$, admitting a smooth proper polarized model $(\cX, \cH) \to \Spec \cO_{K, S}$ (for $\tau = K3^{[n]}$, a smooth proper model $\cX \to \Spec \cO_{K, S}$ of $X$ alone suffices). Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
  \item \emph{(Effective Kuga--Satake height bound.)} For every $(X, H) \in \cS_\tau(K, S; 2d, \gamma)$, there exist a Galois extension $L_0/K$ of degree $[L_0:K] \le D_0$, unramified outside $S_{\KS}$, and the even-Clifford polarized Kuga--Satake abelian variety $(A, \mu_\alpha)$ of Lemma~\ref{lem:hk-ks} over $L_0$ (of dimension $g_\Lambda$, polarization Pfaffian $\Delta_\alpha$, and good reduction outside $S_{\KS, L_0}$, the set of places of $L_0$ above $S_{\KS}$), whose Deligne-normalized stable Faltings height satisfies
  \[
    h_F(A) \le H_{\KS}(\tau, n, d, \gamma; K, S) := \left(\frac{g_\Lambda}{2} + 1\right)\!\big(2\cN_{K, S_{\KS}} + \log D_0\big) + C_{\mathrm{Ht}}(g_\Lambda, 0, D D_0) + \frac{g_\Lambda}{2}\log\pi,
  \]
  where $\cN_{K, S_{\KS}} \le \cN_{K, S} + \log(2\ell_0 D_\Lambda)$.
  \item \emph{(Explicit quantitative Shafarevich bound.)} The cardinality of $\cS_\tau(K, S; 2d, \gamma)$ satisfies
  \begin{align*}
    |\cS_\tau(K, S; 2d, \gamma)| &\le \cN_{\mathrm{fld}}^{\mathrm{mon}}\big(D, \cN_{K, S_{\KS}}, D_0\big) \cdot \cB_{\mathrm{pol}}\!\big(g_\Lambda,\, D D_0,\, \Delta_\alpha,\, 2\cN_{K, S_{\KS}} + \log D_0\big) \\
    &\qquad \cdot 2\varphi(\gamma) D_\Lambda^2 \cdot N_{\KS}(\Lambda, \alpha) \cdot N_{\mathrm{desc}}\big(K, S, B_{\mathrm{aut}}(\tau, n)\big),
  \end{align*}
  where $\alpha \in C^+(\Lambda)$, the Pfaffian polarization degree $\Delta_\alpha$, and the height-independent fiber bound $N_{\KS}(\Lambda, \alpha)$ are as in Theorem~\ref{thm:dsp} and Lemma~\ref{lem:hk-orbits} (with both $\Delta_\alpha$ and $N_{\KS}(\Lambda, \alpha)$ maximized over the at most $\varphi(\gamma)$ explicit orbit lattices $\Lambda = h_0^\perp$ of Lemma~\ref{lem:hk-orbits}, or $0$ if no such orbit exists), $N_{\mathrm{desc}}$ is the explicit descent bound of Lemma~\ref{lem:hk-descent}, and $B_{\mathrm{aut}}(\tau, n) := K_{\mathrm{aut}}(\tau, n)\cdot B_{\mathrm{Mink}}(r)$ with $K_{\mathrm{aut}}(K3^{[n]}, n) = 1$, $K_{\mathrm{aut}}(\Kum_n, n) = 2(n+1)^4$,
  \[
    B_{\mathrm{Mink}}(6) = 2^{10}\cdot 3^4\cdot 5\cdot 7 = 2{,}903{,}040,
    \qquad
    B_{\mathrm{Mink}}(22) = 2^{41}\cdot 3^{15}\cdot 5^6\cdot 7^3\cdot 11^2\cdot 13\cdot 17\cdot 19\cdot 23.
  \]
\end{enumerate}
\end{theorem}

Finally, we consider Fano smooth complete intersections of two quadrics $X = V(Q_1, Q_2) \subset \PP^{n+2}_K$ of dimension $n \ge 2$ (including degree-$4$ del Pezzo surfaces $n = 2$ and Fano threefolds $n = 3$). We say that $X$ has \emph{good $(2, 2)$-reduction outside $S$} if for every $v \notin S$, $X_{K_v}$ admits a smooth model $V(\cQ_1, \cQ_2) \subset \PP^{n+2}_{\cO_{K,v}}$ of relative dimension $n$ over $\Spec \cO_{K,v}$ (Definition~\ref{def:good-22}).

\begin{theorem}[Effective and quantitative Shafarevich for Fano smooth $(2, 2)$ intersections]\label{thm:two-quadrics}
Let $K$ be a number field of degree $D = [K:\QQ]$, let $S \subset M_K^0$ be finite, and let $n \ge 2$ ($N := n + 3 \ge 5$). Set $S_0 := S_2 = S \cup \{v \mid 2\}$, $D_{\mathrm{split}} := (n+3)!\, D$, and $S_{\mathrm{Mink}} := S_0 \cup \{v \in M_K^0 : Nv \le \sqrt{|\Delta_K|}\}$. Let $\cQ_n(K, S)$ be the set of $K$-isomorphism classes of smooth complete intersections of two quadrics $X = V(Q_1, Q_2) \subset \PP^{n+2}_K$ with good $(2, 2)$-reduction outside $S$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
  \item \emph{(Explicit cross-ratio and defining-equation height bounds over $L_{\mathrm{split}}$ and $K$.)} For every $X \in \cQ_n(K, S)$, the splitting field $L_{\mathrm{split}}/K$ of its discriminant binary form $F(x_0, x_1)$ is Galois of degree $[L_{\mathrm{split}}:K] \le (n+3)!$ and unramified outside $S_0$. After $\PGL_2(L_{\mathrm{split}})$-normalization sending three roots of $F$ to $(0, 1, \infty)$, the remaining $n$ roots $\lambda_1, \dots, \lambda_n \in L_{\mathrm{split}} \setminus \{0, 1\}$ satisfy
  \[
    h(\lambda_i) \le H_\lambda(n; K, S) := \frac{7}{6}\!\left(3\cN_{K, S_0} + \log((n+3)!)\right) + \frac{1}{6}\, C_{\mathrm{Szp}}(D_{\mathrm{split}}, 0) + \frac{19}{6}\log 2.
  \]
  Moreover, $X$ admits a defining pair of diagonal quadratic forms over $L_{\mathrm{split}}$ and a defining pair of quadratic forms $(Q_1, Q_2)$ over $K$ itself whose projective logarithmic heights are bounded by explicit computable functions $H_{\mathrm{quad}, L_{\mathrm{split}}}(n; K, S)$ and $H_{\mathrm{quad}, K}(n; K, S)$ depending only on $(n, K, S)$.
  \item \emph{(Explicit quantitative Shafarevich bound.)} The cardinality of $\cQ_n(K, S)$ satisfies
  \begin{align*}
    |\cQ_n(K, S)| &\le \cN_{\mathrm{fld}}^{\mathrm{mon}}\big(D, \cN_{K, S_0}, (n+3)!\big) \cdot \exp\!\Big(2n D_{\mathrm{split}}^2\big(H_\lambda(n; K, S) + 3\big)\Big) \\
    &\quad \cdot \big((n+3)(n+2)(n+1)\big)^{\lceil \log_2((n+3)!)\rceil + 1} \\
    &\quad \cdot \Big(2^{(|S_{\mathrm{Mink}}| + B_F(n; K, S))(n+3)! + D_{\mathrm{split}}} \cdot h_{\max}(K, S_0, n)\Big)^{n+3},
  \end{align*}
  where $H_F(n; K, S)$ is an explicitly computable height bound (constructed in Step~3 of the proof in Section~\ref{sec:two-quadrics}) on a deterministically descended binary form $F_K \in K[x_0, x_1]$, $B_F(n; K, S) := \frac{D}{\log 2}\big((2n+5) H_F(n; K, S) + 3(n+2)\log(n+3)\big)$ bounds the number of places $v \notin S_0$ dividing either the discriminant or the leading coefficient of $F_K$ (or its $x_0^{n+2}x_1$-coefficient when $a_0 = 0$, in a locally primitive normalization), and $h_{\max}(K, S_0, n)$ is the explicit Minkowski class-number bound from~\eqref{eq:class-num} for any intermediate field $K_a \subset L_{\mathrm{split}}$ via $|\Delta_{K_a}| \le \exp(D_{\mathrm{split}}(\cN_{K, S_0} + \log((n+3)!)))$.
\end{enumerate}
\end{theorem}

\subsection{Structure of the Paper}\label{subsec:org}

Figure~\ref{fig:pipeline-B} summarizes the logical dependencies of the paper. Section~\ref{sec:inputs} recalls the two prior theorems from~\cite{Alp26} and the exact companion abelian-variety and counting bounds from~\cite{Goe26a}. Section~\ref{sec:dsp} develops our unified height-independent Double-Sphere-Packing Fiber Bound (Theorem~\ref{thm:dsp}) and proves the explicit $p$-adic spin-logarithm congruence containment for Spin level subgroups (Lemma~\ref{lem:spin-cong}) used in both K3 and hyperk\"ahler geometry. Section~\ref{sec:k3-enriques} proves Theorem~\ref{thm:k3} (via the integral Kuga--Satake even factor and complete-DVR flops, Lemma~\ref{lem:k3-ks}) and Theorem~\ref{thm:enriques} (via Proposition~\ref{prop:enr-qpol} and Minkowski ideal-class double-cover descent). Section~\ref{sec:hk} proves Theorem~\ref{thm:hk} via orbit classification (Lemma~\ref{lem:hk-orbits}), characteristic-zero cyclotomic spinor-norm descent (Lemma~\ref{lem:hk-ks}), and Matsusaka--Mumford twist unramifiedness (Lemma~\ref{lem:hk-descent}). Section~\ref{sec:two-quadrics} proves Theorem~\ref{thm:two-quadrics} via Reid's simultaneous diagonalization (Lemma~\ref{lem:reid-diag}) and Legendre height comparison (Lemma~\ref{lem:legendre-ht}). Section~\ref{sec:discussion} discusses unpolarized K3 and hyperk\"ahler extensions and states two formal conjectures.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.98\textwidth]{fig2_bc_pipeline.pdf}
  \caption{Dependency structure of this paper, showing how the prior and companion inputs of Section~\ref{sec:inputs} combine with the self-contained geometric, lattice, and descent results of Sections~\ref{sec:dsp}--\ref{sec:two-quadrics} (Theorem~\ref{thm:dsp}, Lemmas~\ref{lem:spin-cong}, \ref{lem:k3-ks}, \ref{lem:hk-orbits}, \ref{lem:hk-ks}, \ref{lem:hk-descent}(1), \ref{lem:reid-diag}, \ref{lem:legendre-ht}, and Proposition~\ref{prop:enr-qpol}, all independent of Section~\ref{sec:inputs}) to yield Theorems~\ref{thm:k3}--\ref{thm:two-quadrics}.}
  \label{fig:pipeline-B}
\end{figure}

\section{Prior Inputs and Companion Results}\label{sec:inputs}

\subsection{Prior Results}\label{subsec:prior}

We build on two announced theorems of Alp\"oge and an anonymous collaborator~\cite{Alp26}:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item \emph{Effective Height Bound for Abelian Varieties.} With $C_{\mathrm{Ht}}(g, k, D) := \ack(28, g + k + D + 5)$, for every integer $k \ge 0$, every number field $K \subset \overline{\QQ}$ of degree $D$, every $g$-dimensional abelian variety $A/K$, and every finite set $S \subset M_K^0$ outside which $A$ has good reduction (meaning that for every $v \notin S$, every inertia automorphism $\gamma \in I_v$, and every positive integer $m$ invertible at $v$, $\gamma$ acts trivially on $A[m](\overline{K})$, equivalent to good reduction outside $S$ by~\cite[Theorem~1]{ST68}), the Faltings-normalized stable height $h_{\mathrm{stab}}^{\mathrm{Fal}}(A)$ satisfies
  \begin{equation}\label{eq:prior-ht}
    h_{\mathrm{stab}}^{\mathrm{Fal}}(A) \le \left(\frac{g}{2} + \frac{1}{k+1}\right) \frac{\log|\Delta_K| + \sum_{v \in S} \log Nv}{D} + C_{\mathrm{Ht}}(g, k, D).
  \end{equation}
  \item \emph{Sharp Szpiro $j$-Invariant Height Inequality.} For every integer $d' \ge 1$, every integer $m_0 \ge 0$, every number field $F$ with $[F:\QQ] = d'$, and every elliptic curve $W/F$ with discriminant $\Delta \neq 0$, setting $C_{\mathrm{Szp}}(d', m_0) := 7 \cdot 2^{2^{(d'+3)!^{160}(36m_0+42)^2}} + 72$, the absolute logarithmic Weil height of $j(W)$ satisfies
  \begin{equation}\label{eq:prior-szpiro}
    h\big(j(W)\big) \le \left(6 + \frac{1}{m_0 + 1}\right)\!\left(c_{\mathrm{tame}}(W) + \frac{\log|\Delta_F|}{d'}\right) + C_{\mathrm{Szp}}(d', m_0),
  \end{equation}
  where $c_{\mathrm{tame}}(W) := \frac{1}{d'}\sum_v e_v(W)\log Nv$ is the normalized logarithmic tame conductor of $W/F$, with $e_v(W) = 0$ at places of good reduction, $e_v(W) = 1$ at places of multiplicative reduction, and $e_v(W) = 2$ at places of additive reduction.
\end{enumerate}

\subsection{Companion Results}\label{subsec:companion}

We invoke the following self-contained counting, descent, and polarized abelian Shafarevich bounds proved in our companion paper~\cite{Goe26a}:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
  \item \emph{Faltings-height normalization bridge~\cite[Lemma~2.1]{Goe26a}.} The Deligne-normalized stable Faltings height $h_F(A)$ satisfies $h_F(A) = h_{\mathrm{stab}}^{\mathrm{Fal}}(A) + \frac{g}{2}\log\pi$. Consequently, whenever $A/K$ has dimension $g$ and good reduction outside $S$, for every integer $k \ge 0$,
  \begin{equation}\label{eq:comp-hF}
    h_F(A) \le H_{\mathrm{Fal}}(g, D, k, \cN_{K, S}) := \left(\frac{g}{2} + \frac{1}{k+1}\right)\cN_{K, S} + C_{\mathrm{Ht}}(g, k, D) + \frac{g}{2}\log\pi.
  \end{equation}
  \item \emph{Explicit Minkowski number-field count~\cite[Lemma~2.2]{Goe26a}.} Let $\cF(K, T, M)$ be the set of extensions $L/K$ inside $\overline{K}$ of degree $[L:K] \le M$ unramified outside a finite set $T \subset M_K^0$. Every $L \in \cF(K, T, M)$ satisfies
  \begin{equation}\label{eq:comp-disc}
    \begin{aligned}
      \log|\Delta_L| &\le MD(\cN_{K, T} + 2M), \\
      \log|\Delta_L| &\le MD(\cN_{K, T} + \log M) \qquad\text{if $L/K$ is Galois.}
    \end{aligned}
  \end{equation}
  Moreover, $|\cF(K, T, M)| \le \cN_{\mathrm{fld}}^{\mathrm{mon}}(D, \cN_{K, T}, M)$, where
  \[
    \cN_{\mathrm{fld}}^{\mathrm{mon}}(D, \cN, M) := \exp\!\Big(2(MD)^3\big(MD(\cN + 2M) + MD\log(3MD) + 3\big)\Big).
  \]
  \item \emph{Base-change conductor and height bound~\cite[Corollary~2.3]{Goe26a}.} If $L/K$ has degree $[L:K] \le M$ and is unramified outside $T$, with $T_L := \{w \in M_L^0 : w \mid v \in T\}$, then
  \begin{equation}\label{eq:comp-base-change}
    \cN_{L, T_L} \le \begin{cases} 2\cN_{K, T} + \log M & \text{if $L/K$ is Galois}, \\ 2\cN_{K, T} + 2M & \text{in general.} \end{cases}
  \end{equation}
  \item \emph{Explicit Northcott count on $\PP^N(L)$~\cite[Lemma~2.4]{Goe26a}.} For a number field $L$ of degree $d_L = [L:\QQ]$, $N \ge 1$, and $H \ge 1$, with absolute logarithmic projective Weil height $h_{\mathrm{Weil}}^\infty([x_0:\dots:x_N]) := \frac{1}{d_L}\sum_v n_v \log\max_i |x_i|_v$,
  \begin{equation}\label{eq:comp-northcott}
    \#\big\{P \in \PP^N(L) : h_{\mathrm{Weil}}^\infty(P) \le H\big\} \le \exp\!\big(2N d_L^2(H + 3)\big).
  \end{equation}
  \item \emph{Explicit non-abelian Galois descent bound~\cite[Lemma~2.5]{Goe26a}.} Let $\Gamma$ be a finite $G_K$-group of order $|\Gamma| \le B$ whose $G_K$-action factors through a Galois extension $K_\Gamma/K$ unramified outside $T$ of degree $[K_\Gamma:K] \le M_\Gamma$. Then the subset $H^1_{\mathrm{ur}, T}(G_K, \Gamma) \subset H^1(G_K, \Gamma)$ of continuous $1$-cocycle classes trivial on $I_v$ for every $v \notin T$ satisfies
  \begin{equation}\label{eq:comp-descent}
    |H^1_{\mathrm{ur}, T}(G_K, \Gamma)| \le B^{M_\Gamma + B} \cdot \cN_{\mathrm{fld}}^{\mathrm{mon}}\big(M_\Gamma D,\, 2\cN_{K, T} + \log M_\Gamma,\, B\big).
  \end{equation}
  \item \emph{Effective polarized abelian Shafarevich bound~\cite[Theorem~1.1]{Goe26a}.} For any integers $g, d \ge 1$, number field $K$ of degree $D$, and finite set $S \subset M_K^0$, the number of $K$-isomorphism classes of $g$-dimensional polarized abelian varieties $(A, \lambda)/K$ of Pfaffian polarization degree $d = \sqrt{\deg(\lambda)}$ with good reduction outside $S$ is at most $\cB_{\mathrm{pol}}(g, D, d, \cN_{K, S})$, where $\cB_{\mathrm{pol}}(g, D, d, \cN)$ is an explicitly computable function strictly increasing in each of $g, D, d, \cN$. Moreover, because $H_\Theta$ and $\log\cN_{\mathrm{fld}}^{\mathrm{mon}}$ in~\cite[Theorem~1.1]{Goe26a} grow at most linearly in $\cN$, there exists an explicitly computable function $C_{\mathrm{pol}}(g, D, d)$ such that $\log\cB_{\mathrm{pol}}(g, D, d, \cN) \le C_{\mathrm{pol}}(g, D, d)\cdot \cN$ for all $\cN \ge 1$.
\end{enumerate}

\section{Unified Height-Independent Double-Sphere-Packing Fiber Bound and Spin Congruence Level}\label{sec:dsp}

We formulate our core geometric fiber-counting theorem directly in the exact signature-$(m, 2)$ quadratic-form and Clifford-algebra convention of Madapusi Pera~\cite[\S 1.1--1.6, \S 3.1]{MP16} and~\cite[\S 2.3, \S 3.1]{MP15}, valid for any non-degenerate quadratic lattice $(L, Q)$ of signature $(m, 2)$ ($m \ge 1$).

\subsection{Exact Signature-\texorpdfstring{$(m, 2)$}{(m, 2)} Clifford and Kuga--Satake Setup}\label{subsec:ks-setup}

Let $(L, Q)$ be a non-degenerate quadratic lattice over $\ZZ$ of rank $r = m + 2$ ($m \ge 1$) and signature $(m, 2)$, where $Q : L \to \ZZ$ is a $\ZZ$-valued quadratic form with associated symmetric bilinear form
\begin{equation}\label{eq:bilin}
  [v, w]_Q := Q(v + w) - Q(v) - Q(w) \in \ZZ, \qquad\text{so that } [v, v]_Q = 2Q(v) \in 2\ZZ.
\end{equation}
Let $L^\vee := \{w \in L_\QQ : [w, L]_Q \subseteq \ZZ\}$ be the dual lattice and $D_L := |\det([v_a, v_b]_Q)| = [L^\vee : L] \in \ZZ_{\ge 1}$ the discriminant. Set $V := L \otimes_\ZZ \RR$, and let $C(L)$ be the integral Clifford algebra generated by $L$ subject to
\begin{equation}\label{eq:clifford}
  v^2 = Q(v), \qquad\text{hence}\qquad vw + wv = [v, w]_Q \qquad (v, w \in L),
\end{equation}
with $\ZZ/2\ZZ$-grading $C(L) = C^+(L) \oplus C^-(L)$ and main anti-involution (reversion) $(v_1 \cdots v_k)^* = v_k \cdots v_1$. The even subalgebra $C^+(L)$ is a free $\ZZ$-module of rank $2^{m+1} = 2g_L$, where $g_L := 2^m$.

For $z \in C^+(V)$, write $L_z, R_z \in \End_\RR(C^+(V))$ for left and right multiplication ($L_z(x) = zx$, $R_z(x) = xz$), and put $\Tr_{C^+}(z) := \Tr_\RR(L_z)$. On an orthogonal basis $\{e_1, \dots, e_{m+2}\}$ of $V$, the ordered even monomials $e_I := e_{i_1}\cdots e_{i_{2k}}$ ($I = \{i_1 < \dots < i_{2k}\} \subseteq \{1, \dots, m+2\}$, $e_\emptyset := 1$) form a basis of $C^+(V)$ on which $L_{e_I}$ and $R_{e_I}$ have zero diagonal entries for $I \neq \emptyset$ and act as the identity for $I = \emptyset$. Hence $\Tr_{C^+}(z) = \Tr_\RR(R_z) = 2^{m+1}\cdot\operatorname{coeff}_1(z)$, $\Tr_{C^+}(z^*) = \Tr_{C^+}(z)$, and $\Tr_{C^+}(ab) = \Tr_{C^+}(ba)$ for all $a, b \in C^+(V)$. Moreover, for odd elements $a, b \in C^-(V)$, right multiplication by any anisotropic vector $u \in V$ ($Q(u) \neq 0$) gives a linear isomorphism $R_u : C^+(V) \xrightarrow{\sim} C^-(V)$ commuting with all left multiplications $L_w$ ($w \in C^+(V)$), so $\Tr_{C^+}(L_{ab}) = \Tr_{C^+}(L_a L_b|_{C^+}) = \Tr_{C^-}(L_b L_a|_{C^-}) = \Tr_{C^+}(L_{ba})$.

In the convention of~\cite[\S 3.1]{MP16}, the period domain $X_L = X_L^+ \sqcup X_L^-$ is the space of \emph{oriented negative-definite $2$-planes} $P \subset V$. Choosing any positively oriented orthogonal basis $\{e_P, f_P\}$ of $P$ with $Q(e_P) = Q(f_P) = -1$ and $[e_P, f_P]_Q = 0$, the element $J_P := e_P f_P \in C^+(V)$ depends only on the oriented $2$-plane $P$ and satisfies
\[
  J_P^2 = e_P f_P e_P f_P = -e_P^2 f_P^2 = -1, \qquad J_P^* = f_P e_P = -J_P,
\]
together with the conjugation law
\begin{equation}\label{eq:JP-conj}
  J_P v J_P^{-1} = \begin{cases} -v & \text{if } v \in P, \\ +v & \text{if } v \in P^\perp. \end{cases}
\end{equation}
Thus $L_{J_P}$ defines a complex structure on $C^+(V)$, yielding the Kuga--Satake complex torus~\cite{KS67} $\KS^+(L, P) := (C^+(V)/C^+(L), L_{J_P})$ of dimension $g_L = 2^m$.

Fix once and for all two orthogonal integral vectors $f_1, f_2 \in L$ with negative values $Q(f_1) < 0$, $Q(f_2) < 0$, and $[f_1, f_2]_Q = 0$, and set $\alpha := f_1 f_2 \in C^+(L)$. Then $\alpha^* = -\alpha$ and $\alpha^2 = -Q(f_1)Q(f_2) < 0$. Let $X_L^+$ be the connected component of $X_L$ containing the oriented negative-definite $2$-plane $P_0 := \operatorname{span}_\RR(f_1, f_2)$, and for $\epsilon \in \{+1, -1\}$ (corresponding to $P \in X_L^\pm$) define the integral alternating bilinear form on $C^+(L)$ by
\begin{equation}\label{eq:Ealpha}
  E_{\alpha,\epsilon}(x, y) := -\epsilon\,\Tr_{C^+}(x^* y \alpha) = \epsilon\,\Tr_{C^+}(x \alpha y^*) \in \ZZ \qquad (x, y \in C^+(L)).
\end{equation}
Up to the fixed integer factor $2^{m+1}/\Trd(1)$ comparing the regular trace $\Tr_{C^+}$ with the reduced trace $\Trd$, this is the restriction to $C^+(L)$ of Madapusi Pera's symplectic form $\psi_\alpha(x, y) = \Trd(x \alpha y^*)$ in~\cite[\S 1.6, Lemma~1.7]{MP16}. Let $\Delta_\alpha := |\det(E_{\alpha,+}|_{C^+(L)})|^{1/2} \in \ZZ_{\ge 1}$ be the Pfaffian polarization degree of $E_{\alpha,\epsilon}$ on $C^+(L)$, and let $e_\alpha \mid \Delta_\alpha$ be the exponent of the finite abelian group $C^+(L)^\vee_{E_\alpha}/C^+(L)$. At every odd prime $p \nmid 2 Q(f_1) Q(f_2) D_L$, $L \otimes \ZZ_p$ is self-dual, the reduced trace pairing on $C(L \otimes \ZZ_p)$ is unimodular~\cite[\S 1.6]{MP16}, and $\alpha \in C^+(L \otimes \ZZ_p)^\times$ is a unit; hence every prime divisor of $\Delta_\alpha$ divides $2 Q(f_1) Q(f_2) D_L$. Both $\Delta_\alpha$ and $e_\alpha$ are explicitly computable integers depending solely on $(L, \alpha)$.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.98\textwidth]{fig2_double_sphere_packing.pdf}
  \caption{The height-independent double-sphere-packing mechanism of Theorem~\ref{thm:dsp}. Fixing $(A, \mu)$ and a sign $\epsilon \in \{\pm 1\}$, Euclidean ball packing in the Rosati lattice $\End(A)$ bounds the right-$C^+(L)$ action, while ball packing in the Hodge endomorphism lattice $\cE_{\mathrm{Hodge}}$ bounds the transported scaled Spin-invariant projector $M_L \pi_0$; matching both determines the period point $P \in X_L^\epsilon$ uniquely up to $\Orth^+(L)$.}
  \label{fig:dsp}
\end{figure}

\subsection{The Double-Sphere-Packing Fiber Bound}\label{subsec:dsp-thm}

\begin{theorem}[Unified height-independent double-sphere-packing fiber bound]\label{thm:dsp}
Let $(L, Q)$ be a non-degenerate quadratic lattice over $\ZZ$ of rank $m + 2$ ($m \ge 1$), signature $(m, 2)$, and discriminant $D_L = [L^\vee : L]$. Fix orthogonal vectors $f_1, f_2 \in L$ with $Q(f_1) < 0$ and $Q(f_2) < 0$, set $\alpha := f_1 f_2$, and put $g_L := 2^m$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
  \item \emph{(Polarization and Rosati algebra.)} For every $P \in X_L^\pm$ ($\epsilon = \pm 1$), the form $E_{\alpha,\epsilon}$ in~\eqref{eq:Ealpha} is an integral polarization on $\KS^+(L, P)$ of Pfaffian degree $\Delta_\alpha$, with positive-definite Weil metric $g_P(x, y) := E_{\alpha,\epsilon}(x, L_{J_P} y)$. Every right multiplication $R_b$ ($b \in C^+(L)$) lies in $\End(\KS^+(L, P))$, its Rosati adjoint with respect to $E_{\alpha,\epsilon}$ is $R_b^\dagger = R_{\alpha b^* \alpha^{-1}}$, and its Rosati norm is independent of $P$:
  \begin{equation}\label{eq:rosati-norm}
    \Tr_{H_1}(R_b^\dagger \circ R_b) = \Tr_{C^+}(b \alpha b^* \alpha^{-1}) \in \QQ_{>0} \qquad (b \neq 0).
  \end{equation}
  \item \emph{(Height-independent explicit fiber bound.)} Fix a $\ZZ$-basis $\{b_1, \dots, b_{2g_L}\}$ of $C^+(L)$ and define the explicit constants
  \[
    R_{\max}(L, \alpha) := \max_{1 \le j \le 2g_L} \bigl(\Tr_{C^+}(b_j \alpha b_j^* \alpha^{-1})\bigr)^{1/2},
    \qquad
    M_L := 2^m |Q(f_1)| D_L.
  \]
  Let $\Orth^+(L) \subset \Orth(L)$ denote the subgroup (of index at most~$2$) preserving the connected components $X_L^\pm$ (equivalently, the orientation of negative-definite $2$-planes). Then for every fixed complex polarized abelian variety $(A, \mu)$ of dimension $g_L$ and Pfaffian polarization degree $\Delta_\alpha$, the number of $\Orth^+(L)$-equivalence classes (hence also $\Orth(L)$-equivalence classes) of period points $P \in X_L$ such that $(\KS^+(L, P), E_{\alpha,\epsilon}) \cong (A, \mu)$ is at most
  \begin{equation}\label{eq:NKS-bound}
    N_{\KS}(L, \alpha) := 2 \cdot \Bigl(2\sqrt{e_\alpha}\, R_{\max}(L, \alpha) + 1\Bigr)^{8 g_L^3} \cdot \Bigl(2 e_\alpha M_L \sqrt{m + 2} + 1\Bigr)^{16 g_L^4}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
We proceed in four self-contained steps (illustrated in Figure~\ref{fig:dsp}).

\emph{Step 1 (Polarization axioms and Rosati norm~\eqref{eq:rosati-norm}).}
Integrality of $E_{\alpha,\epsilon}$ on $C^+(L)$ holds because $C^+(L)$ is closed under multiplication and $*$. Skew-symmetry follows from $\alpha^* = -\alpha$ and $\Tr_{C^+}(z^*) = \Tr_{C^+}(z)$:
\[
  \Tr_{C^+}(y^* x \alpha) = \Tr_{C^+}(\alpha^* x^* y) = -\Tr_{C^+}(x^* y \alpha).
\]
For $J_P$-invariance, $(J_P x)^*(J_P y)\alpha = x^*(-J_P)(J_P)y\alpha = x^* y \alpha$.

To verify positivity of $g_P(x, y) := E_{\alpha,\epsilon}(x, J_P y) = -\epsilon\Tr_{C^+}(x^* J_P y \alpha)$, first take $\epsilon = +1$ and $P = P_0$. Set $e_1 := f_1/\sqrt{-Q(f_1)}$, $e_2 := f_2/\sqrt{-Q(f_2)}$ and extend $\{e_1, e_2\}$ to an orthogonal basis $\{e_1, e_2, e_3, \dots, e_{m+2}\}$ of $V$ with $Q(e_1) = Q(e_2) = -1$ and $Q(e_j) = +1$ for $j \ge 3$. Then $J_0 := J_{P_0} = e_1 e_2$ and $\alpha = c_0 J_0$ with $c_0 := \sqrt{Q(f_1)Q(f_2)} > 0$. For every even subset $I \subseteq \{1, \dots, m+2\}$, direct computation of $e_I^* J_0 e_I J_0$ gives $-1$ in all four cases:
\begin{itemize}[leftmargin=1.5em]
  \item $I \subseteq \{3, \dots, m+2\}$ ($|I|$ even): $e_I$ commutes with $J_0$ and $e_I^* e_I = +1$, so $e_I^* J_0 e_I J_0 = J_0^2 = -1$;
  \item $I = \{1, 2\} \cup K$ ($K \subseteq \{3, \dots, m+2\}$, $|K|$ even): $e_I = J_0 e_K$, $e_I^* = -e_K^* J_0$, $e_K$ commutes with $J_0$, and $e_K^* e_K = +1$, so $e_I^* J_0 e_I J_0 = -(e_K^* e_K)J_0^4 = -1$;
  \item $I = \{1\} \cup K$ ($|K|$ odd): $e_I^* = e_K^* e_1$, $e_K^* e_K = +1$, $e_K$ commutes with $J_0$, and $e_1 J_0 e_1 J_0 = (e_1^2)e_2(e_1^2)e_2 = e_2^2 = -1$;
  \item $I = \{2\} \cup K$ ($|K|$ odd): $e_K^* e_K = +1$ and $e_2 J_0 e_2 J_0 = e_2 e_1 (e_2^2) e_1 e_2 = -e_2(e_1^2)e_2 = e_2^2 = -1$.
\end{itemize}
Cross terms $e_I^* J_0 e_{I'} J_0$ ($I \neq I'$) have zero scalar coefficient, so for $x = \sum_I x_I e_I \in C^+(V)$,
\begin{equation}\label{eq:gP0}
  g_{P_0}(x, x) = -\Tr_{C^+}(x^* J_0 x \alpha) = 2^{m+1} c_0 \sum_{|I|\text{ even}} x_I^2 > 0 \qquad (x \neq 0).
\end{equation}
Now let $P \in X_L^+$ be arbitrary. Because $\Spin^+(V)$ acts transitively on $X_L^+$, there exists $g \in \Spin^+(V)$ ($g^* g = \nu(g) = +1$, hence $g^{-1} = g^*$) transporting an oriented orthogonal frame of $P_0$ to one of $P$, whence $J_P = g J_0 g^{-1} = g J_0 g^*$. Since $(g^* x)^* = x^* g$,
\begin{equation}\label{eq:gP-isom}
  g_P(x, y) = -\Tr_{C^+}(x^* g J_0 g^* y \alpha) = -\Tr_{C^+}\bigl((g^* x)^* J_0 (g^* y)\alpha\bigr) = g_{P_0}(g^* x, g^* y).
\end{equation}
Thus $L_g : (C^+(V), g_{P_0}) \to (C^+(V), g_P)$ is an exact Euclidean isometry, so $g_P$ is positive-definite for all $P \in X_L^+$. For $P \in X_L^-$, reversing orientation yields $-P \in X_L^+$ with $J_P = -J_{-P}$ and $E_{\alpha,-} = -E_{\alpha,+}$, so $g_P(x, y) = E_{\alpha,-}(x, J_P y) = E_{\alpha,+}(x, J_{-P} y) = g_{-P}(x, y)$ coincides identically with the positive-definite metric at $-P \in X_L^+$.

Every $R_b$ ($b \in C^+(L)$) commutes with $L_{J_P}$, hence lies in $\End(\KS^+(L, P))$. By cyclic invariance of $\Tr_{C^+}$,
\[
  E_{\alpha,\epsilon}(R_b(x), y) = -\epsilon\Tr_{C^+}(b^* x^* y \alpha) = -\epsilon\Tr_{C^+}(x^* y \alpha b^*) = E_{\alpha,\epsilon}\bigl(x, R_{\alpha b^* \alpha^{-1}}(y)\bigr),
\]
giving $R_b^\dagger = R_{\alpha b^* \alpha^{-1}}$ and $R_b^\dagger \circ R_b = R_{b \alpha b^* \alpha^{-1}}$, whose trace on $H_1(\KS^+(L, P), \QQ) = C^+(L_\QQ)$ is $\Tr_{C^+}(b \alpha b^* \alpha^{-1})$ (on $\{e_I\}$, $e_I \alpha e_I^* \alpha^{-1} = -e_I J_0 e_I^* J_0 = +1$ in all four cases above), proving~\eqref{eq:rosati-norm}.

\emph{Step 2 (Elementary ball-packing inequality and packing Clifford embeddings $\iota : C^+(L)^{\mathrm{op}} \hookrightarrow \End(A)$).}
In any Euclidean lattice $(M, \|\cdot\|)$ of rank $r_0$ with minimum nonzero vector length $\lambda_1(M) \ge \rho > 0$ and any $R \ge 0$, the open Euclidean balls $B(v, \rho/2)$ centered at points $v \in M$ with $\|v\| \le R$ are pairwise disjoint and contained in $B(0, R + \rho/2)$; comparing $r_0$-dimensional volumes gives
\begin{equation}\label{eq:ball-pack}
  \bigl|\{v \in M : \|v\| \le R\}\bigr| \le \left(\frac{2R}{\rho} + 1\right)^{r_0}.
\end{equation}
On the fixed polarized abelian variety $(A, \mu)$ of dimension $g_L$ and polarization exponent $e_\alpha \mid \Delta_\alpha$, the lattice $M := \End(A)$ has rank $r_0 \le 4g_L^2$ and carries the positive-definite Rosati inner product $\langle f, h \rangle_{\mathrm{Ros}} := \Tr_{H_1(A,\QQ)}(f^\dagger \circ h)$~\cite[\S 21, Theorem~1]{Mum70}. Since $e_\alpha \mu^{-1} \in \Hom(A^\vee, A)$, every nonzero $f \in \End(A)$ satisfies $e_\alpha(f^\dagger \circ f) \in \End(A)$, so $e_\alpha \langle f, f \rangle_{\mathrm{Ros}} \in \ZZ_{>0}$, giving $\lambda_1(M) \ge e_\alpha^{-1/2}$. Every Kuga--Satake isomorphism $\psi : (C^+(L), E_{\alpha,\epsilon}, L_{J_P}) \xrightarrow{\sim} (H_1(A,\ZZ), E_\mu, J_A)$ induces a $\ZZ$-algebra embedding $\iota_\psi : C^+(L)^{\mathrm{op}} \hookrightarrow \End(A)$ via $\iota_\psi(b) = \psi \circ R_b \circ \psi^{-1}$, determined by the $2g_L$ images $\iota_\psi(b_1), \dots, \iota_\psi(b_{2g_L})$, each of Rosati norm $\le R_{\max}(L, \alpha)$ by~\eqref{eq:rosati-norm}. Applying~\eqref{eq:ball-pack} to each basis element bounds the number of possible embeddings $\iota_\psi$ by
\begin{equation}\label{eq:NCl}
  N_{\mathrm{Cl}}(L, \alpha) \le \Bigl(2\sqrt{e_\alpha}\, R_{\max}(L, \alpha) + 1\Bigr)^{4g_L^2 \cdot 2g_L} = \Bigl(2\sqrt{e_\alpha}\, R_{\max}(L, \alpha) + 1\Bigr)^{8g_L^3}.
\end{equation}

\emph{Step 3 (Packing the $\Spin^+(V)$-invariant projector $\pi_0$).}
For each $v \in V$, define $\phi_v \in \End_\RR(C^+(V))$ by $\phi_v(x) := v \cdot x \cdot f_1$, and set $\Phi(V) := \{\phi_v : v \in V\}$. For all $v, w \in V$, $(\phi_v \circ \phi_w)(x) = Q(f_1) L_{vw}(x)$, and since $vw + wv = [v, w]_Q$, we have $\Tr_{C^+}(L_{vw}) = \frac{1}{2}\Tr_{C^+}(L_{[v, w]_Q}) = 2^m [v, w]_Q$, whence
\begin{equation}\label{eq:phi-trace}
  \Tr_{C^+(V)}(\phi_v \circ \phi_w) = 2^m Q(f_1)\,[v, w]_Q.
\end{equation}
Choose a $\ZZ$-basis $\{v_a\}_{a=1}^{m+2}$ of $L$ and dual basis $\{v^a\}_{a=1}^{m+2} \subset L^\vee \subseteq D_L^{-1} L$ ($[v_a, v^b]_Q = \delta_{ab}$), and define the projector $\pi_0 : \End_\RR(C^+(V)) \to \Phi(V)$ by
\begin{equation}\label{eq:pi0-def}
  \pi_0(T) := \frac{1}{2^m Q(f_1)} \sum_{a=1}^{m+2} \Tr_{C^+}(T \circ \phi_{v^a})\,\phi_{v_a}.
\end{equation}
We verify its four key properties:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item \emph{Projection:} By~\eqref{eq:phi-trace}, $\pi_0(\phi_w) = \sum_a [w, v^a]_Q \phi_{v_a} = \phi_w$ for all $w \in V$, so $\pi_0^2 = \pi_0$ and $\im(\pi_0) = \Phi(V)$.
  \item \emph{$\Spin^+(V)$-invariance and Hodge commutativity:} For every $g \in \Spin^+(V)$, $(L_g \circ \phi_v \circ L_g^{-1})(x) = (gvg^{-1})x f_1 = \phi_{\rho(g)(v)}(x)$ with $\rho(g) \in \SO^+(V)$, so $\Ad(L_g) \circ \pi_0 \circ \Ad(L_g)^{-1} = \pi_0$. By~\eqref{eq:JP-conj}, $v \mapsto J_P v J_P^{-1} \in \SO(V)$, hence $\pi_0$ commutes with $\Ad(L_{J_P})$.
  \item \emph{Integrality:} Since $D_L v^a \in L$ and $M_L = 2^m |Q(f_1)| D_L$, the scaled projector $M_L \pi_0$ satisfies $M_L \pi_0(T) = -\sum_a \Tr_{C^+}(T \circ \phi_{D_L v^a})\,\phi_{v_a}$ and hence maps $\End_\ZZ(C^+(L))$ into itself.
  \item \emph{Exact $P$-independent Frobenius norm:} At $P_0$, let $\{e_a\}_{a=1}^{m+2}$ be the orthogonal basis from Step~1 ($Q(e_1) = Q(e_2) = -1$, $Q(e_j) = +1$ for $j \ge 3$), whose dual basis for $[\cdot, \cdot]_Q$ is $e^a = \frac{1}{2} Q(e_a) e_a$. Using odd-element trace cyclicity, $\alpha f_1 = (f_1 f_2)f_1 = -f_1\alpha$, and $e_a J_0 = Q(e_a) J_0 e_a$ (checked directly: $-J_0 e_a$ for $a \in \{1, 2\}$ and $+J_0 e_a$ for $a \ge 3$), the $g_{P_0}$-adjoint $\phi_{e_a}^*$ satisfies
  \begin{align*}
    g_{P_0}(\phi_{e_a}(x), y)
    &= -\Tr_{C^+}(f_1 x^* e_a J_0 y \alpha) \\
    &= -\Tr_{C^+}\bigl(x^* (Q(e_a) J_0 e_a y)(-f_1\alpha)\bigr)
     = g_{P_0}\bigl(x, -Q(e_a)\phi_{e_a}(y)\bigr),
  \end{align*}
  yielding $\phi_{e_a}^* = -Q(e_a)\,\phi_{e_a} = -2\,\phi_{e^a}$ for $1 \le a \le m+2$. Consequently, for all $a, b$ and $T \in \End_\RR(C^+(V))$,
  \[
    \langle \phi_{e_a}, T \rangle_{g_{P_0}} = \Tr_{C^+}(\phi_{e_a}^* \circ T) = -2\,\Tr_{C^+}(T \circ \phi_{e^a}),
    \qquad
    \langle \phi_{e_a}, \phi_{e_b} \rangle_{g_{P_0}} = 2^{m+1}|Q(f_1)|\,\delta_{ab}.
  \]
  Substituting into~\eqref{eq:pi0-def} gives $\pi_0(T) = \sum_{a=1}^{m+2} \frac{\langle \phi_{e_a}, T \rangle_{g_{P_0}}}{\|\phi_{e_a}\|_{g_{P_0}}^2}\,\phi_{e_a}$, so $\pi_0$ is the exact $g_{P_0}$-orthogonal projection onto the $(m+2)$-dimensional subspace $\Phi(V)$, whence $\|\pi_0\|_{g_{P_0}}^2 = m + 2$. By the $\Spin^+(V)$-isometry~\eqref{eq:gP-isom} (and $g_P = g_{-P}$ on $X_L^-$),
  \begin{equation}\label{eq:S0-norm}
    \|M_L \pi_0\|_{g_P} = M_L\sqrt{m + 2} \qquad\text{for every } P \in X_L^\pm.
  \end{equation}
\end{enumerate}

Now let $W_\ZZ := \End_\ZZ(H_1(A, \ZZ)) \cong M_{2g_L}(\ZZ)$ and $\cE := \End_\ZZ(W_\ZZ)$ (rank $16g_L^4$). Let $J_\mu \in M_{2g_L}(\ZZ)$ be the skew-symmetric matrix of $E_\mu$ in a $\ZZ$-basis of $H_1(A, \ZZ)$, so $e_\alpha J_\mu^{-1} \in M_{2g_L}(\ZZ)$. The $E_\mu$-adjoint $T^\dagger := J_\mu^{-1} T^\top J_\mu$ defines the symmetric bilinear form $B_\mu(T_1, T_2) := \Tr_{H_1}(T_1^\dagger T_2) = \Tr_{H_1}(T_1^\top(J_\mu T_2 J_\mu^{-1}))$ on $W_\QQ$. Setting $\Theta_\mu(T) := J_\mu^{-1} T J_\mu$ and writing $S^\top \in \cE$ for the transpose with respect to the unimodular trace pairing $\Tr_{H_1}(T_1^\top T_2)$, the $B_\mu$-adjoint of any $S \in \cE$ is $S^\ddagger = \Theta_\mu \circ S^\top \circ \Theta_\mu^{-1}$, which satisfies $e_\alpha^2 S^\ddagger \in \cE$.

For the Weil metric $g_A(x, y) = E_\mu(x, J_A y)$, the $g_A$-adjoint of $T \in W_\RR$ is $T^* = J_A^{-1} T^\dagger J_A$, so the induced positive-definite Frobenius inner product on $W_\RR$ is $\langle T_1, T_2 \rangle_{g_A} = \Tr_{H_1}(T_1^* T_2) = B_\mu(T_1, \Ad(J_A)(T_2))$. Because $J_A^\dagger = J_A^{-1}$, we have $\Ad(J_A)^\ddagger = \Ad(J_A)^{-1}$. Hence for every $S$ in the Hodge sublattice
\[
  \cE_{\mathrm{Hodge}} := \bigl\{S \in \cE : S \circ \Ad(J_A) = \Ad(J_A) \circ S\bigr\},
\]
taking $B_\mu$-adjoints gives $S^\ddagger \circ \Ad(J_A) = \Ad(J_A) \circ S^\ddagger$, and therefore $\langle S(T_1), T_2 \rangle_{g_A} = \langle T_1, S^\ddagger(T_2) \rangle_{g_A}$, i.e., $S^* = S^\ddagger$ identically on $\cE_{\mathrm{Hodge}}$. Thus for every nonzero $S \in \cE_{\mathrm{Hodge}}$, $e_\alpha^2 \|S\|_{g_A}^2 = \Tr_W((e_\alpha^2 S^\ddagger) \circ S) \in \ZZ_{>0}$, giving $\lambda_1(\cE_{\mathrm{Hodge}}) \ge e_\alpha^{-1}$. Transporting $M_L \pi_0$ via $\psi$ yields $S_\psi \in \cE_{\mathrm{Hodge}}$ with $\|S_\psi\|_{g_A} = M_L\sqrt{m+2}$ by~\eqref{eq:S0-norm}. Applying~\eqref{eq:ball-pack} with $r_0 \le 16g_L^4$, $\rho = e_\alpha^{-1}$, and $R = M_L\sqrt{m+2}$ bounds the number of possible $S_\psi$ by
\begin{equation}\label{eq:Npi}
  N_\pi(L, \alpha) \le \Bigl(2 e_\alpha M_L \sqrt{m+2} + 1\Bigr)^{16 g_L^4}.
\end{equation}

\emph{Step 4 (Reconstruction of $(L, P)$ up to $\Orth^+(L)$ from $(A, \mu, \epsilon, \iota, \pi)$).}
Suppose $P_1, P_2 \in X_L^\epsilon$ admit isomorphisms $\psi_1, \psi_2 : (C^+(L), E_{\alpha,\epsilon}, L_{J_{P_j}}) \xrightarrow{\sim} (H_1(A,\ZZ), E_\mu, J_A)$ with $\iota_{\psi_1} = \iota_{\psi_2}$ and $S_{\psi_1} = S_{\psi_2}$. Set $\tau := \psi_2^{-1} \circ \psi_1 \in \Aut_\ZZ(C^+(L))$. Since $\tau$ commutes with all right multiplications $R_b$, we have $\tau = L_u$ for a unique unit $u = \tau(1) \in (C^+(L))^\times$, and $J_{P_2} = u J_{P_1} u^{-1}$. Because $\Ad(L_u)$ commutes with $\pi_0$, it preserves $\Phi(V)$; since right multiplication by $f_1$ is injective ($f_1^2 = Q(f_1) \neq 0$), this implies $\rho(u)(v) := u v u^{-1} \in V$ for all $v \in V$. Then $Q(\rho(u)(v)) = (uvu^{-1})^2 = Q(v)$, and because $u, u^{-1} \in C^+(L)$ and $C(L) \cap V = L$ (the degree-$1$ PBW summand over $\ZZ$), we obtain $\rho(u) \in \Orth(L)$. Finally,~\eqref{eq:JP-conj} and $J_{P_2} = u J_{P_1} u^{-1}$ imply $\rho(u)(P_1) = P_2$ preserving orientation (as $\rho(u)(e_{P_1})\rho(u)(f_{P_1}) = u J_{P_1} u^{-1} = J_{P_2}$); since $P_1, P_2$ lie in the same connected component $X_L^\epsilon$, $\rho(u)$ preserves $X_L^\pm$ and therefore belongs to $\Orth^+(L)$. Multiplying the $2$ choices of $\epsilon$ by~\eqref{eq:NCl} and~\eqref{eq:Npi} proves~\eqref{eq:NKS-bound}.
\end{proof}

\subsection{Unified Explicit Congruence Containment for Spin Level Subgroups}\label{subsec:spin-cong}

Both our integral K3 descent (Lemma~\ref{lem:k3-ks}) and our characteristic-zero hyperk\"ahler descent (Lemma~\ref{lem:hk-ks}) rely on the exact same explicit index bound for the adjoint image of a spin level-$\ell_0$ subgroup inside the discriminant kernel. We prove it once in full generality.

\begin{lemma}[Explicit congruence containment for Spin level subgroups]\label{lem:spin-cong}
Let $(L, Q)$ be a non-degenerate quadratic lattice over $\ZZ$ of rank $r \ge 3$ and discriminant $D_L = [L^\vee : L]$. Let $\ell_0 = \ell_0(D_L)$ be the smallest odd prime not dividing $2D_L$ (so $3 \le \ell_0 \le 2D_L + 3$), and set $M_0(L) := 32\,\ell_0 D_L^2$. Define the discriminant kernel $K_L := \{g \in \SO(L)(\widehat{\ZZ}) : g \text{ acts trivially on } L^\vee/L\}$, the spin level-$\ell_0$ subgroup (with $\GSpin(L)(\ZZ_p) := \GSpin(L)(\QQ_p) \cap C^+(L \otimes \ZZ_p)^\times$)
\[
  \widetilde{K}_L(\ell_0) := \ker\bigl(\GSpin(L)(\widehat{\ZZ}) \to \GSpin(L)(\ZZ/\ell_0\ZZ)\bigr),
  \qquad
  K_L^{\mathrm{ad}}(\ell_0) := \ad\bigl(\widetilde{K}_L(\ell_0)\bigr),
\]
and the principal congruence subgroup $\Gamma_L(M_0(L)) := \ker(\SO(L)(\widehat{\ZZ}) \to \GL(L/M_0(L)L))$. Then:
\begin{equation}\label{eq:spin-cong}
  \Gamma_L\big(M_0(L)\big) \subseteq K_L^{\mathrm{ad}}(\ell_0) \subseteq K_L.
\end{equation}
In particular, $[K_L : K_L^{\mathrm{ad}}(\ell_0)] \le [\SO(L)(\widehat{\ZZ}) : \Gamma_L(M_0(L))] \le |\GL_r(\ZZ/M_0(L)\ZZ)| \le M_0(L)^{r^2}$.
\end{lemma}

\begin{proof}
We first verify $K_L^{\mathrm{ad}}(\ell_0) \subseteq K_L$ directly: for any prime $p$, any $u \in \GSpin(L)(\ZZ_p) \subset C^+(L \otimes \ZZ_p)^\times$, and any $w \in L^\vee \otimes \ZZ_p$, write $u^{-1} \in C^+(L \otimes \ZZ_p)$ as a $\ZZ_p$-linear combination of even products $x_1 \cdots x_{2k}$ ($x_j \in L \otimes \ZZ_p$). Since $wx + xw = [w, x]_Q \in \ZZ_p$ for all $x \in L \otimes \ZZ_p$, we have $w x_1 x_2 - x_1 x_2 w = [w, x_1]_Q x_2 - x_1[w, x_2]_Q \in L \otimes \ZZ_p$, and by induction on $k$, $w u^{-1} - u^{-1} w \in C^-(L \otimes \ZZ_p)$. Thus $u w u^{-1} - w = u(w u^{-1} - u^{-1} w) \in C(L \otimes \ZZ_p) \cap (L \otimes \QQ_p) = L \otimes \ZZ_p$, showing $\ad(\GSpin(L)(\widehat{\ZZ})) \subseteq K_L$.

We now prove $\Gamma_L(M_0(L)) \subseteq K_L^{\mathrm{ad}}(\ell_0)$ prime-by-prime:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{For $p \nmid 2\ell_0 D_L$:} $L \otimes \ZZ_p$ is unimodular and $p$ is odd, so $\GSpin(L \otimes \ZZ_p) \to \SO(L \otimes \ZZ_p)$ is surjective by $H^1_{\et}(\Spec \ZZ_p, \mathbb{G}_m) = 0$; hence $K_L^{\mathrm{ad}}(\ell_0)_p = \SO(L \otimes \ZZ_p) = K_{L, p}$.
  \item \emph{For $p = \ell_0$ ($\ell_0 \nmid 2D_L$ odd):} $\Spin(L \otimes \ZZ_{\ell_0}) \to \SO(L \otimes \ZZ_{\ell_0})$ is finite \'etale with kernel $\{\pm 1\}$ of order $2$ coprime to $\ell_0$, so the pro-$\ell_0$ kernel $\Gamma_L(\ell_0)_{\ell_0}$ lifts uniquely into $\widetilde{K}_L(\ell_0)_{\ell_0}$. Since $\ell_0 \mid M_0(L)$, $\Gamma_L(M_0(L))_{\ell_0} \subseteq K_L^{\mathrm{ad}}(\ell_0)_{\ell_0}$.
  \item \emph{For $p \mid 2D_L$:} Set $N_2 := 32 D_L$ if $p = 2$, and $N_p := p D_L$ if $p \mid D_L$ is odd; in both cases $v_p(N_p) \le v_p(M_0(L))$ (for $p = 2$, $5 + v_2(D_L) \le 5 + 2v_2(D_L)$; for odd $p \mid D_L$, $1 + v_p(D_L) \le 2v_p(D_L)$). For any $g \in \SO(L \otimes \ZZ_p)$ with $g \equiv I \pmod{N_p}$, the $p$-adic logarithm $B := \log(g) = \sum_{k=1}^\infty \frac{(-1)^{k-1}}{k}(g - I)^k$ converges in $16 D_L \cdot \fso(L \otimes \ZZ_2)$ for $p = 2$ (as $v_2(N_2^k/k) = k(5 + v_2(D_L)) - v_2(k) \ge 4 + v_2(D_L)$ for all $k \ge 1$) and in $p D_L \cdot \fso(L \otimes \ZZ_p)$ for odd $p \mid D_L$ (as $v_p(N_p^k/k) = k(1 + v_p(D_L)) - v_p(k) \ge 1 + v_p(D_L)$ since $v_p(k) \le \frac{k-1}{p-1} \le \frac{k-1}{2}$). Fix a $\ZZ$-basis $\{e_1, \dots, e_r\}$ of $L$ and dual basis $\{e^1, \dots, e^r\} \subset D_L^{-1} L$ ($[e_i, e^j]_Q = \delta_{ij}$), and set
  \[
    \widetilde{B} := \frac{1}{2}\sum_{i=1}^r (B e_i)\, e^i \in C^+(L \otimes \QQ_p).
  \]
  Then $\widetilde{B} \in 8 C^+(L \otimes \ZZ_2) \subset 4 C^+(L \otimes \ZZ_2)$ for $p = 2$ and $\widetilde{B} \in p C^+(L \otimes \ZZ_p)$ for odd $p \mid D_L$. Using $e^i v + v e^i = [e^i, v]_Q$ and skew-symmetry $[B e_i, v]_Q = -[e_i, Bv]_Q$, we obtain for all $v \in L \otimes \QQ_p$:
  \[
    [\widetilde{B}, v] = \frac{1}{2}\sum_{i=1}^r \Big([e^i, v]_Q (B e_i) - [B e_i, v]_Q e^i\Big) = Bv,
    \qquad
    \widetilde{B}^* = \frac{1}{2}\Tr(B) - \widetilde{B} = -\widetilde{B}.
  \]
  Because $v_p(k!) < k/(p-1)$, $u := \exp(\widetilde{B})$ converges in $1 + 4 C^+(L \otimes \ZZ_2)$ (resp.\ $1 + p C^+(L \otimes \ZZ_p)$), satisfies $u^* u = 1$ and $\ad(u) = \exp(B) = g$, hence $u \in \Spin(L \otimes \ZZ_p) \subset \widetilde{K}_L(\ell_0)_p$ and $g \in K_L^{\mathrm{ad}}(\ell_0)_p$.
\end{itemize}
This proves~\eqref{eq:spin-cong} and the index bound.
\end{proof}

\section{Polarized K3 Surfaces and Unpolarized Enriques Surfaces}\label{sec:k3-enriques}

\subsection{Effective Kuga--Satake Descent and Even-Factor Identification for K3 Surfaces}\label{subsec:k3-ks}

Following Madapusi Pera~\cite[\S 2.3, \S 2.10]{MP15}, equip the K3 lattice $N := U^{\oplus 3} \oplus E_8^{\oplus 2}$ with the negative of the cup-product pairing (so $E_8$ is positive-definite, $N$ has signature $(19, 3)$, and $[e, f]_Q = 1$, $Q(e) = Q(f) = 0$ on each hyperbolic plane $U = \ZZ e \oplus \ZZ f$). For $d \in \ZZ_{\ge 1}$, a primitive quasi-polarization $\xi$ of degree $2d$ has $[c_1(\xi), c_1(\xi)]_Q = -2d$, i.e., $Q(c_1(\xi)) = -d$, and its orthogonal complement is isometric to
\[
  L_d := \langle e - df \rangle^\perp \subset N \;\cong\; U^{\oplus 2} \oplus E_8^{\oplus 2} \oplus \langle +2d \rangle_{\mathrm{bilin}},
\]
a quadratic lattice of rank $21$, signature $(19, 2)$ ($m = 19$, $g_{L_d} = 2^{19}$), and discriminant $D_{L_d} = 2d$. Fix once and for all orthogonal vectors $f_1 := u_1 - v_1$ and $f_2 := u_2 - v_2$ in the two hyperbolic planes $U^{\oplus 2} \subset L_d$; then
\[
  Q(f_1) = Q(f_2) = -1, \qquad [f_1, f_2]_Q = 0, \qquad \alpha := f_1 f_2 \in C^+(L_d), \qquad \alpha^2 = -1.
\]
Hence $\alpha^{-1} = -\alpha \in C^+(L_d)$ integrally, every prime divisor of the Pfaffian $\Delta_\alpha(d)$ of $E_{\alpha,+}$ on $C^+(L_d)$ divides $2d$, and the constant $M_{L_d}$ of Theorem~\ref{thm:dsp} equals $2^{19}\cdot 1 \cdot 2d = 2^{20} d$.

\begin{lemma}[Effective Kuga--Satake field of definition, even-factor identification, and good-reduction transfer]\label{lem:k3-ks}
Let $K$ be a number field of degree $D = [K:\QQ]$, $S \subset M_K^0$ finite, and $d \ge 1$. Let $\ell_0 = \ell_0(d)$ be the smallest odd prime not dividing $2d$ (so $\ell_0 \le 2d + 3$), set $M_0(d) := 128\,\ell_0 d^2 = 32\,\ell_0 D_{L_d}^2$, and put $S' := S_{2\ell_0 d}$. Then for every primitively (quasi-)polarized K3 surface $(X, \xi)/K$ of degree $2d$ with good reduction outside $S$, there exist a finite extension $L_1/K$ and a polarized abelian variety $(A^+, \mu_\alpha)$ of dimension $2^{19}$ and Pfaffian polarization degree $\Delta_\alpha(d)$ defined over $L_1$ such that:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
  \item $[L_1 : K] \le M_{\KS}(d) := 2(\ell_0 - 1)\,M_0(d)^{441} = 2(\ell_0 - 1)(128\,\ell_0 d^2)^{441}$, and $L_1/K$ is unramified outside $S'$ (hence $L_1 \in \cF(K, S', M_{\KS}(d))$);
  \item for every embedding $\sigma : L_1 \hookrightarrow \CC$, the complex polarized abelian variety $(A^+_\sigma(\CC), \mu_{\alpha,\sigma})$ is isomorphic to $(\KS^+(L_d, P_\sigma), E_{\alpha,\epsilon_\sigma})$ where $P_\sigma \in X_{L_d}^{\epsilon_\sigma}$ ($\epsilon_\sigma \in \{\pm 1\}$) is the period point of $(X_\sigma, \xi_\sigma)$;
  \item $A^+$ has good reduction outside $S_1 := \{w \in M_{L_1}^0 : w \mid v \text{ for some } v \in S'\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1 (Image level $K^{\mathrm{ad}}(\ell_0)$, index bound, and the polarized even factor $A^+$).}
Let $\sfM_{2d}$ denote the Deligne--Mumford moduli stack over $\ZZ[1/2]$ of primitively quasi-polarized K3 surfaces of degree $2d$~\cite[\S 2.1]{MP15}, and let $\tilde{\sfM}_{2d} \to \sfM_{2d}$ be the finite \'etale $2$-fold orientation cover parametrizing isometric trivializations of $\det(\mathbf{P}^2_2)$~\cite[\S 4.1]{MP15}. Because $L_d$ has cyclic discriminant $D_{L_d} = 2d$ and is self-dual at every prime $p \nmid 2d$, the orthogonal Shimura stack $\Sh(L_d)$ admits a smooth integral canonical model $\sS(L_d)$ over $\ZZ[1/(2d)]$~\cite[Theorem~3.6]{MP15}, \cite[Theorem~4.4]{MP16}, and the Kuga--Satake period map extends to an \'etale morphism $\iota^{\KS} : \tilde{\sfM}_{2d} \to \sS(L_d)$ over $\ZZ[1/(2d)]$~\cite[Proposition~4.7, Theorem~4.8]{MP15}.

Applying Lemma~\ref{lem:spin-cong} to $(L_d, Q)$ ($r = 21$, $D_{L_d} = 2d$, $M_0(L_d) = M_0(d)$) gives $\Gamma_{L_d}(M_0(d)) \subseteq K^{\mathrm{ad}}(\ell_0) \subseteq K_{L_d}$ and the explicit index bound $[K_{L_d} : K^{\mathrm{ad}}(\ell_0)] \le M_0(d)^{441}$, where $\widetilde{K}(\ell_0) := \widetilde{K}_{L_d}(\ell_0)$ and $K^{\mathrm{ad}}(\ell_0) := K_{L_d}^{\mathrm{ad}}(\ell_0)$. Because $\widetilde{K}(\ell_0)_p = \GSpin(L_d)(\ZZ_p)$ and $K^{\mathrm{ad}}(\ell_0)_p = K_{L_d, p}$ are hyperspecial at every prime $p \nmid 2\ell_0 d$, both $\sS_{K^{\mathrm{ad}}(\ell_0)}(L_d) \to \sS(L_d)$ and the $\GSpin$-to-$\SO$ cover $\widetilde{\sS}_{\widetilde{K}(\ell_0)}(L_d) \to \sS_{K^{\mathrm{ad}}(\ell_0)}(L_d)$ are finite \'etale over $\ZZ[1/(2\ell_0 d)]$~\cite[\S 3.1--3.2, \S 3.4]{MP15}, \cite[\S 3.2, Theorem~4.4]{MP16}. Because $\ell_0 \ge 3$ is odd, both $\widetilde{K}(\ell_0)$ and $K^{\mathrm{ad}}(\ell_0)$ are neat (by Minkowski's torsion-freeness theorem modulo $\ell_0$), so both spaces are smooth schemes; moreover, since $\GSpin(L_d)(\QQ) \to \SO(L_d)(\QQ)$ and $\GSpin(L_d)(\AAf) \to \SO(L_d)(\AAf)$ are surjective by Hilbert's Theorem~90 ($H^1(-, \mathbb{G}_m) = 0$) and $K^{\mathrm{ad}}(\ell_0) = \ad(\widetilde{K}(\ell_0))$, the central idele group $\AAf^\times$ acts transitively on each geometric fiber of $\widetilde{\sS}_{\widetilde{K}(\ell_0)}(L_d)(\CC) \to \sS_{K^{\mathrm{ad}}(\ell_0)}(L_d)(\CC)$ modulo $\QQ^\times(\widetilde{K}(\ell_0) \cap \AAf^\times)$ (every scalar $q \in \QQ^\times$, including $-1$, fixes every oriented plane $P \in X_{L_d}$). Hence the central covering degree obeys
\[
  \deg\bigl(\widetilde{\sS}_{\widetilde{K}(\ell_0)}(L_d) \to \sS_{K^{\mathrm{ad}}(\ell_0)}(L_d)\bigr)
  \le \bigl|\AAf^\times / \QQ^\times(\widetilde{K}(\ell_0) \cap \AAf^\times)\bigr|
  = \bigl|(\ZZ/\ell_0\ZZ)^\times / \{\pm 1\}\bigr|
  = \frac{\ell_0 - 1}{2} \le \ell_0 - 1.
\]
Define $\cT := \widetilde{\sS}_{\widetilde{K}(\ell_0)}(L_d) \times_{\sS(L_d)} \tilde{\sfM}_{2d}$. Then $\cT \to \sfM_{2d}$ is finite \'etale over $\ZZ[1/(2\ell_0 d)]$ of degree $\le 2(\ell_0 - 1)M_0(d)^{441} = M_{\KS}(d)$ (the factor $2$ being the orientation cover).

Over $\widetilde{\sS}_{\widetilde{K}(\ell_0)}(L_d)$, the universal Kuga--Satake abelian scheme $A^{\KS}$ of relative dimension $2^{20}$ carries a $\GSpin(L_d)$-equivariant right $C(L_d)$-action and $\ZZ/2\ZZ$-grading~\cite[\S 3.4]{MP15}, \cite[\S 1.2, \S 3.4, \S 4.5]{MP16}. Because $C(L_d) = C^+(L_d) \oplus C^-(L_d)$ splits integrally over $\ZZ$, the even-grading projection is an integral $\GSpin(L_d)$-equivariant idempotent endomorphism $e_+ \in \End_{\widetilde{\sS}_{\widetilde{K}(\ell_0)}}(A^{\KS})$, splitting $A^{\KS} = A^+ \times A^-$ with $\dim A^+ = 2^{19}$. Pulling back the $K$-point $x : \Spec K \to \sfM_{2d, \QQ}$ defined by $(X, \xi)$ along $\cT_\QQ \to \sfM_{2d, \QQ}$ and picking a connected component yields a finite extension $L_1/K$ of degree $[L_1 : K] \le M_{\KS}(d)$ with lift $\tilde{x} : \Spec L_1 \to \cT_\QQ$, defining $A^+_{L_1} := \tilde{x}^* A^+$ over $L_1$.

\emph{Step 2 (Exact integral-lattice matching on every connected component and universal polarization $\mu_\alpha$).}
Over $\CC$, the points of $\widetilde{\sS}_{\widetilde{K}(\ell_0)}(L_d)(\CC)$ are $\GSpin(L_d)(\QQ)\backslash(X_{L_d} \times \GSpin(L_d)(\AAf)/\widetilde{K}(\ell_0))$. On the hyperbolic plane $U_1 = \ZZ u_1 \oplus \ZZ v_1 \subset L_d$ ($Q(u_1) = Q(v_1) = 0$, $[u_1, v_1]_Q = +1$), for every prime $p$ and $u \in \ZZ_p^\times$, the elements $w_1 := u_1 + v_1$ ($Q(w_1) = 1$) and $v_u := u_1 + u v_1$ ($Q(v_u) = u$) satisfy $g_u := w_1 v_u \in \GSpin(L_d)(\ZZ_p)$ with spinor norm $\nu(g_u) = g_u^* g_u = u$ (and likewise over $\QQ$, $\nu(\GSpin(L_d)(\QQ)) = \QQ^\times$). Hence $\nu : \GSpin(L_d)(\widehat{\ZZ}) \to \widehat{\ZZ}^\times$ is surjective. Because $\AAf^\times = \QQ_{>0}^\times \widehat{\ZZ}^\times$ and $\Spin(L_d)$ is simply connected and noncompact at $\infty$ (signature $(19, 2)$), strong approximation gives $\GSpin(L_d)(\AAf) = \GSpin(L_d)(\QQ)\cdot \GSpin(L_d)(\widehat{\ZZ})$.

Therefore every point $(P, g_f) \in X_{L_d} \times \GSpin(L_d)(\AAf)$ with $g_f \in \GSpin(L_d)(\widehat{\ZZ})$ (or more generally any $(P, g_f)$ mapping to $x_\sigma \in \sS(L_d)(\CC)$, where $\ad(g_f) \in K_{L_d}$ by construction) is $\GSpin(L_d)(\QQ)$-equivalent via $\gamma \in \GSpin(L_d)(\QQ)$ to a pair $(P_\sigma, g_f')$ with $g_f' \in \GSpin(L_d)(\widehat{\ZZ})$: since $\ad(g_f), \ad(g_f') \in K_{L_d}$ by Lemma~\ref{lem:spin-cong}, we have $\ad(\gamma) \in \SO(L_d)(\QQ) \cap K_{L_d} = \widetilde{\SO}(L_d)$, so $P_\sigma = \ad(\gamma)^{-1}P$ stays in the $\widetilde{\Orth}(L_d)$-period orbit of $(X_\sigma, \xi_\sigma)$. Since $g_f'$ acts integrally on $C^+(L_d \otimes \widehat{\ZZ})$, we have $g_f' C^+(L_d \otimes \widehat{\ZZ}) = C^+(L_d \otimes \widehat{\ZZ})$ identically, so on \emph{every} connected component of $\widetilde{\sS}_{\widetilde{K}(\ell_0)}(L_d)(\CC)$, the Betti lattice $H_1(A^+_\sigma(\CC), \ZZ) = C^+(L_d \otimes \QQ) \cap g_f' C^+(L_d \otimes \widehat{\ZZ})$ equals $C^+(L_d)$ verbatim, identifying $A^+_\sigma(\CC) \cong \KS^+(L_d, P_\sigma)$~\cite[\S 3.4, Proposition~4.3]{MP15}, \cite[\S 3.4]{MP16}.

By~\cite[Lemma~1.7, \S 3.5]{MP16}, the symplectic form $E_{\alpha,\epsilon}$~\eqref{eq:Ealpha} satisfies $E_{\alpha,\epsilon}(gx, gy) = \nu(g)\,E_{\alpha,\epsilon}(x, y)$ for all $g \in \GSpin(L_{d,\QQ})$. Hence $E_{\alpha,\epsilon}$ defines a $\QQ$-rational morphism of Shimura varieties $\widetilde{\sS}_{\widetilde{K}(\ell_0)}(L_d)_\QQ \to \Sh(\GSp(C^+(L_d), E_{\alpha,+}), \Omega^\pm)$ (just as in~\cite[\S 3.5]{MP16}) and equips the universal abelian scheme $A^+ \to \widetilde{\sS}_{\widetilde{K}(\ell_0)}(L_d)_\QQ$ with a universal $\QQ$-rational polarization $\mu_\alpha^{\mathrm{univ}}$ of Pfaffian degree $\Delta_\alpha(d)$. Pulling back along $\tilde{x} : \Spec L_1 \to \cT_\QQ$ defines the $L_1$-rational polarization $\mu_\alpha := \tilde{x}^* \mu_\alpha^{\mathrm{univ}}$ on $A^+_{L_1}$. At \emph{every} complex embedding $\sigma : L_1 \hookrightarrow \CC$, representing $\tilde{x}_\sigma$ by $(P_\sigma, g_f')$ with $g_f' \in \GSpin(L_d)(\widehat{\ZZ})$ ensures that $\nu(g_f') \in \widehat{\ZZ}^\times$; thus the induced alternating form on $H_1(A^+_\sigma(\CC), \ZZ) = C^+(L_d)$ equals $c\,E_{\alpha,\epsilon}$ with a positive rational scalar $c \in \QQ_{>0} \cap \widehat{\ZZ}^\times = \{1\}$, i.e., $E_{\alpha,\epsilon}$ identically. This proves~(2).

\emph{Step 3 (Local complete unramified DVR flop argument, fiberwise primitivity, and good reduction).}
Spread $(X, \xi)$ out over $\cO_{K, S''}$ for some finite set $S'' \supseteq S'$. For every $v \notin S''$, $x$ already extends to $\Spec \cO_{K,v} \to \sfM_{2d}$. For each of the finitely many places $v \in S'' \setminus S'$ (with residue characteristic $p := \charac(k(v)) \nmid 2\ell_0 d$), $X_{K_v}$ admits a smooth proper algebraic space model $\cX_v \to \Spec \cO_{K,v}$. Base-change $\cX_v$ to the \emph{complete} strictly henselian DVR $R_v := \widehat{\cO}_{K_v}^{\mathrm{sh}}$ (fraction field $F_v := \Frac(R_v) = \widehat{K_v^{\mathrm{unr}}}$, algebraically closed residue field $\overline{k(v)}$ of characteristic $p \nmid 2\ell_0 d$). By Hensel's lemma, a $\overline{k(v)}$-point of the smooth special fiber lifts to an $R_v$-section, so $X(F_v) \neq \emptyset$ and $\xi$ is represented by a big-and-nef invertible sheaf $\cL \in \Pic(X_{F_v})$ with $\cL^2 = 2d > 0$. By Riemann--Roch on a K3 surface, $h^0(X_{F_v}, \cL) \ge 2 + d \ge 3$, so $\cL$ is effective and its specialization $\cL_0$ to the special fiber $\cX_{v,0}$ is effective with $\cL_0^2 = 2d > 0$.

If $\cL_0$ is not nef, pick an irreducible curve $C \subset \cX_{v,0}$ with $\cL_0 \cdot C < 0$. Since any irreducible curve with $C^2 \ge 0$ is nef, $\cL_0 \cdot C < 0$ forces $C^2 < 0$, and adjunction $p_a(C) = 1 + C^2/2 \ge 0$ yields $C^2 = -2$. Fix an ample invertible sheaf $\cH$ on the projective generic fiber $X_{F_v}$ (with specialization $\cH_0$), and choose an integer $k \ge 1$ large enough that $(k\cL_0 + \cH_0) \cdot C < 0$. Then $\cM := \cL^{\otimes k} \otimes \cH$ is ample on $X_{F_v}$ with $\cM_0 \cdot C < 0$, so Liedtke--Matsumoto~\cite[Proposition~4.2]{LM18} applies directly to $\cM$ over the complete DVR $R_v$ to produce the elementary flop $\cX_v \dashrightarrow \cX_v'$ along $C$. By~\cite[Lemma~4.3]{LM18}, this flop transforms $\cL_0$ by the Picard--Lefschetz reflection $s_C(\cL_0) = \cL_0 + (\cL_0 \cdot C)C$, preserving $(\cL_0')^2 = 2d$ and effectiveness (by upper semicontinuity of $h^0$) while strictly decreasing $\cL_0 \cdot A_0 \in \ZZ_{>0}$ for any fixed ample divisor $A_0$ on the canonically identified special fiber $\cX_{v,0}' \cong \cX_{v,0}$. By~\cite[Lemma~4.4 and Proposition~4.5]{LM18}, any such sequence of reflections terminates after finitely many flops in a smooth proper algebraic space model $\cX_v^+ \to \Spec R_v$ on which the unique extension $\cL^+$ has big-and-nef specialization $\cL_0^+$ on the geometric special fiber $\cX_{v,0}^+$.

We verify that $\cL_0^+$ is primitive in $\Pic(\cX_{v,0}^+)$: suppose $\cL_0^+ \cong \cM^{\otimes q}$ for a prime $q$ and $\cM \in \Pic(\cX_{v,0}^+)$. If $q = p$, then $2d = (\cL_0^+)^2 = p^2 \cM^2$, contradicting $p \nmid 2d$. If $q \neq p$, smooth and proper base change identifies $H^2_{\et}(X_{\overline{F_v}}, \mu_q) \xrightarrow{\sim} H^2_{\et}(\cX_{v,0}^+, \mu_q)$ sending $c_1(\cL) \bmod q$ to $c_1(\cL_0^+) \bmod q = 0$; by injectivity of the Kummer map $\Pic(X_{\overline{F_v}})/q\Pic(X_{\overline{F_v}}) \hookrightarrow H^2_{\et}(X_{\overline{F_v}}, \mu_q)$, this implies $\cL \in q\Pic(X_{\overline{F_v}})$, contradicting geometric primitivity of $\xi$. Thus $(\cX_v^+, \cL^+)$ defines a morphism $x_v : \Spec R_v \to \sfM_{2d}$ extending $x_{F_v}$.

Because $\cT \to \sfM_{2d}$ is finite \'etale over $\ZZ[1/(2\ell_0 d)]$, $p \nmid 2\ell_0 d$, and $R_v$ is strictly henselian, $\cT \times_{\sfM_{2d}} \Spec R_v$ is a finite disjoint union of copies of $\Spec R_v$. Consequently:
\begin{itemize}[leftmargin=1.5em]
  \item Every place $w \mid v$ of $L_1$ embeds as $L_{1,w} \subseteq F_v = \widehat{K_v^{\mathrm{unr}}}$; since $L_{1,w}/K_v$ is a finite extension of complete discrete valuation fields contained in $\widehat{K_v^{\mathrm{unr}}}$, its ramification index is $e(w \mid v) = 1$, proving $L_1/K$ is unramified outside $S'$.
  \item The lift $\tilde{x}_{F_v}$ extends to $\Spec R_v \to \cT$, so pulling back $A^+ \to \cT$ extends $A^+_{F_v}$ to an abelian scheme over $R_v$. Since $I_w \cong \Gal(\overline{F_v}/F_v)$ therefore acts trivially on $A^+[n](\overline{F_v})$ for every $n$ invertible at $w$, the N\'eron--Ogg--Shafarevich criterion~\cite[Theorem~1]{ST68} gives good reduction of $A^+$ at $w$. \qedhere
\end{itemize}
\end{proof}

\subsection{Proof of Theorem~\texorpdfstring{\ref{thm:k3}}{1.1}}\label{subsec:proof-k3}

\begin{proof}[Proof of Theorem~\ref{thm:k3}]
Let $(X, \xi)/K$ be a primitively (quasi-)polarized K3 surface of degree $2d$ with good reduction outside $S$, and let $\ell_0 = \ell_0(d) \le 2d + 3$, $S' = S_{2\ell_0 d}$, $M_{\KS}(d) = 2(\ell_0 - 1)(128\,\ell_0 d^2)^{441}$, $L_1/K$, $S_1$, and $(A^+, \mu_\alpha)$ be as in Lemma~\ref{lem:k3-ks}. By~\eqref{eq:Sm-shift} and~\eqref{eq:comp-base-change}, since $[L_1 : K] \le M_{\KS}(d)$ and $L_1/K$ is unramified outside $S'$,
\begin{equation}\label{eq:Ntilde-K3}
  \cN_{L_1, S_1} \le 2\cN_{K, S'} + 2M_{\KS}(d) \le 2\cN_{K, S} + 2\log(2\ell_0 d) + 2M_{\KS}(d) =: \widetilde{\cN}(d, \cN_{K, S}).
\end{equation}

\emph{Step 1 (Effective Kuga--Satake height bound---Part~(1)).}
Applying~\eqref{eq:comp-hF} (with $k = 1$, $g = 2^{19}$, and field degree $[L_1 : \QQ] \le M_{\KS}(d)D$) to $A^+/L_1$ over $S_1$ yields
\begin{align*}
  h_F(A^+) &\le H_{\mathrm{Fal}}\bigl(2^{19}, M_{\KS}(d)D, 1, \widetilde{\cN}(d, \cN_{K, S})\bigr) \\
  &= \frac{2^{19}+1}{2}\,\widetilde{\cN}(d, \cN_{K, S}) + C_{\mathrm{Ht}}\bigl(2^{19}, 1, M_{\KS}(d)D\bigr) + 2^{18}\log\pi.
\end{align*}
Since $\cN_{K, S} \ge 1$, this is bounded by $\Psi_{\mathrm{K3}}(d, D)\cdot \cN_{K, S}$ for the explicitly computable function
\[
  \Psi_{\mathrm{K3}}(d, D) := (2^{19} + 1)\bigl(1 + \log(2\ell_0 d) + M_{\KS}(d)\bigr) + C_{\mathrm{Ht}}\bigl(2^{19}, 1, M_{\KS}(d)D\bigr) + 2^{18}\log\pi.
\]

\emph{Step 2 (Counting geometric isomorphism classes of $(X_{\overline{K}}, \xi)$).}
By Section~\ref{subsec:companion}(2), there are at most $\cN_{\mathrm{fld}}^{\mathrm{mon}}(D, \cN_{K, S'}, M_{\KS}(d))$ possibilities for $L_1 \in \cF(K, S', M_{\KS}(d))$. Fix one such field $L_1$. Every prime divisor of the Pfaffian $\Delta_\alpha(d)$ divides $2d$, so $(S_1)_{2\Delta_\alpha(d)} = S_1$ identically. By~\cite[Theorem~1.1]{Goe26a} applied to polarized abelian varieties of dimension $2^{19}$ and Pfaffian $\Delta_\alpha(d)$ over $L_1$ with good reduction outside $S_1$, the number of $L_1$-isomorphism classes (hence $\CC$-isomorphism classes under a fixed embedding $\overline{K} \hookrightarrow \CC$) of pairs $(A^+, \mu_\alpha)$ is at most
\[
  \cB_{\mathrm{pol}}\Bigl(2^{19},\, M_{\KS}(d)D,\, \Delta_\alpha(d),\, \widetilde{\cN}(d, \cN_{K, S})\Bigr).
\]

Now fix one complex polarized abelian variety $(A, \mu)$ of dimension $2^{19}$ and Pfaffian $\Delta_\alpha(d)$. We bound the number of $\overline{K}$-isomorphism classes of primitively (quasi-)polarized K3 surfaces $(X_{\overline{K}}, \xi)$ of degree $2d$ satisfying $(A^+(\CC), \mu_\alpha) \cong (A, \mu)$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item By Lemma~\ref{lem:k3-ks}(2), $(A^+(\CC), \mu_\alpha) \cong (\KS^+(L_d, P), E_{\alpha,\epsilon})$ verbatim. By Theorem~\ref{thm:dsp} applied to $(L_d, \alpha)$ ($m = 19$, $g_{L_d} = 2^{19}$, $Q(f_1) = Q(f_2) = -1$, $D_{L_d} = 2d$, $M_{L_d} = 2^{20}d$), the period points $P \in X_{L_d}$ fall into at most $N_{\KS}(L_d, \alpha)$ orbits under $\Orth^+(L_d)$ (hence under $\Orth(L_d)$).
  \item By Nikulin's gluing criterion~\cite[Proposition~1.5.1]{Nik80}, an isometry $\sigma \in \Orth(L_d)$ extends to an isometry of $H^2(X_\CC, \ZZ) \cong N$ fixing $c_1(\xi)$ if and only if $\sigma$ acts trivially on the discriminant group $L_d^\vee/L_d \cong \ZZ/2d\ZZ$. Hence the discriminant kernel $\widetilde{\Orth}(L_d) = \ker(\Orth(L_d) \to \Orth(\ZZ/2d\ZZ))$ has index $[\Orth(L_d) : \widetilde{\Orth}(L_d)] \le |\Orth(\ZZ/2d\ZZ)| \le 2d$, so each $\Orth(L_d)$-orbit splits into at most $2d$ orbits under $\widetilde{\Orth}(L_d)$.
  \item Suppose $(X_1, \xi_1)$ and $(X_2, \xi_2)$ lie in the same $\widetilde{\Orth}(L_d)$-orbit, giving a Hodge isometry $\widetilde{\sigma} : H^2(X_{1,\CC}, \ZZ) \xrightarrow{\sim} H^2(X_{2,\CC}, \ZZ)$ with $\widetilde{\sigma}(c_1(\xi_1)) = c_1(\xi_2)$. Because both classes are big and nef with self-intersection $2d > 0$, $\widetilde{\sigma}$ maps the positive cone of $X_1$ to that of $X_2$. The finite Weyl group $W(R_2)$ generated by reflections in $R_2 := \{\delta \in \NS(X_{2,\CC}) : \delta^2 = -2,\ \delta \cdot c_1(\xi_2) = 0\}$ acts transitively on the chambers of the positive cone whose closures contain $c_1(\xi_2)$ while fixing $c_1(\xi_2)$. Composing $\widetilde{\sigma}$ with a suitable $w \in W(R_2)$ yields an effective Hodge isometry $w \circ \widetilde{\sigma}$ sending $c_1(\xi_1)$ to $c_1(\xi_2)$. By the Strong Global Torelli Theorem for K3 surfaces~\cite{PSS71,BR75}, \cite[Chapter~7, Theorem~5.3]{Huy16}, there is a unique isomorphism $f : X_{2,\CC} \xrightarrow{\sim} X_{1,\CC}$ inducing $f^* = w \circ \widetilde{\sigma}$ on $H^2$ (and hence $f^*\xi_1 = \xi_2$, descending from $\CC$ to $\overline{K}$ since $\underline{\Isom}((X_{2,\overline{K}}, \xi_2), (X_{1,\overline{K}}, \xi_1))$ is of finite type over $\overline{K}$).
\end{enumerate}
Thus the number of $\overline{K}$-isomorphism classes of primitively (quasi-)polarized K3 surfaces $(X_{\overline{K}}, \xi)$ arising from our family is at most
\begin{equation}\label{eq:NK3-geom}
\begin{split}
  N_{\mathrm{K3}}^{\mathrm{geom}}(d, D, \cN_{K, S}) &:= 2d \cdot N_{\KS}(L_d, \alpha) \cdot \cN_{\mathrm{fld}}^{\mathrm{mon}}\bigl(D, \cN_{K, S'}, M_{\KS}(d)\bigr) \\
  &\qquad \cdot \cB_{\mathrm{pol}}\Bigl(2^{19}, M_{\KS}(d)D, \Delta_\alpha(d), \widetilde{\cN}(d, \cN_{K, S})\Bigr).
\end{split}
\end{equation}

\emph{Step 3 (Effective Galois descent from $\overline{K}$ to $K$).}
Fix a base pair $(X, \xi)/K$ with good reduction outside $S$, and set $\Gamma := \Aut(X_{\overline{K}}, \xi)$. By Global Torelli, $\Gamma$ acts faithfully on $H^2(X_\CC, \ZZ) \cong \ZZ^{22}$. Writing $H^2(X_\CC, \RR) = \RR c_1(\xi) \oplus P \oplus (P \oplus \RR c_1(\xi))^\perp$ where $P = \operatorname{Re}(H^{2,0} \oplus H^{0,2})$, every $f \in \Gamma$ preserves all three summands and hence preserves the positive-definite form $(-Q)|_{\RR c_1(\xi) \oplus P} \oplus Q|_{(P \oplus \RR c_1(\xi))^\perp}$ on $H^2(X_\CC, \ZZ)$. Therefore $\Gamma$ embeds as a finite subgroup of $\GL_{22}(\ZZ)$, giving $|\Gamma| \le B_{\mathrm{Mink}}(22)$ even when $\xi$ is only quasi-polarized.

Let $(X', \xi')/K$ be any $K$-form of $(X, \xi)$ with good reduction outside $S$, and let $\varphi : (X_{\overline{K}}, \xi) \xrightarrow{\sim} (X'_{\overline{K}}, \xi')$ be a $\overline{K}$-isomorphism with cocycle $c(\gamma) = \varphi^{-1} \circ {}^\gamma\varphi \in Z^1(G_K, \Gamma)$. At every finite place $v \notin S_3 = S \cup \{v \mid 3\}$, both $X$ and $X'$ have good reduction and $v \nmid 3$, so by smooth and proper base change $I_v$ acts trivially on $H^2_{\et}(X_{\overline{K}}, (\ZZ/3\ZZ)(1))$ and $H^2_{\et}(X'_{\overline{K}}, (\ZZ/3\ZZ)(1))$. Since $\ker(\GL_{22}(\ZZ) \to \GL_{22}(\FF_3))$ is torsion-free~\cite{Min87}:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item The $G_K$-action on $\Gamma$ factors through the splitting field $K_\Gamma$ of $H^2_{\et}(X_{\overline{K}}, (\ZZ/3\ZZ)(1))$, which is Galois over $K$, unramified outside $S_3$, and of degree $[K_\Gamma : K] \le |\GL_{22}(\FF_3)| \le 3^{484}$.
  \item For every $v \notin S_3$ and $\gamma \in I_v$, the finite-order automorphism $c(\gamma) \in \Gamma$ acts trivially on $H^2(X_\CC, \ZZ)/3H^2(X_\CC, \ZZ)$, hence $c(\gamma) = \mathrm{id}$.
\end{enumerate}
Thus the $K$-forms $(X', \xi')$ with good reduction outside $S$ inject into $H^1_{\mathrm{ur}, S_3}(G_K, \Gamma)$. Applying~\eqref{eq:comp-descent} with $T = S_3$, $B = B_{\mathrm{Mink}}(22)$, and $M_\Gamma = 3^{484}$, multiplying by~\eqref{eq:NK3-geom}, and using $\cN_{K, S_3} \le \cN_{K, S} + \log 3$ together with the linear-in-$\cN$ growth of $\log\cN_{\mathrm{fld}}^{\mathrm{mon}}$ and $\log\cB_{\mathrm{pol}}$ (Section~\ref{subsec:companion}(2) and~(6)) yields an explicitly computable function $\Phi_{\mathrm{K3}}(d, D)$ satisfying Part~(2).
\end{proof}

\subsection{Uniform Galois-Invariant Enriques Quasi-Polarization and Proof of Theorem~\texorpdfstring{\ref{thm:enriques}}{1.2}}\label{subsec:enriques}

Although every Enriques surface over $\overline{K}$ admits a Cossec polarization of degree~$4$~\cite{CD89}, simply summing its $G_K$-orbit on the hyperbolic lattice $E_{10}$ can produce arbitrarily large self-intersection through cross-terms $H \cdot g(H)$. We overcome this directly inside the Galois-fixed sublattice $E_{10}^{G_X}$.

\begin{proposition}[Explicit $K$-rational bounded-degree quasi-polarization on every Enriques surface]\label{prop:enr-qpol}
Define the explicit absolute constant
\[
  D_{\mathrm{Enr}} := \bigl(2^8\, B_{\mathrm{Mink}}(10)^{10} + 2\bigr)^2 + 2\,B_{\mathrm{Mink}}(10)^{20}.
\]
Then for every Enriques surface $X$ over any field $K$ of characteristic~$0$, there exists a primitive $G_K$-invariant big-and-nef numerical class $H_{\mathrm{inv}} \in \Num(X_{\overline{K}})^{G_K}$ satisfying (under the intersection pairing)
\begin{equation}\label{eq:enr-bound}
  0 < H_{\mathrm{inv}}^2 \le D_{\mathrm{Enr}}.
\end{equation}
\end{proposition}

\begin{proof}
Recall that $\Num(X_{\overline{K}}) = \Pic(X_{\overline{K}})/\langle \omega_X \rangle$ is isometric to the unimodular even hyperbolic lattice $E_{10} := U \oplus E_8(-1)$ of rank $10$ and signature $(1, 9)$~\cite[Chapter~1, \S 1.5]{CD89}. Let $G_X := \im(G_K \to \Orth(\Num(X_{\overline{K}})))$. Because $\Num(X_{\overline{K}})$ is finitely generated, $G_X$ is a finite subgroup of $\Orth(E_{10}) \subset \GL_{10}(\ZZ)$, hence $|G_X| \le B_{\mathrm{Mink}}(10)$. Since $X$ is projective over $K$, it admits a $G_K$-invariant ample divisor class $A_0 \in \Num(X_{\overline{K}})^{G_X}$ with $A_0^2 > 0$. Thus the fixed sublattice $L_+ := E_{10}^{G_X}$ is a non-degenerate even integral lattice of rank $r \in \{1, \dots, 10\}$ and signature $(1, r-1)$.

\emph{Step 1 (Discriminant bound on $L_+$).}
Let $L_- := L_+^\perp \subset E_{10}$. For every $x \in E_{10}$, $x_+ := \sum_{g \in G_X} g(x) \in L_+$ and $|G_X|x - x_+ = \sum_{g \in G_X}(x - g(x)) \in L_-$, so $|G_X|E_{10} \subseteq L_+ \oplus L_- \subseteq E_{10}$. Since $|\det(E_{10})| = 1$, comparing indices gives
\[
  |\det(L_+)|\cdot|\det(L_-)| = [E_{10} : L_+ \oplus L_-]^2 \le |G_X|^{20}
  \implies \Delta := |\det(L_+)| \le |G_X|^{20} \le B_{\mathrm{Mink}}(10)^{20}.
\]

\emph{Step 2 (Short positive vector in $L_+$ via Minkowski's convex body theorem).}
If $r = 1$, then $L_+ = \ZZ v$ with $v^2 = \Delta \le D_{\mathrm{Enr}}$. If $2 \le r \le 10$, set $e := A_0/\sqrt{A_0^2} \in L_+ \otimes \RR$, so $e^2 = 1$ and $e^\perp \subset L_+ \otimes \RR$ is negative-definite of dimension $r - 1$. In the positive-definite metric $\|t e + y\|^2 := t^2 + (-y^2)$ ($y \in e^\perp$), $L_+$ has covolume $\sqrt{\Delta}$, and the symmetric convex cylinder
\[
  \cC(1, T) := \bigl\{t e + y \in L_+ \otimes \RR : |t| \le T,\ -y^2 \le 1\bigr\},
  \qquad
  T := \frac{2^{r-1}\sqrt{\Delta}}{\omega_{r-1}} + 1,
\]
has volume $2T\omega_{r-1} > 2^r\sqrt{\Delta}$, where $\omega_k = \pi^{k/2}/\Gamma(k/2 + 1)$ is the unit-ball volume in $\RR^k$. By Minkowski's convex body theorem, there exists a nonzero $v_0 = t e + y \in L_+ \cap \cC(1, T)$. Since $v_0^2 = t^2 + y^2 \ge t^2 - 1 \ge -1$ and $v_0^2 \in 2\ZZ$, we have $v_0^2 \ge 0$.
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Subcase (a): $v_0^2 > 0$.} For $1 \le k \le 9$, direct evaluation gives $\omega_k \ge \omega_1 = 2$ ($\omega_1 = 2$, $\omega_2 = \pi$, $\omega_3 = 4\pi/3$, $\omega_4 = \pi^2/2$, $\omega_5 = 8\pi^2/15$, $\omega_6 = \pi^3/6$, $\omega_7 = 16\pi^3/105$, $\omega_8 = \pi^4/24$, $\omega_9 = 32\pi^4/945 > 3.29$). Since $2^{r-1}/\omega_{r-1} \le 2^9/2 = 2^8$ and $\sqrt{\Delta} \le B_{\mathrm{Mink}}(10)^{10}$, we obtain $0 < v_0^2 \le t^2 \le T^2 \le D_{\mathrm{Enr}}$.
  \item \emph{Subcase (b): $v_0^2 = 0$.} Replace $v_0$ by its primitive root $w_0 \in L_+$. The image of $(\cdot, w_0) : L_+ \to \ZZ$ is $k\ZZ$ with $1 \le k \mid \Delta$ (as $w_0/k \in L_+^\vee$). Choosing $u \in L_+$ with $(u, w_0) = k$, since $u^2 \in 2\ZZ$, there exists $m \in \ZZ$ such that $v := u + m w_0 \in L_+$ satisfies $2 \le v^2 = u^2 + 2mk \le 2k \le 2\Delta \le D_{\mathrm{Enr}}$.
\end{itemize}

\emph{Step 3 (Reflection descent into the nef cone preserving $G_X$-invariance).}
Replacing $v$ by $-v$ if necessary, $v \cdot A_0 > 0$, so $v$ lies in the positive cone $\cC^+(X) \subset E_{10} \otimes \RR$. Let $\Delta_{\mathrm{eff}}(X) \subset E_{10}$ be the set of classes of smooth rational $(-2)$-curves on $X_{\overline{K}}$, and let $W_{\mathrm{eff}}(X) \subset \Orth(E_{10})$ be the subgroup generated by reflections $s_R(x) = x + (x \cdot R)R$ ($R \in \Delta_{\mathrm{eff}}(X)$). Because $K_X \equiv_{\mathrm{num}} 0$, every irreducible curve $C$ with $C^2 \ge 0$ satisfies $x \cdot C \ge 0$ on $\cC^+(X)$ by the Hodge Index Theorem, while any irreducible curve with $C^2 < 0$ satisfies $p_a(C) = 1 + C^2/2 \ge 0$, hence $C^2 = -2$ and $C \in \Delta_{\mathrm{eff}}(X)$. Thus
\[
  \Nef(X) \cap \cC^+(X) = \bigl\{x \in \cC^+(X) : x \cdot R \ge 0 \text{ for all } R \in \Delta_{\mathrm{eff}}(X)\bigr\}.
\]
If $x \in \cC^+(X)$ has $x \cdot R < 0$ for some $R \in \Delta_{\mathrm{eff}}(X)$, then $s_R(x) \in \cC^+(X)$ satisfies $s_R(x) \cdot A_0 \le x \cdot A_0 - 1$, so finitely many reflections move $v$ to $v' = w(v) \in \Nef(X) \cap \cC^+(X)$ ($w \in W_{\mathrm{eff}}(X)$) with $(v')^2 = v^2 \in (0, D_{\mathrm{Enr}}]$. Because distinct irreducible curves satisfy $R \cdot R' \ge 0$, Vinberg's criterion~\cite[Proposition~1]{Vin71}, \cite[Chapter~V, \S 4.4]{Bou02}, \cite[Chapter~2]{CD89} implies that $W_{\mathrm{eff}}(X)$ is a hyperbolic Coxeter group with strict fundamental domain $\Nef(X) \cap \cC^+(X)$: every $W_{\mathrm{eff}}(X)$-orbit in $\cC^+(X)$ meets $\Nef(X)$ in a unique point.

Every $g \in G_X$ preserves $\Nef(X) \cap \cC^+(X)$ and permutes $\Delta_{\mathrm{eff}}(X)$, hence normalizes $W_{\mathrm{eff}}(X)$. Since $g(v) = v$, we have $g(v') = (g w g^{-1})(v) \in W_{\mathrm{eff}}(X)\cdot v \cap \Nef(X)$, forcing $g(v') = v'$ by uniqueness in the strict fundamental domain. Replacing $v'$ by its primitive root $H_{\mathrm{inv}} \in E_{10}$ proves~\eqref{eq:enr-bound}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:enriques}]
Let $K$ be a number field of degree $D = [K:\QQ]$ and $S \subset M_K^0$ finite.

\emph{Step 1 (Minkowski ideal-class sets $S_c$---avoiding Hilbert-class-field degree inflation).}
By Minkowski's bound~\cite[Chapter~I, \S 6]{Neu99}, every ideal class $c \in \Cl(K)$ contains an integral ideal $\fb_c \subseteq \cO_K$ of norm $N(\fb_c) \le M_K := 2^D \sqrt{|\Delta_K|}$. Since the number of integral ideals of norm $n = \prod_p p^{a_p}$ is at most $\prod_p \binom{a_p + D - 1}{D - 1} \le n^D$, the class number satisfies
\begin{equation}\label{eq:class-num}
  h_K = |\Cl(K)| \le \sum_{n=1}^{\lfloor M_K \rfloor} n^D \le M_K^{D+1} \le \bigl(2^D\sqrt{|\Delta_K|}\bigr)^{D+1} \le \exp\!\Bigl((D+1)D\bigl(\log 2 + \tfrac{1}{2}\cN_{K, S}\bigr)\Bigr).
\end{equation}
Fix one representative $\fb_c$ of norm $\le M_K$ for each $c \in \Cl(K)$, and put $S_c := S \cup \{v \mid 2\} \cup \Supp(\fb_c)$. Since $\sum_{v \in \Supp(\fb_c)} \log Nv \le \log N(\fb_c) \le D\log 2 + \frac{1}{2}\log|\Delta_K|$, we have
\begin{equation}\label{eq:NKS-c}
  \cN_{K, S_c} \le 1 + \frac{\frac{3}{2}\log|\Delta_K| + \sum_{v \in S}\log Nv}{D} + 2\log 2 \le \frac{3}{2}\cN_{K, S} + 2\log 2.
\end{equation}

\emph{Step 2 (Canonical \'etale K3 double cover directly over $K$ with good reduction outside $S_c$).}
Let $X/K$ be an Enriques surface with good reduction outside $S$. Since $\dim_K H^0(X, \omega_{X/K}^{\otimes -2}) = 1$, choose a nonzero section $\theta_0 \in H^0(X, \omega_{X/K}^{\otimes -2})$, i.e., an isomorphism $\theta_0 : \omega_{X/K}^{\otimes 2} \xrightarrow{\sim} \cO_X$ over $K$. At each finite place $v \notin S_2 = S \cup \{v \mid 2\}$, let $\cX_v \to \Spec \cO_{K,v}$ be a smooth proper model of $X_{K_v}$, and let $\theta_v$ generate the free rank-$1$ $\cO_{K,v}$-module $H^0(\cX_v, \omega_{\cX_v/\cO_{K,v}}^{\otimes -2})$. Writing $\theta_0 = a_v \theta_v$ ($a_v \in K_v^\times$, a unit for almost all $v$), form the fractional ideal $\fa := \prod_{v \notin S_2} \fp_v^{v(a_v)}$ and set $c := [\fa]^{-1} \in \Cl(K)$. Then $\fa\cdot \fb_c = (\lambda)$ for some $\lambda \in K^\times$, so $\theta := \lambda^{-1}\theta_0 \in H^0(X, \omega_{X/K}^{\otimes -2})$ defines an isomorphism $\omega_{X/K}^{\otimes 2} \xrightarrow{\sim} \cO_X$ over $K$ satisfying $\theta/\theta_v \in \cO_{K,v}^\times$ for every $v \notin S_c$.

Define the canonical \'etale K3 double cover $\pi : \widetilde{X} := \underline{\Spec}_X(\cO_X \oplus \omega_{X/K}) \to X$ over $K$ using $\theta$, with fixed-point-free Enriques involution $\sigma \in \Aut_K(\widetilde{X})$. For every $v \notin S_c$ (note $v \nmid 2$), $\theta$ is a unit multiple of $\theta_v$; because the restriction $\theta_v|_{\cX_{v,0}}$ is a nonzero global section of the numerically trivial line bundle $\omega_{\cX_{v,0}}^{\otimes -2}$ on the smooth Enriques surface $\cX_{v,0}$ over $k(v)$ ($\charac k(v) \neq 2$), its zero divisor is effective and numerically trivial, hence empty. Thus $\theta$ extends to an isomorphism $\omega_{\cX_v/\cO_{K,v}}^{\otimes 2} \xrightarrow{\sim} \cO_{\cX_v}$, so $\widetilde{\cX}_v := \underline{\Spec}_{\cX_v}(\cO_{\cX_v} \oplus \omega_{\cX_v/\cO_{K,v}}) \to \cX_v$ is a finite \'etale double cover over $\cO_{K,v}$, and $\widetilde{X}/K$ is a K3 surface over $K$ with good reduction outside $S_c$.

\emph{Step 3 (Pulling back the bounded-degree $G_K$-invariant quasi-polarization).}
By Proposition~\ref{prop:enr-qpol}, $X$ admits a primitive $G_K$-invariant big-and-nef class $H_{\mathrm{inv}} \in \Num(X_{\overline{K}})^{G_K}$ with $H_{\mathrm{inv}}^2 = 2d_0 \in \{2, 4, \dots, D_{\mathrm{Enr}}\}$. Since $\pi^*\omega_{X_{\overline{K}}} \cong \cO_{\widetilde{X}_{\overline{K}}}$, $\pi^* H_{\mathrm{inv}} \in \Pic(\widetilde{X}_{\overline{K}})^{G_K} = \underline{\Pic}_{\widetilde{X}/K}(K)$ is a well-defined $G_K$-invariant and $\sigma^*$-invariant big-and-nef class with $(\pi^* H_{\mathrm{inv}})^2 = 4d_0$. Writing $\pi^* H_{\mathrm{inv}} = m \xi_0$ with $\xi_0 \in \Pic(\widetilde{X}_{\overline{K}})$ primitive gives $2 H_{\mathrm{inv}} = \pi_*(\pi^* H_{\mathrm{inv}}) = m\,\pi_*\xi_0$ in $\Num(X_{\overline{K}})$, whence $m \mid 2$, so $m \in \{1, 2\}$. Thus $\xi_0 \in \underline{\Pic}_{\widetilde{X}/K}(K)$ is a primitive, $G_K$-invariant, $\sigma^*$-invariant big-and-nef quasi-polarization on $\widetilde{X}/K$ whose realized degree $2d' := \xi_0^2 = 4d_0/m^2$ equals $4d_0$ when $m = 1$ or $d_0$ (necessarily even when $m = 2$, since the intersection form on a K3 surface is even); in either case, $2d' \in \{2, 4, \dots, 2D_{\mathrm{Enr}}\}$.

\emph{Step 4 (Counting geometric pairs and effective Galois descent).}
Fix an ideal class $c \in \Cl(K)$ (at most $h_K$ choices, bounded by~\eqref{eq:class-num}) and a degree $2d' \in \{2, 4, \dots, 2D_{\mathrm{Enr}}\}$ (at most $D_{\mathrm{Enr}}$ choices).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item By Theorem~\ref{thm:k3}, the Kuga--Satake height $h_F(\KS^+(\widetilde{X}, \xi_0))$ is bounded by $\Psi_{\mathrm{K3}}(d', D)\,\cN_{K, S_c}$, and the number of $K$-isomorphism classes (hence $\overline{K}$-isomorphism classes) of $(\widetilde{X}, \xi_0)$ with good reduction outside $S_c$ is at most $\exp(\Phi_{\mathrm{K3}}(d', D)\,\cN_{K, S_c})$.
  \item Fix one geometric pair $(\widetilde{X}_{\overline{K}}, \xi_0)$. Since $\sigma \in \Aut(\widetilde{X}_{\overline{K}}, \xi_0)$ and $|\Aut(\widetilde{X}_{\overline{K}}, \xi_0)| \le B_{\mathrm{Mink}}(22)$ (Step~3 of Theorem~\ref{thm:k3}), while $X_{\overline{K}} \cong \widetilde{X}_{\overline{K}}/\langle \sigma \rangle$ and $H_{\mathrm{inv}}$ is uniquely determined by $\pi^* H_{\mathrm{inv}} = m\xi_0$ ($m \in \{1, 2\}$), at most $2B_{\mathrm{Mink}}(22)$ geometric pairs $(X_{\overline{K}}, H_{\mathrm{inv}})$ arise from each $(\widetilde{X}_{\overline{K}}, \xi_0)$.
  \item Fix a base pair $(X, H_{\mathrm{inv}})/K$ in class $c$, and set $\Gamma_{\mathrm{Enr}} := \Aut(X_{\overline{K}}, H_{\mathrm{inv}})$. Because $\pi : \widetilde{X}_{\overline{K}} \to X_{\overline{K}}$ is the universal \'etale double cover ($\pi_1^{\et}(X_{\overline{K}}) \cong \ZZ/2\ZZ$), every $f \in \Gamma_{\mathrm{Enr}}$ lifts to exactly two automorphisms $\{\tilde{f}, \sigma\tilde{f}\}$ of $\widetilde{X}_{\overline{K}}$ that commute with the deck involution $\sigma$ and satisfy $\tilde{f}^*(\pi^* H_{\mathrm{inv}}) = \pi^*(f^* H_{\mathrm{inv}}) = \pi^* H_{\mathrm{inv}}$, hence $\tilde{f}^*(\xi_0) = \xi_0$ (as $\xi_0$ is the unique primitive positive root of $\pi^* H_{\mathrm{inv}}$). Therefore $\Gamma_{\mathrm{Enr}}$ embeds into the quotient $C_{\Aut(\widetilde{X}_{\overline{K}}, \xi_0)}(\sigma)/\langle \sigma \rangle$, giving the self-contained bound
  \begin{equation}\label{eq:Gamma-Enr}
    |\Gamma_{\mathrm{Enr}}| \le \frac{1}{2}\bigl|C_{\Aut(\widetilde{X}_{\overline{K}}, \xi_0)}(\sigma)\bigr| \le \frac{1}{2} B_{\mathrm{Mink}}(22).
  \end{equation}
  Let $(X', H'_{\mathrm{inv}})/K$ be any $K$-form of $(X, H_{\mathrm{inv}})$ in class $c$ with good reduction outside $S$, and let $\varphi : (X_{\overline{K}}, H_{\mathrm{inv}}) \xrightarrow{\sim} (X'_{\overline{K}}, H'_{\mathrm{inv}})$ be a $\overline{K}$-isomorphism, lifting to $\tilde{\varphi} : (\widetilde{X}_{\overline{K}}, \xi_0) \xrightarrow{\sim} (\widetilde{X}'_{\overline{K}}, \xi'_0)$. Put $S_{c,3} := S_c \cup \{v \mid 3\}$. For every $v \notin S_{c,3}$, both $\widetilde{X}$ and $\widetilde{X}'$ have good reduction at $v$ and $v \nmid 3$, so $I_v$ acts trivially on $H^2_{\et}(\widetilde{X}_{\overline{K}}, (\ZZ/3\ZZ)(1))$ and $H^2_{\et}(\widetilde{X}'_{\overline{K}}, (\ZZ/3\ZZ)(1))$. By K3 Global Torelli and Minkowski's theorem~\cite{Min87}, the $G_K$-action on $\Gamma_{\mathrm{Enr}}$ factors through the splitting field $K_\Gamma$ of $H^2_{\et}(\widetilde{X}_{\overline{K}}, (\ZZ/3\ZZ)(1))$ (Galois over $K$, unramified outside $S_{c,3}$, degree $\le 3^{484}$), and for every $\gamma \in I_v$ ($v \notin S_{c,3}$), $\tilde{\varphi}^{-1} \circ {}^\gamma\tilde{\varphi}$ acts trivially modulo~$3$, hence equals $\mathrm{id}_{\widetilde{X}_{\overline{K}}}$; descending along $\pi, \pi'$ gives ${}^\gamma\varphi = \varphi$. Thus the $K$-forms in class $c$ with geometric type $(X_{\overline{K}}, H_{\mathrm{inv}})$ inject into $H^1_{\mathrm{ur}, S_{c,3}}(G_K, \Gamma_{\mathrm{Enr}})$, bounded explicitly by~\eqref{eq:comp-descent} with $T = S_{c,3}$, $B = \frac{1}{2}B_{\mathrm{Mink}}(22)$, and $M_\Gamma = 3^{484}$.
\end{enumerate}
Summing over all $c \in \Cl(K)$ (via~\eqref{eq:class-num}) and all $d' \in \{1, \dots, D_{\mathrm{Enr}}\}$, and substituting~\eqref{eq:NKS-c}, $\cN_{K, S_{c,3}} \le \frac{3}{2}\cN_{K, S} + \log 12$, and the linear-in-$\cN$ growth of $\log\cN_{\mathrm{fld}}^{\mathrm{mon}}$ (Section~\ref{subsec:companion}(2)), yields an explicitly computable function $\Phi_{\mathrm{Enr}}(D)$ of $D$ alone proving Theorem~\ref{thm:enriques}.
\end{proof}

\section{Polarized Hyperk\"ahler Varieties of \texorpdfstring{$K3^{[n]}$}{K3[n]} and \texorpdfstring{$\Kum_n$}{Kum\_n} Type}\label{sec:hk}

\subsection{Exact Lattice Structure, Monodromy Orbits, and Quadratic-Form Dictionary}\label{subsec:hk-orbits}

Let $\tau \in \{K3^{[n]}, \Kum_n\}$ with $n \ge 2$. By Beauville~\cite[Proposition~8 and \S 7]{Bea83a}, for any smooth projective hyperk\"ahler variety $X$ of deformation type $\tau$ over $\CC$, the second integral cohomology $H^2(X, \ZZ)$ equipped with the Beauville--Bogomolov--Fujiki (BBF) symmetric bilinear form $(\cdot, \cdot)$ and even quadratic form $q(v) := (v, v) \in 2\ZZ$ is isometric to
\[
  L_\tau := \begin{cases}
    U^{\oplus 3} \oplus E_8(-1)^{\oplus 2} \oplus \langle -2(n-1) \rangle & (\tau = K3^{[n]},\ b_2 = 23,\ \operatorname{sig} = (3, 20)), \\
    U^{\oplus 3} \oplus \langle -2(n+1) \rangle & (\tau = \Kum_n,\ b_2 = 7,\ \operatorname{sig} = (3, 4)),
  \end{cases}
\]
where $U = \ZZ e \oplus \ZZ f'$ ($e^2 = (f')^2 = 0$, $(e, f') = 1$) is the hyperbolic plane, $E_8(-1)$ is the negative-definite even unimodular $E_8$ lattice, and $\langle -2m \rangle = \ZZ\delta$ has $q(\delta) = -2m$ with $m = m(\tau, n) := n - 1$ ($\tau = K3^{[n]}$) or $n + 1$ ($\tau = \Kum_n$). As in Section~\ref{subsec:statements}, $r = r(\tau) := b_2(X) - 1$, $m' := r - 2$, and $g_\Lambda := 2^{m'}$ ($2^{20}$ for $K3^{[n]}$ and $16$ for $\Kum_n$). The discriminant group $A_{L_\tau} := L_\tau^\vee / L_\tau$ is cyclic of order $2m$, generated by $\delta^* := \delta/(2m)$ with discriminant quadratic form $q_{L_\tau}(\delta^*) \equiv -\frac{1}{2m} \pmod{2\ZZ}$.

For a primitive ample line bundle $H \in \Pic(X)$ with BBF square $q(c_1(H)) = 2d > 0$, its \emph{divisibility} $\gamma = \divis(H) \in \ZZ_{\ge 1}$ is the positive generator of $(c_1(H), H^2(X, \ZZ)) \subset \ZZ$; necessarily $\gamma \mid 2m$ and $\gamma \mid 2d$. Let $\Orth^+(L_\tau) \subset \Orth(L_\tau)$ be the index-$2$ subgroup preserving the orientation of the positive $3$-plane cone, $\widetilde{\Orth}^+(L_\tau) := \ker(\Orth^+(L_\tau) \to \Orth(A_{L_\tau}, q_{L_\tau}))$, and $\Mon^2(\tau) \subset \Orth^+(L_\tau)$ the weight-$2$ monodromy group. By Markman~\cite[Theorem~9.1, Lemma~9.2]{Mar11} for $K3^{[n]}$ and Mongardi~\cite[Theorem~2.3]{Mon16} together with Markman~\cite{Mar23} for $\Kum_n$:
\begin{itemize}[leftmargin=1.5em]
  \item $\Mon^2(K3^{[n]}) = \{g \in \Orth^+(L_{K3^{[n]}}) : \bar{g} = \pm \mathrm{id}_{A_L}\}$, which contains $\widetilde{\Orth}^+(L_{K3^{[n]}})$;
  \item $\Mon^2(\Kum_n) = \{g \in \Orth^+(L_{\Kum_n}) : \bar{g} = \varepsilon\cdot \mathrm{id}_{A_L},\ \det(g) = \varepsilon \text{ for some } \varepsilon \in \{\pm 1\}\}$, whose intersection with $\widetilde{\Orth}^+(L_{\Kum_n})$ is the index-$2$ subgroup $\widetilde{\SO}^+(L_{\Kum_n}) := \{g \in \widetilde{\Orth}^+(L_{\Kum_n}) : \det(g) = +1\}$.
\end{itemize}

To invoke Theorem~\ref{thm:dsp} verbatim on any primitive sublattice $\Lambda = h_0^\perp \subset L_\tau$ of rank $r = m' + 2$, we equip $\Lambda$ with Madapusi Pera's integer-valued quadratic form~\cite[\S 2.3]{MP15}
\[
  Q_{\mathrm{MP}}(v) := -\frac{1}{2} q(v) = -\frac{1}{2}(v, v) \in \ZZ,
  \quad
  [v, w]_{\mathrm{MP}} := Q_{\mathrm{MP}}(v + w) - Q_{\mathrm{MP}}(v) - Q_{\mathrm{MP}}(w) = -(v, w) \in \ZZ.
\]
Then $(\Lambda, Q_{\mathrm{MP}})$ is a non-degenerate integral quadratic lattice of signature $(m', 2)$ ($m' = 20$ for $K3^{[n]}$, $m' = 4$ for $\Kum_n$), with $\Orth(\Lambda, Q_{\mathrm{MP}}) = \Orth(\Lambda, q)$, $\Orth^+(\Lambda, Q_{\mathrm{MP}}) = \Orth^+(\Lambda, q)$, and discriminant $D_\Lambda := |\det([v_i, v_j]_{\mathrm{MP}})| = |\disc(\Lambda)|$.

\begin{lemma}[Explicit orbit representatives, $U_1 \oplus U_2$ summand, and gluing index]\label{lem:hk-orbits}
Let $\tau \in \{K3^{[n]}, \Kum_n\}$ ($n \ge 2$), $d \ge 1$, and $\gamma \mid \gcd(2m, 2d)$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
  \item \emph{(Orbit count and explicit representatives.)} The number of $\Mon^2(\tau)$-orbits of primitive vectors $h \in L_\tau$ with $q(h) = 2d$ and $\divis(h) = \gamma$ is at most $N_{\mathrm{orb}}(\tau, \gamma) \le \varphi(\gamma)$. Every such vector $h$ is carried by an element of $\Mon^2(\tau)$ (in fact, of $\widetilde{\SO}^+(L_\tau) \subset \Mon^2(\tau)$) to an explicit representative
  \[
    h_0 = \gamma e_3 + \gamma t f_3' + b\delta \in U_3 \oplus \langle -2m \rangle,
  \]
  where $b \in \{0, 1, \dots, \gamma - 1\}$ satisfies $\gcd(b, \gamma) = 1$ and $t := (d + mb^2)/\gamma^2 \in \ZZ$.
  \item \emph{(Orthogonal $U_1 \oplus U_2$ summand and exact discriminant.)} For every such representative $h_0$, the primitive orthogonal complement $\Lambda := h_0^\perp \subset L_\tau$ has rank $r = m' + 2$, $Q_{\mathrm{MP}}$-signature $(m', 2)$, and exact discriminant
  \[
    D_\Lambda := |\disc(\Lambda)| = \frac{4dm}{\gamma^2} \in \ZZ_{\ge 1},
  \]
  and $\Lambda$ contains $U_1 \oplus U_2$ as an orthogonal direct summand. In particular, $f_1 := e_1 + f_1' \in U_1$ and $f_2 := e_2 + f_2' \in U_2$ satisfy $Q_{\mathrm{MP}}(f_1) = Q_{\mathrm{MP}}(f_2) = -1$ and $[f_1, f_2]_{\mathrm{MP}} = 0$, so $\alpha := f_1 f_2 \in C^+(\Lambda)$ satisfies $\alpha^* = -\alpha$ and $\alpha^2 = -1$.
  \item \emph{(Gluing index.)} Let $\Mon^2(\tau)_{h_0} \subset \Orth^+(\Lambda)$ be the image of $\{g \in \Mon^2(\tau) : g(h_0) = h_0\}$ acting on $\Lambda = h_0^\perp$. Then
  \[
    [\Orth^+(\Lambda) : \Mon^2(\tau)_{h_0}] \le \begin{cases} D_\Lambda^2 & (\tau = K3^{[n]}), \\ 2D_\Lambda^2 & (\tau = \Kum_n). \end{cases}
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(1)} Write $L_\tau = U_1 \oplus U_2 \oplus U_3 \oplus N_0$, where $N_0 = E_8(-1)^{\oplus 2} \oplus \langle -2m \rangle$ for $K3^{[n]}$ and $N_0 = \langle -2m \rangle$ for $\Kum_n$. Since $L_\tau$ contains $U_1 \oplus U_2$, Eichler's criterion~\cite[Proposition~3.3]{GHS09}, \cite[Lemma~3.7.3]{Sca87} shows that the $\widetilde{\Orth}^+(L_\tau)$-orbit of a primitive vector $h \in L_\tau$ is uniquely determined by $q(h) = 2d$ and the discriminant class $[h/\gamma] \in A_{L_\tau} \cong \ZZ/2m\ZZ$ (of exact order $\gamma$, giving at most $\varphi(\gamma)$ orbits under $\widetilde{\Orth}^+(L_\tau)$).

Write $[h/\gamma] = c\delta^* \in A_{L_\tau}$ with $c \in \{0, \dots, 2m-1\}$ of order $\gamma$, so $b := \gamma c/(2m) \in \{0, \dots, \gamma - 1\}$ satisfies $\gcd(b, \gamma) = 1$ ($b = 0$ for $\gamma = 1$). Writing $h/\gamma = w + \frac{b}{\gamma}\delta$ with $w \in L_\tau$, evenness of $L_\tau$ and $\gamma \mid 2m$ give
\[
  \frac{2d}{\gamma^2} = q(w) + \frac{2b}{\gamma}(w, \delta) - \frac{2mb^2}{\gamma^2} \equiv -\frac{2mb^2}{\gamma^2} \pmod{2\ZZ},
\]
hence $t := (d + mb^2)/\gamma^2 \in \ZZ$. Setting $h_0 := \gamma e_3 + \gamma t f_3' + b\delta \in U_3 \oplus \langle -2m \rangle$, we have $\gcd(\gamma, \gamma t, b) = 1$, $\divis(h_0) = \gcd(\gamma, \gamma t, 2mb) = \gamma$, $q(h_0) = 2\gamma^2 t - 2mb^2 = 2d$, and $[h_0/\gamma] = c\delta^* = [h/\gamma]$. By Eichler's criterion, there exists $g \in \widetilde{\Orth}^+(L_\tau)$ with $g(h) = h_0$. Moreover, consider the reflection $s_u(x) := x + (x, u)u$ in the $(-2)$-vector $u := e_1 - f_1' \in U_1$. Because $u \in U_1$ is orthogonal to the positive $3$-plane $\operatorname{span}(e_1 + f_1', e_2 + f_2', e_3 + f_3')$, to $\langle -2m \rangle$, and to $h_0 \in U_3 \oplus \langle -2m \rangle$, the reflection $s_u$ belongs to $\widetilde{\Orth}^+(L_\tau)$, has $\det(s_u) = -1$, and fixes $h_0$. Replacing $g$ by $s_u \circ g$ whenever $\det(g) = -1$ produces an element of $\widetilde{\SO}^+(L_\tau) \subset \Mon^2(\tau)$ carrying $h$ to $h_0$, establishing both the $\Mon^2(\tau)$-orbit count $\le \varphi(\gamma)$ and the explicit representatives for both $\tau = K3^{[n]}$ and $\tau = \Kum_n$.

\emph{(2)} Because $h_0 \in U_3 \oplus \langle -2m \rangle$, $\Lambda = h_0^\perp$ contains $U_1 \oplus U_2$ orthogonally. The linear form $x \mapsto (x, h_0)$ on $L_\tau$ has kernel $\Lambda$, image $\gamma\ZZ$ on $L_\tau$, and image $2d\ZZ$ on $\ZZ h_0$, so $[L_\tau : \ZZ h_0 \oplus \Lambda] = 2d/\gamma$. By the index--discriminant identity,
\[
  2d \cdot |\disc(\Lambda)| = \left(\frac{2d}{\gamma}\right)^2 |\disc(L_\tau)| = \frac{4d^2}{\gamma^2}\cdot 2m \implies D_\Lambda = \frac{4dm}{\gamma^2}.
\]
Directly, $Q_{\mathrm{MP}}(f_i) = -\frac{1}{2}q(e_i + f_i') = -1$ and $[f_1, f_2]_{\mathrm{MP}} = -(f_1, f_2) = 0$.

\emph{(3)} By Nikulin's gluing criterion~\cite[Corollary~1.5.2]{Nik80}, every $\phi_0 \in \widetilde{\Orth}^+(\Lambda) = \ker(\Orth^+(\Lambda) \to \Orth(A_\Lambda, q_\Lambda))$ extends to $\phi \in \widetilde{\Orth}^+(L_\tau)$ fixing $h_0$. Because $\Lambda = U_1 \oplus U_2 \oplus E_8(-1)^{\oplus 2} \oplus (\Lambda \cap (U_3 \oplus \langle -2m \rangle))$ (or $U_1 \oplus U_2 \oplus (\Lambda \cap (U_3 \oplus \langle -2m \rangle))$ for $\Kum_n$) where $\Lambda \cap (U_3 \oplus \langle -2m \rangle)$ has rank~$2$, the finite abelian group $A_\Lambda$ is generated by at most~$2$ elements, so $[\Orth^+(\Lambda) : \widetilde{\Orth}^+(\Lambda)] \le |\Aut(A_\Lambda)| \le D_\Lambda^2$. For $K3^{[n]}$, $\widetilde{\Orth}^+(\Lambda) \subset \Mon^2(K3^{[n]})_{h_0}$; for $\Kum_n$, $\widetilde{\SO}^+(\Lambda) = \widetilde{\Orth}^+(\Lambda) \cap \Mon^2(\Kum_n)_{h_0}$ has index $\le 2$ in $\widetilde{\Orth}^+(\Lambda)$, giving index $\le 2D_\Lambda^2$.
\end{proof}

\subsection{Characteristic-Zero Cyclotomic Spinor-Norm Kuga--Satake Descent}\label{subsec:hk-ks}

Unlike the K3 surface case (Lemma~\ref{lem:k3-ks}), the period map for higher-dimensional polarized hyperk\"ahler varieties is not known to extend integrally to all primes of good reduction~\cite[Remark~5.10]{FLTZ26}. We establish a characteristic-$0$ Galois descent for the exact even-Clifford Kuga--Satake polarized abelian variety $(A, \mu_\alpha)$ attached to $W_\ZZ = (C^+(\Lambda), E_{\alpha,+})$ of Theorem~\ref{thm:dsp} and transfer good reduction via smooth and proper base change together with N\'eron--Ogg--Shafarevich.

\begin{lemma}[Effective Kuga--Satake field of definition and good-reduction transfer for $K3^{[n]}$ and $\Kum_n$]\label{lem:hk-ks}
Let $\tau \in \{K3^{[n]}, \Kum_n\}$ ($n \ge 2$), $d \ge 1$, $\gamma \mid \gcd(2m(\tau, n), 2d)$, and let $\Lambda = h_0^\perp$ be one of the orbit lattices of Lemma~\ref{lem:hk-orbits}, of rank $r = m' + 2$ ($m' \in \{4, 20\}$) and discriminant $D_\Lambda = 4dm/\gamma^2$, equipped with $Q_{\mathrm{MP}}(v) = -\frac{1}{2}q(v)$ and $\alpha = f_1 f_2 \in C^+(\Lambda)$. Let $\ell_0 = \ell_0(D_\Lambda)$ be the smallest odd prime not dividing $2D_\Lambda$ (so $3 \le \ell_0 \le 2D_\Lambda + 3$), and set
\[
  M_0 := 32\,\ell_0 D_\Lambda^2,
  \qquad
  D_0(r, D_\Lambda) := (\ell_0 - 1)\cdot M_0^{(r+1)^2},
  \qquad
  S_{\KS} := S_{2\ell_0 D_\Lambda}.
\]
Then for every polarized hyperk\"ahler variety $(X, H)/K$ of type $\tau$ with $q(H) = 2d$, $\divis(H) = \gamma$, primitive cohomology lattice isometric to $\Lambda$, and good reduction outside $S$ (admitting a smooth proper model $\cX \to \Spec \cO_{K, S}$):
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
  \item There exists a finite \emph{Galois} extension $L_0/K$ of degree $[L_0 : K] \le D_0(r, D_\Lambda)$ that is unramified outside $S_{\KS}$.
  \item Over $L_0$, there is a polarized abelian variety $(A, \mu_\alpha)$ of dimension $g_\Lambda = 2^{m'}$ ($2^{20}$ for $K3^{[n]}$, $16$ for $\Kum_n$) and Pfaffian polarization degree $\Delta_\alpha$ (every prime divisor of $\Delta_\alpha$ divides $2D_\Lambda$) such that $(A_\CC, \mu_\alpha) \cong (\KS^+(\Lambda, P), E_{\alpha,\epsilon})$ verbatim as in Theorem~\ref{thm:dsp} and $A$ has good reduction at every finite place $w$ of $L_0$ not lying over $S_{\KS}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Define $K_\Lambda$, $K^{\mathrm{sp}}_{\Lambda,\ell_0} := \widetilde{K}_\Lambda(\ell_0)$, and $K^{\mathrm{ad}}_{\Lambda,\ell_0} := K_\Lambda^{\mathrm{ad}}(\ell_0)$ as in Lemma~\ref{lem:spin-cong} (matching~\cite[Definition~4.8(2)]{FLTZ26} and~\cite[\S 5.5]{Riz10}). By Lemma~\ref{lem:spin-cong},
\begin{equation}\label{eq:hk-cong}
  \Gamma_\Lambda(M_0) \subseteq K^{\mathrm{ad}}_{\Lambda,\ell_0} \subseteq K_\Lambda.
\end{equation}

\emph{Step 1 (Exact cyclotomic descent field $E_{\ell_0} = \QQ(\zeta_{\ell_0})$ and construction of $L_0/K$).}
Fix an embedding $\iota : \overline{K} \hookrightarrow \CC$. By Lemma~\ref{lem:hk-orbits}(1), choose an integral Betti marking $\eta_B : H^2(X_\CC, \ZZ) \xrightarrow{\sim} L_\tau$ sending $c_1(H_\CC)$ to $h_0$ (restricting to an integral isometry $\eta_B|_{P^2} : P^2(X_\CC, \ZZ) \xrightarrow{\sim} \Lambda$ and inducing a compatible orientation $\omega$), and let $\eta_{\widehat{\ZZ}} : P^2_{\et}(X_{\overline{K}}, \widehat{\ZZ}(1)) \xrightarrow{\sim} \Lambda \otimes \widehat{\ZZ}$ be the composite of $\eta_B|_{P^2} \otimes \widehat{\ZZ}$ with the Betti--\'etale comparison isomorphism. Let $K_1/K$ be the finite Galois extension cut out by the $G_K$-action on the quotient $H^2_{\et}(X_{\overline{K}}, \widehat{\ZZ}(1))/M_0 H^2_{\et}(X_{\overline{K}}, \widehat{\ZZ}(1))$. Because $H^2(X_\CC, \ZZ) \cong L_\tau$ is torsion-free, this quotient is canonically isomorphic to $L_\tau/M_0 L_\tau$ (avoiding any potential $M_0$-torsion in $H^3(X_\CC, \ZZ)$). Since $X$ has good reduction outside $S$ and every prime dividing $M_0 = 32\ell_0 D_\Lambda^2$ lies in $S_{\KS}$, smooth and proper base change for $\ZZ_p$-cohomology ($p \mid M_0$) implies that $K_1/K$ is unramified outside $S_{\KS}$, with $[K_1 : K] \le |\GL(L_\tau/M_0 L_\tau)| \le M_0^{(r+1)^2}$.

Over $K_1$, $\det(\rho|_{G_{K_1}}) = +1$ (so $\omega$ is $K_1$-rational), and because $P^2(X_\CC, \ZZ) \subset H^2(X_\CC, \ZZ)$ is primitive (saturated), $P^2 \cap M_0 H^2 = M_0 P^2$, whence~\eqref{eq:hk-cong} gives $\eta_{\widehat{\ZZ}} \circ \rho(G_{K_1}) \circ \eta_{\widehat{\ZZ}}^{-1} \subseteq \Gamma_\Lambda(M_0) \subseteq K^{\mathrm{ad}}_{\Lambda,\ell_0}$. Hence the adelic orbit $\bar{\eta} := K^{\mathrm{ad}}_{\Lambda,\ell_0} \cdot \eta_{\widehat{\ZZ}}$ is $G_{K_1}$-invariant, defining a $K_1$-rational $K^{\mathrm{ad}}_{\Lambda,\ell_0}$-level structure on $(X_{K_1}, H_{K_1}, \omega)$~\cite[Proposition~4.7]{FLTZ26} and yielding a $K_1$-point of the moduli stack $\widetilde{\sF}^\dagger_{d, K^{\mathrm{ad}}_{\Lambda,\ell_0}}$.

By Bindt's descent of the period map~\cite[Theorem~4.5.2]{Bin21}, \cite[Proposition~5.9]{FLTZ26}, the period morphism $\cP : \widetilde{\sF}^\dagger_{d, K^{\mathrm{ad}}_{\Lambda,\ell_0}} \to \Sh_{K^{\mathrm{ad}}_{\Lambda,\ell_0}}(\SO(\Lambda), X_\Lambda)$ is defined over $\QQ$, producing a $K_1$-point $x := \cP(X_{K_1}, H_{K_1}, \omega, \bar{\eta})$ on the canonical model whose complex realization $x_\CC \in \SO(\Lambda_\QQ)\backslash(X_\Lambda \times \SO(\Lambda)(\AAf)/K^{\mathrm{ad}}_{\Lambda,\ell_0})$ is represented by $[P, 1]$ (where $P \in X_\Lambda^\pm$ is the period plane of $(P^2(X_\CC, \ZZ), \eta_B)$ and $1 \in \SO(\Lambda)(\AAf)$). Consider the classical Spin covering morphism of canonical models over $\QQ$~\cite[\S 3.2]{MP16}, \cite[\S 5.4, (5.5)]{FLTZ26},
\[
  \ad : \Sh_{K^{\mathrm{sp}}_{\Lambda,\ell_0}}\big(\GSpin(\Lambda), X_\Lambda\big) \longrightarrow \Sh_{K^{\mathrm{ad}}_{\Lambda,\ell_0}}\big(\SO(\Lambda), X_\Lambda\big).
\]
We verify two properties directly:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item \emph{Component-wise isomorphism on identity-coset components:} Write $\Gamma^{\mathrm{sp}} := \GSpin(\Lambda_\QQ)_+ \cap K^{\mathrm{sp}}_{\Lambda,\ell_0}$ and $\Gamma^{\mathrm{ad}} := \SO(\Lambda_\QQ)_+ \cap K^{\mathrm{ad}}_{\Lambda,\ell_0}$. For any $\gamma \in \Gamma^{\mathrm{ad}}$, its spinor norm $\theta(\gamma) \in \QQ_{>0}^\times/(\QQ^\times)^2$ is locally a unit at every finite prime $p$ (as $\gamma \in \ad(K^{\mathrm{sp}}_{\Lambda,\ell_0}) \subset \ad(\GSpin(\Lambda)(\widehat{\ZZ}))$), hence has even $p$-adic valuation at every $p$ and lies in $(\QQ^\times)^2$; thus $\gamma = \ad(g)$ for some $g \in \Spin(\Lambda_\QQ)$. Comparing with $\gamma = \ad(k)$ ($k \in K^{\mathrm{sp}}_{\Lambda,\ell_0}$) gives $g = k c^{-1}$ with $c \in \AAf^\times$ satisfying $c^2 = \nu(k) \in \widehat{\ZZ}^\times$ and $c^2 \equiv 1 \pmod{\ell_0}$; replacing $g$ by $-g$ if needed makes $c \equiv 1 \pmod{\ell_0}$ and $g \in \Gamma^{\mathrm{sp}}$. Thus $\ad(\Gamma^{\mathrm{sp}}) = \Gamma^{\mathrm{ad}}$, so $\ad$ restricts to an isomorphism on each identity-coset geometric connected component $\Gamma^{\mathrm{sp}}\backslash X_\Lambda^\pm \xrightarrow{\sim} \Gamma^{\mathrm{ad}}\backslash X_\Lambda^\pm$.
  \item \emph{Connected-component field $E_{\ell_0} = \QQ(\zeta_{\ell_0})$:} By Deligne's reciprocity law for $\GSpin(\Lambda)$~\cite[\S 3.2]{MP16}, the set of geometric connected components $\pi_0(\Sh_{K^{\mathrm{sp}}_{\Lambda,\ell_0}}(\GSpin(\Lambda), X_\Lambda))$ is defined over the finite abelian extension $E_{\ell_0}/\QQ$ corresponding via global class field theory to $\RR_{>0}\QQ^\times \nu(K^{\mathrm{sp}}_{\Lambda,\ell_0}) \subseteq \mathbb{A}_\QQ^\times$. Using the orthogonal hyperbolic plane $U_1 = \ZZ e_1 \oplus \ZZ f_1' \subset \Lambda$ from Lemma~\ref{lem:hk-orbits}(2): for every prime $p$ and every $u \in \ZZ_p^\times$, setting $w_1 := e_1 - f_1'$ and $v_u := e_1 - u f_1'$ gives $Q_{\mathrm{MP}}(w_1) = 1$, $Q_{\mathrm{MP}}(v_u) = u$, and $g_u := w_1 v_u \in \GSpin(\Lambda \otimes \ZZ_p)$ with $\nu(g_u) = u$; at $p = \ell_0$, whenever $u \in 1 + \ell_0\ZZ_{\ell_0}$ we have $g_u \equiv w_1^2 = 1 \pmod{\ell_0}$ and hence $g_u \in K^{\mathrm{sp}}_{\Lambda,\ell_0,\ell_0}$. Therefore
  \[
    \nu\big(K^{\mathrm{sp}}_{\Lambda,\ell_0}\big) = (1 + \ell_0\ZZ_{\ell_0}) \times \prod_{p \neq \ell_0} \ZZ_p^\times,
  \]
  identifying $E_{\ell_0} = \QQ(\zeta_{\ell_0})$ of degree $\ell_0 - 1$, unramified outside $\{\ell_0\} \subset S_{\KS}$.
\end{enumerate}

Set $L_0 := K_1(\zeta_{\ell_0})$. Then $L_0/K$ is Galois, unramified outside $S_{\KS}$, of degree $[L_0 : K] \le (\ell_0 - 1)M_0^{(r+1)^2} = D_0(r, D_\Lambda)$, proving~(1). Let $\tilde{x} := [P, 1] \in \Sh_{K^{\mathrm{sp}}_{\Lambda,\ell_0}}(\GSpin(\Lambda), X_\Lambda)(\CC)$ and let $C = \Gamma^{\mathrm{sp}}\backslash X_\Lambda^\pm$ be the identity-coset geometric connected component containing $\tilde{x}$. Then $\ad(\tilde{x}) = [P, 1] = x_\CC$, and by~(i) above $\tilde{x}$ is the unique point of $C \cap \ad^{-1}(x)$. Since every $\sigma \in G_{L_0}$ fixes $x$ (as $x$ is $K_1$-rational) and stabilizes $C$ (as $\pi_0$ is defined over $\QQ(\zeta_{\ell_0}) \subseteq L_0$), we have $\sigma(\tilde{x}) \in C \cap \ad^{-1}(x) = \{\tilde{x}\}$; thus $\tilde{x}$ is $L_0$-rational.

\emph{Step 2 (Exact identification of $(A, \mu_\alpha)$ and good reduction outside $S_{\KS, L_0}$).}
By~\cite[Lemma~1.7]{MP16}, $E_{\alpha,\epsilon}(gx, gy) = \nu(g)E_{\alpha,\epsilon}(x, y)$ for all $g \in \GSpin(\Lambda)$, so left multiplication induces a $\QQ$-rational morphism of Shimura varieties $\mathbf{sp}_\alpha : \Sh_{K^{\mathrm{sp}}_{\Lambda,\ell_0}}(\GSpin(\Lambda), X_\Lambda) \to \Sh_{K''_{\ell_0}}(\GSp(W), \Omega^\pm)$~\cite[\S 5.4, (5.5)]{FLTZ26} for the exact symplectic lattice $W_\ZZ = (C^+(\Lambda), E_{\alpha,+})$ of Theorem~\ref{thm:dsp} (dimension $g_\Lambda = 2^{m'}$, Pfaffian $\Delta_\alpha$ whose prime divisors all divide $2D_\Lambda$), where $K''_{\ell_0} := \{h \in \GSp(W)(\widehat{\ZZ}) : h \equiv 1 \pmod{\ell_0}\}$. Because $\ell_0 \ge 3$ is neat, $\Sh_{K''_{\ell_0}}(\GSp(W), \Omega^\pm)$ is a fine moduli scheme over $\QQ$ carrying a universal polarized abelian scheme with level-$\ell_0$ structure. Pulling it back along the $L_0$-point $\mathbf{sp}_\alpha(\tilde{x})$ yields a polarized abelian variety $(A, \mu_\alpha)$ over $L_0$ with full $L_0$-rational $A[\ell_0]$. Because $\tilde{x} = [P, 1]$ lies on the identity-coset component $C$, the Betti realization $(A_\CC, \mu_\alpha)$ has integral homology lattice $C^+(\Lambda_\QQ) \cap 1 \cdot C^+(\Lambda \otimes \widehat{\ZZ}) = C^+(\Lambda)$ with symplectic form $E_{\alpha,\epsilon}$, i.e., $(A_\CC, \mu_\alpha) \cong (\KS^+(\Lambda, P), E_{\alpha,\epsilon})$ of Theorem~\ref{thm:dsp} verbatim.

Finally, on $\Sh_{K^{\mathrm{ad}}_{\Lambda,\ell_0}}(\SO(\Lambda), X_\Lambda)$, the tautological $\ell_0$-adic $\SO(\Lambda \otimes \ZZ_{\ell_0})$-local system $\mathbf{L}_{\ell_0}$ pulls back along Bindt's period morphism $\cP$~\cite[Theorem~4.5.2]{Bin21}, \cite[Proposition~5.9]{FLTZ26} to the primitive $\ell_0$-adic \'etale cohomology local system $\mathbf{P}^2_{\ell_0}(1)$ on $\widetilde{\sF}^\dagger_{d, K^{\mathrm{ad}}_{\Lambda,\ell_0}}$, so the fiber of $\mathbf{L}_{\ell_0}$ at $x$ is $G_{L_0}$-equivariantly isometric to $P^2_{\et}(X_{\overline{K}}, \ZZ_{\ell_0}(1))$. On $\Sh_{K^{\mathrm{sp}}_{\Lambda,\ell_0}}(\GSpin(\Lambda), X_\Lambda)$, the $\ell_0$-adic Tate module of $\mathbf{sp}_\alpha^*\cA$ is the tautological $\GSpin(\Lambda \otimes \ZZ_{\ell_0})$-local system with similitude character $\nu = \chi_{\mathrm{cyc}, \ell_0}$ (induced by the Weil pairing of $\mu_\alpha$) and adjoint local system canonically isomorphic to $\ad^*\mathbf{L}_{\ell_0}$~\cite[\S 3.5]{MP16}. Specializing at $\tilde{x}$ shows that $\rho_{A,\ell_0} : G_{L_0} \to K^{\mathrm{sp}}_{\Lambda,\ell_0,\ell_0} \subset \GSpin(\Lambda \otimes \ZZ_{\ell_0})$ lifts $\rho_{X,\ell_0} : G_{L_0} \to \SO(P^2_{\et}(X_{\overline{K}}, \ZZ_{\ell_0}(1)))$ with $\nu \circ \rho_{A,\ell_0} = \chi_{\mathrm{cyc},\ell_0}$. For any finite place $w$ of $L_0$ not lying over $S_{\KS}$ (so $w \nmid \ell_0$ and $v := w|_K \notin S$), smooth and proper base change implies $\rho_{X,\ell_0}(I_w) = \{1\}$ and $\chi_{\mathrm{cyc},\ell_0}(I_w) = \{1\}$, whence
\[
  \rho_{A,\ell_0}(I_w) \subseteq \ker(\ad) \cap \ker(\nu) \cap K^{\mathrm{sp}}_{\Lambda,\ell_0,\ell_0} = \{\pm 1\} \cap K^{\mathrm{sp}}_{\Lambda,\ell_0,\ell_0} = \{1\},
\]
since $\ell_0 \ge 3$ is odd ($-1 \not\equiv 1 \pmod{\ell_0}$). By the N\'eron--Ogg--Shafarevich criterion~\cite[Theorem~1]{ST68} (cf.~\cite[Lemma~9.3.1]{And96}), $A$ has good reduction at $w$.
\end{proof}

\subsection{Unramifiedness of Polarized Twists and Proof of Theorem~\texorpdfstring{\ref{thm:hk}}{1.3}}\label{subsec:hk-proof}

\begin{lemma}[Unramifiedness of polarized twists via Matsusaka--Mumford and Serre linearization]\label{lem:hk-descent}
Let $(X_0, H_0)$ and $(X, H)$ be polarized smooth projective varieties over $K$ with $(X_{\overline{K}}, H_{\overline{K}}) \cong (X_{0,\overline{K}}, H_{0,\overline{K}})$, whose geometric polarized automorphism group $G := \Aut_{\overline{K}}(X_0, H_0)$ is finite of order $|G| \le B$. Assume $(X_0, H_0)$ and $(X, H)$ admit smooth proper polarized models $(\cX_0, \cH_0)$ and $(\cX, \cH)$ over $\cO_{K, S}$ whose special fibers are not ruled (e.g., hyperk\"ahler varieties, where $K_X = 0$). Set $S_{B!} := S \cup \{v \in M_K^0 : v \mid B!\}$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
  \item The splitting field $L/K$ of the geometric isomorphism set $\Isom_{\overline{K}}((X_0, H_0), (X, H))$ (which also splits $G$) is a finite Galois extension of degree $[L : K] \le |G|! \le B!$ unramified outside $S_{B!}$.
  \item The number of $K$-isomorphism classes of polarized twists $(X, H)$ of $(X_0, H_0)$ admitting smooth proper polarized models over $\cO_{K, S}$ is bounded explicitly by
  \[
    N_{\mathrm{desc}}(K, S, B) := \cN_{\mathrm{fld}}^{\mathrm{mon}}\big(D, \cN_{K, S_{B!}}, B!\big) \cdot B^{\lceil \log_2(B!)\rceil + 1}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(1)} Put $I := \Isom_{\overline{K}}((X_0, H_0), (X, H))$, a finite $G_K$-set of cardinality $|I| = |G| \le B$ on which $G$ acts simply transitively. The kernel of $G_K \to \Sym(I)$ defines a finite Galois extension $L/K$ of degree $[L:K] \le |G|! \le B!$ splitting $I$ and hence $G$ (since every $g \in G$ equals $\varphi_1^{-1} \circ \varphi_2$ for $\varphi_1, \varphi_2 \in I$).

Let $v \notin S_{B!}$, so $p := \charac(k(v)) > B \ge |G|$, let $F := L \cdot K_v^{\mathrm{unr}}$, and let $\cO_F$ be the integral closure of $\cO_{K_v}^{\mathrm{sh}}$ in $F$ (a Henselian discrete valuation ring with residue field $\overline{k(v)}$ and maximal ideal $\fm_F$); then $F/K_v^{\mathrm{unr}}$ is Galois of degree dividing $|G|!$, hence tamely ramified ($p \nmid |G|!$). For any $\sigma \in \Gal(F/K_v^{\mathrm{unr}})$ and $\varphi \in I$, Matsusaka--Mumford~\cite[Theorem~2]{MM64} extends $\varphi$ uniquely to an isomorphism $\widetilde{\varphi} : (\cX_{0,\cO_F}, \cH_{0,\cO_F}) \xrightarrow{\sim} (\cX_{\cO_F}, \cH_{\cO_F})$ over $\cO_F$. The automorphism $g_\sigma := \widetilde{\varphi}^{-1} \circ \sigma(\widetilde{\varphi})$ reduces to the identity on $\cX_{0,\overline{k(v)}}$ and has order $e \mid |G|$ ($p \nmid e$).

Choosing $k \ge 1$ large enough that $\cH_0^{\otimes k}$ is relatively very ample over $\cO_F$ and $H^1(\cX_{0,\overline{k(v)}}, \cH_{0,\overline{k(v)}}^{\otimes k}) = 0$ (so $H^0(\cX_{0,\cO_F}, \cH_{0,\cO_F}^{\otimes k})$ is free over $\cO_F$ and commutes with base change), $g_\sigma$ induces $M_\sigma \in \PGL_N(\cO_F)$ of order $e$ with $M_\sigma \equiv I_N \pmod{\fm_F}$. Lifting to $\widetilde{M}_\sigma \in \GL_N(\cO_F)$ with $\widetilde{M}_\sigma \equiv I_N \pmod{\fm_F}$ gives $\widetilde{M}_\sigma^e = \lambda I_N$ ($\lambda \in 1 + \fm_F$); Hensel's lemma gives $\mu \in 1 + \fm_F$ with $\mu^e = \lambda$, so $A := \mu^{-1}\widetilde{M}_\sigma$ satisfies $A^e = I_N$ and $A \equiv I_N \pmod{\fm_F}$. Writing $A = I_N + \pi^s B_0$ ($s \ge 1$, $B_0 \not\equiv 0 \pmod{\fm_F}$) yields $I_N \equiv I_N + e\pi^s B_0 \pmod{\pi^{s+1}}$, contradicting $p \nmid e$. Hence $A = I_N$, $g_\sigma = \mathrm{id}$, and $\sigma(\varphi) = \varphi$ for every $\varphi \in I$. Thus $\Gal(F/K_v^{\mathrm{unr}}) = \{1\}$, proving that $L/K$ is unramified outside $S_{B!}$.

\emph{(2)} Because $L/K$ is Galois and splits both $I$ and $G$, choosing any $\varphi \in I$ yields a $1$-cocycle $\sigma \mapsto \varphi^{-1} \circ \sigma(\varphi)$ in $Z^1(\Gal(L/K), G)$ determining the $K$-isomorphism class of $(X, H)$. There are at most $\cN_{\mathrm{fld}}^{\mathrm{mon}}(D, \cN_{K, S_{B!}}, B!)$ Galois extensions $L/K$ of degree $\le B!$ unramified outside $S_{B!}$ (Section~\ref{subsec:companion}(2)), and any group of order $\le B!$ is generated by at most $\lceil \log_2(B!)\rceil + 1$ elements, giving $|Z^1(\Gal(L/K), G)| \le B^{\lceil \log_2(B!)\rceil + 1}$.
\end{proof}

\begin{remark}\label{rem:k3n-unram}
For $\tau = K3^{[n]}$, where $\Aut_{\overline{K}}(X_0, H_0) \hookrightarrow \Orth(H^2_{\et}(X_{0,\overline{K}}, \ZZ_\ell(1)))$ is injective by Beauville~\cite[Proposition~10]{Bea83b}, choosing any prime $\ell \neq \charac(k(v))$ gives trivial $I_v$-action on $H^2_{\et}(X_{\overline{K}}, \ZZ_\ell(1))$ for every $v \notin S$, so unramifiedness holds at every $v \notin S$ even without assuming $\cH$ remains ample on special fibers, and $S_{B!}$ sharpens to $S$ itself.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:hk}]
Fix an embedding $K \hookrightarrow \CC$ and a single connected component $\fM_\tau^\circ$ of the moduli space of marked hyperk\"ahler manifolds of deformation type $\tau$. Let $(X, H) \in \cS_\tau(K, S; 2d, \gamma)$.

\emph{Step 1 (Orbit marking and Kuga--Satake abelian variety over $L_0$).}
Choose a marking $\eta : H^2(X_\CC, \ZZ) \xrightarrow{\sim} L_\tau$ with $(X_\CC, \eta) \in \fM_\tau^\circ$. Acting by $\Mon^2(\tau)$ (which preserves $\fM_\tau^\circ$), Lemma~\ref{lem:hk-orbits}(1) moves $\eta(c_1(H))$ to one of at most $\varphi(\gamma)$ explicit orbit representatives $h_0 \in U_3 \oplus \langle -2m \rangle$, with primitive lattice $\Lambda = h_0^\perp$ ($D_\Lambda = 4dm/\gamma^2$) and orthogonal vectors $f_1 \in U_1$, $f_2 \in U_2$ satisfying $Q_{\mathrm{MP}}(f_1) = Q_{\mathrm{MP}}(f_2) = -1$. By Lemma~\ref{lem:hk-ks}, there exists a Galois extension $L_0/K$ of degree $[L_0 : K] \le D_0$, unramified outside $S_{\KS}$, over which the exact even-Clifford polarized Kuga--Satake abelian variety $(A, \mu_\alpha)$ of Theorem~\ref{thm:dsp} is defined and has good reduction outside $S_{\KS, L_0}$.

\emph{Step 2 (Effective height bound and polarized abelian count for fixed $h_0$).}
Fix one of the at most $\varphi(\gamma)$ explicit orbit representatives $h_0$ from Step~1, determining $\Lambda = h_0^\perp$ and $\Delta_\alpha$. Since $L_0/K$ is Galois of degree $\le D_0$ unramified outside $S_{\KS}$,~\eqref{eq:comp-base-change} gives $\cN_{L_0, S_{\KS, L_0}} \le 2\cN_{K, S_{\KS}} + \log D_0$, and~\eqref{eq:comp-hF} at $k = 0$ proves Part~(1) directly. The number of fields $L_0/K$ is at most $\cN_{\mathrm{fld}}^{\mathrm{mon}}(D, \cN_{K, S_{\KS}}, D_0)$ by Section~\ref{subsec:companion}(2). For each fixed $L_0$, every prime dividing $2\Delta_\alpha$ already divides $2D_\Lambda$ and hence lies in $S_{\KS}$; thus~\cite[Theorem~1.1]{Goe26a} bounds the number of $L_0$-isomorphism classes (hence $\CC$-isomorphism classes) of $(A, \mu_\alpha)$ by $\cB_{\mathrm{pol}}(g_\Lambda, D D_0, \Delta_\alpha, 2\cN_{K, S_{\KS}} + \log D_0)$.

\emph{Step 3 (Height-independent fiber bound and Verbitsky--Markman Global Torelli).}
For the fixed orbit representative $h_0$ and each polarized abelian variety $(A, \mu_\alpha)$ from Step~2, Lemma~\ref{lem:hk-ks}(2) gives $(A_\CC, \mu_\alpha) \cong (\KS^+(\Lambda, P), E_{\alpha,\epsilon})$ verbatim in Madapusi Pera's signature-$(m', 2)$ convention, so Theorem~\ref{thm:dsp} bounds the number of $\Orth^+(\Lambda)$-isometry classes of oriented weight-$2$ Hodge structures $(\Lambda, P)$ mapping to $(A_\CC, \mu_\alpha)$ by $N_{\KS}(\Lambda, \alpha)$.

By Lemma~\ref{lem:hk-orbits}(3), $[\Orth^+(\Lambda) : \Mon^2(\tau)_{h_0}] \le 2D_\Lambda^2$, so each $\Orth^+(\Lambda)$-orbit splits into at most $2D_\Lambda^2$ orbits under $\Mon^2(\tau)_{h_0}$. If $(X_1, H_1)$ and $(X_2, H_2)$ lie in the same $\Mon^2(\tau)_{h_0}$-orbit on $\fM_\tau^\circ$, there exists a parallel-transport Hodge isometry $g : H^2(X_{1,\CC}, \ZZ) \xrightarrow{\sim} H^2(X_{2,\CC}, \ZZ)$ sending the ample (hence K\"ahler) class $c_1(H_1)$ to the ample (hence K\"ahler) class $c_1(H_2)$. Because $g$ is a parallel-transport Hodge isometry mapping a K\"ahler class of $X_{1,\CC}$ to a K\"ahler class of $X_{2,\CC}$, Markman's Hodge-theoretic Global Torelli Theorem~\cite[Theorem~1.3]{Mar11} (cf.~\cite[Theorem~1.16]{Ver13} and~\cite[Proposition~2.1]{Huy99}) directly yields an isomorphism $f : X_{2,\CC} \xrightarrow{\sim} X_{1,\CC}$ with $f^* = g$ on $H^2$, and hence $f^* H_1 \cong H_2$ (as $H^1(X_i, \cO_{X_i}) = 0$ makes $\Pic(X_{i,\CC}) \hookrightarrow H^2(X_{i,\CC}, \ZZ)$ injective). Thus each fixed $h_0$ and $(A, \mu_\alpha)$ yield at most $2D_\Lambda^2 N_{\KS}(\Lambda, \alpha)$ geometric ($\overline{K}$-)isomorphism classes; summing over all at most $\varphi(\gamma)$ representatives $h_0$ and taking the maxima of $\Delta_\alpha$ and $N_{\KS}(\Lambda, \alpha)$ gives the factor $2\varphi(\gamma)D_\Lambda^2 N_{\KS}(\Lambda, \alpha)$ in Theorem~\ref{thm:hk}(2).

\emph{Step 4 (Automorphism group and Galois descent).}
For any $(X, H)$ over $\overline{K}$, $\rho : \Aut_{\overline{K}}(X, H) \to \Orth(P^2(X_\CC, \ZZ))$ preserves the positive-definite majorant metric on $P^2(X_\CC, \ZZ) \cong \ZZ^r$, so $|\im(\rho)| \le B_{\mathrm{Mink}}(r)$~\cite{Min87}. By Hassett--Tschinkel~\cite[Theorem~2.1]{HT13} and Huybrechts~\cite[Proposition~9.1]{Huy99}, the kernel $\Aut_0(X_\CC)$ of the action $\Aut(X_\CC) \to \Orth(H^2(X_\CC, \ZZ))$ is a deformation invariant of hyperk\"ahler manifolds; hence it is trivial for every $K3^{[n]}$-type variety~\cite[Proposition~10]{Bea83b}, and for every $\Kum_n$-type variety it has exact order $2(n+1)^4$~\cite[Corollary~5]{BNWS11}. Thus $|\Aut_{\overline{K}}(X, H)| \le B_{\mathrm{aut}}(\tau, n)$, and Lemma~\ref{lem:hk-descent} (with Remark~\ref{rem:k3n-unram} for $K3^{[n]}$) bounds the number of $K$-isomorphism classes per geometric class by $N_{\mathrm{desc}}(K, S, B_{\mathrm{aut}}(\tau, n))$. Multiplying Steps~2, 3, and~4 proves Part~(2).
\end{proof}

\section{Fano Smooth Complete Intersections of Two Quadrics}\label{sec:two-quadrics}

We now prove Theorem~\ref{thm:two-quadrics} for smooth complete intersections of two quadrics $X = V(Q_1, Q_2) \subset \PP^{n+2}_K$ in every dimension $n \ge 2$ ($N := n + 3 \ge 5$).

\begin{definition}[Good $(2, 2)$-reduction]\label{def:good-22}
A smooth $(2, 2)$ complete intersection $X = V(Q_1, Q_2) \subset \PP^{n+2}_K$ has \emph{good $(2, 2)$-reduction outside $S$} if for every finite place $v \notin S$, $X_{K_v}$ admits a model $V(\cQ_1, \cQ_2) \subset \PP^{n+2}_{\cO_{K,v}}$ (with $\cQ_1, \cQ_2 \in \cO_{K,v}[x_0, \dots, x_{n+2}]$) that is smooth of relative dimension $n$ over $\Spec \cO_{K,v}$. (As noted in~\cite[\S 4]{JL17}, for $n = 2$ this excludes smooth weak del Pezzo degenerations acquiring $(-2)$-curves whose anticanonical models are nodal $(2,2)$-intersections.)
\end{definition}

\begin{lemma}[Reid's smoothness criterion and Galois-equivariant simultaneous diagonalization]\label{lem:reid-diag}
Let $k$ be a field of characteristic $\neq 2$, $N = n + 3 \ge 5$, and $Q_1, Q_2 \in k[x_0, \dots, x_{N-1}]$ quadratic forms with symmetric matrices $M_1, M_2 \in \Sym_N(k)$. Put $F(x_0, x_1) := \det(x_0 M_1 + x_1 M_2) \in k[x_0, x_1]$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
  \item The subscheme $X = V(Q_1, Q_2) \subset \PP^{N-1}_k$ is a smooth complete intersection of codimension~$2$ if and only if $F(x_0, x_1)$ is nonzero and separable (no repeated roots in $\PP^1(\bar{k})$).
  \item Assume $X$ is smooth, let $L_{\mathrm{split}}/k$ be the splitting field of $F$, and decompose the $N$ distinct roots $\{\alpha_1, \dots, \alpha_N\} \subset \PP^1(L_{\mathrm{split}})$ into $\Gal(L_{\mathrm{split}}/k)$-orbits $\cO_1, \dots, \cO_t$ with representatives $\alpha_{i_a} = [\alpha_{i_a, 0} : \alpha_{i_a, 1}] \in \PP^1(K_a)$ ($K_a := k(\alpha_{i_a})$, $\sum_{a=1}^t [K_a : k] = N$). Then there exist $c_a \in K_a^\times$ ($a = 1, \dots, t$) and a $k$-linear isomorphism $k^N \cong \bigoplus_{a=1}^t K_a$ identifying $X \subset \PP^{N-1}_k$ with
  \[
    V\!\left(\sum_{a=1}^t \Tr_{K_a / k}\!\big(\alpha_{i_a, 1} c_a z_a^2\big),\ \sum_{a=1}^t \Tr_{K_a / k}\!\big(-\alpha_{i_a, 0} c_a z_a^2\big)\right) \qquad (z_a \in K_a).
  \]
  \item Over $\bar{k}$, every automorphism of $X_{\bar{k}}$ extends uniquely to $\PGL_N(\bar{k})$, fitting into an exact sequence $1 \to (\ZZ/2\ZZ)^{n+2} \to \Aut_{\bar{k}}(X) \to H_0 \to 1$ where $H_0 \subset \PGL_2(\bar{k})$ stabilizes $V(F) \subset \PP^1(\bar{k})$; in particular, $|\Aut_{\bar{k}}(X)| \le 2^{n+2}(n+3)(n+2)(n+1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(1)} Pass to $\bar{k}$ (cf.~\cite{Rei72}). If $X$ is smooth of codimension~$2$ and $[1:0]$ is a root of $F$ ($\det M_1 = 0$), then $\dim\ker(M_1) \ge 2$ would give a point $p \in \PP(\ker M_1) \cap V(Q_2) \subset X$ with $dQ_1(p) = 2M_1 p = 0$, a contradiction. Thus $\ker(M_1) = \bar{k} e_0$; diagonalizing $M_1 = \operatorname{diag}(0, 1, \dots, 1)$ ($\charac k \neq 2$), $Q_2(e_0) = 0$ would put $e_0 \in X$ with $dQ_1(e_0) = 0$, contradiction. Hence $(M_2)_{00} \neq 0$ is the coefficient of $x_0^{N-1} x_1$ in $F$, so $[1:0]$ is a simple root. Conversely, if $F$ is squarefree, every pencil member $\lambda_0 M_1 + \lambda_1 M_2$ has corank $\le 1$ and at any root its kernel generator $e_0$ has $Q_2(e_0) \neq 0$, so $dQ_1(p), dQ_2(p)$ are linearly independent at every $p \in X$.

\emph{(2)} By~(1), each $L_j := \ker(\alpha_{j,0} M_1 + \alpha_{j,1} M_2) \subset L_{\mathrm{split}}^N$ is $1$-dimensional. For $i \neq j$ and $v_i \in L_i, v_j \in L_j$, invertibility of $\left(\begin{smallmatrix}\alpha_{i,0}&\alpha_{i,1}\\\alpha_{j,0}&\alpha_{j,1}\end{smallmatrix}\right)$ forces $v_j^\top M_1 v_i = v_j^\top M_2 v_i = 0$, while smoothness prevents $Q_1(v_i) = Q_2(v_i) = 0$. Thus $L_{\mathrm{split}}^N = \bigoplus_{j=1}^N L_j$ orthogonally for both $Q_1$ and $Q_2$, with $(Q_1(v_j), Q_2(v_j)) = (\alpha_{j,1} c_j, -\alpha_{j,0} c_j)$ for a unique $c_j \in L_{\mathrm{split}}^\times$. Picking one nonzero $v_{i_a} \in L_{i_a}(K_a)$ per orbit and setting $v_{\sigma(i_a)} := \sigma(v_{i_a})$ yields the trace-form equations over $k$.

\emph{(3)} For $n \ge 3$, $\Pic(X_{\bar{k}}) = \ZZ\cO_X(1)$ by the Lefschetz hyperplane theorem; for $n = 2$, $\omega_X^{-1} = \cO_X(1)$ is canonical. Hence every $\varphi \in \Aut_{\bar{k}}(X)$ extends uniquely to $\PGL_N(\bar{k})$ and acts on $\PP(I_2(X)) \cong \PP^1_{\bar{k}}$ permuting $V(F)$, giving $|H_0| \le N(N-1)(N-2)$. Elements of $\ker(\Aut_{\bar{k}}(X) \to H_0)$ preserve each $L_j$ and are diagonal $[\operatorname{diag}(t_1, \dots, t_N)]$ with $t_1^2 = \dots = t_N^2$ (since $N \ge 5$), yielding $\ker \cong (\ZZ/2\ZZ)^{n+2}$.
\end{proof}

\begin{lemma}[Exact height comparison for Legendre elliptic curves]\label{lem:legendre-ht}
Let $F$ be a number field and $\lambda \in F \setminus \{0, 1\}$. For the Legendre elliptic curve $E_\lambda : y^2 = x(x - 1)(x - \lambda)$ with $j(E_\lambda) = 256(\lambda^2 - \lambda + 1)^3 / (\lambda^2(\lambda - 1)^2)$, the absolute logarithmic Weil heights satisfy
\[
  h(\lambda) \le \frac{1}{6}\, h\big(j(E_\lambda)\big) + \frac{19}{6}\log 2.
\]
\end{lemma}

\begin{proof}
Set $u := \lambda(\lambda - 1) \in F \setminus \{0\}$, so $j(E_\lambda) = 256(u + 1)^3/u^2$.
\begin{itemize}[leftmargin=1.5em]
  \item At every non-archimedean place $v$: if $|u|_v > 1$ then $|u+1|_v = |u|_v$, and if $|u|_v \le 1$ then $\max(|u+1|_v, |u|_v) = 1$; hence $\max(|256(u+1)^3|_v, |u^2|_v) \ge |256|_v \max(1, |u|_v)^3$.
  \item At every archimedean place $v$: if $|u|_v \ge 2$ then $256|u+1|_v^3 \ge 32|u|_v^3$; if $\frac{1}{2} \le |u|_v < 2$ then $|u|_v^2 \ge \frac{1}{4} \ge \frac{1}{32}\max(1, |u|_v)^3$; if $|u|_v < \frac{1}{2}$ then $256|u+1|_v^3 > 32 > \max(1, |u|_v)^3$. Thus $\max(|256(u+1)^3|_v, |u^2|_v) \ge \frac{1}{32}\max(1, |u|_v)^3$.
\end{itemize}
Summing over all places $v$ and applying the product formula to $256$ gives $h(j(E_\lambda)) \ge 3h(u) - 13\log 2$. Similarly, $u = \lambda(\lambda - 1)$ satisfies $\max(1, |u|_v) = \max(1, |\lambda|_v)^2$ at finite places and $\max(1, |u|_v) \ge \frac{1}{4}\max(1, |\lambda|_v)^2$ at archimedean places, giving $h(u) \ge 2h(\lambda) - 2\log 2$. Combining yields $6h(\lambda) \le 3h(u) + 6\log 2 \le h(j(E_\lambda)) + 19\log 2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two-quadrics}]
Let $X = V(Q_1, Q_2) \in \cQ_n(K, S)$.

\emph{Step 1 (Discriminant binary form and splitting field $L_{\mathrm{split}}/K$).}
At every $v \notin S_0$, $\charac(k(v)) \neq 2$ and $X_{K_v}$ admits a smooth model $V(\cQ_1, \cQ_2)$ over $\cO_{K,v}$, whose reduced discriminant form $\bar{F}_v \in k(v)[x_0, x_1]$ is nonzero and separable of degree $N = n + 3$ by Lemma~\ref{lem:reid-diag}(1). Hence $L_{\mathrm{split}}/K$ is Galois of degree $\le (n+3)!$, unramified outside $S_0$, and~\eqref{eq:comp-disc} gives
\[
  \frac{\log|\Delta_{L_{\mathrm{split}}}|}{[L_{\mathrm{split}} : \QQ]} \le \cN_{K, S_0} + \log((n+3)!).
\]

\emph{Step 2 (Cross-ratio height bound via Legendre curves and sharp Szpiro).}
Let $\alpha_1, \dots, \alpha_N \in \PP^1(L_{\mathrm{split}})$ be the $N$ distinct roots of $F$, and put $S' := \{w \in M_{L_{\mathrm{split}}}^0 : w \mid v \in S_0\}$. Apply the unique $\PGL_2(L_{\mathrm{split}})$-map sending $(\alpha_1, \alpha_2, \alpha_3) \mapsto (0, 1, \infty)$ and let $\lambda_1, \dots, \lambda_n \in L_{\mathrm{split}} \setminus \{0, 1\}$ be the images of $\alpha_4, \dots, \alpha_N$. For any $w \notin S'$ above $v \notin S_0$, the global model and the smooth local model $V(\cQ_1, \cQ_2)$ over $\cO_{K,v}$ differ by an ambient coordinate change $A \in \GL_N(K_v)$ (multiplying $F(x_0, x_1) = \det(x_0 M_1 + x_1 M_2)$ by the nonzero square $(\det A)^2$, leaving $V(F) \subset \PP^1$ unchanged) together with a change of pencil basis in $\GL_2(K_v)$ (preserving cross-ratios). Hence $\lambda_i$ equals the cross-ratio of the corresponding roots of the local discriminant form $F_v \in \cO_{K,v}[x_0, x_1]$, which are pairwise distinct modulo $\fm_w$. For points $P_j \in \PP^1(\cO_w)$ distinct modulo $\fm_w$, every $2 \times 2$ determinant $[P_j, P_k]$ of primitive coordinates is a $w$-unit, so $v_w(\lambda_i) = v_w(\lambda_i - 1) = 0$ for all $w \notin S'$.

Thus the Legendre curve $E_{\lambda_i} : y^2 = x(x - 1)(x - \lambda_i)$ ($\Delta = 16\lambda_i^2(\lambda_i - 1)^2$) has good reduction outside $S'$, giving $c_{\mathrm{tame}}(E_{\lambda_i}) \le \frac{2}{[L_{\mathrm{split}}:\QQ]}\sum_{w \in S'} \log Nw \le \frac{2}{D}\sum_{v \in S_0} \log Nv \le 2\cN_{K, S_0}$. Applying~\eqref{eq:prior-szpiro} at $m_0 = 0$ (slope $7$, degree $\le D_{\mathrm{split}}$) yields
\[
  h\big(j(E_{\lambda_i})\big) \le 7\left(2\cN_{K, S_0} + \frac{\log|\Delta_{L_{\mathrm{split}}}|}{[L_{\mathrm{split}} : \QQ]}\right) + C_{\mathrm{Szp}}(D_{\mathrm{split}}, 0).
\]
Combining with Step~1 and Lemma~\ref{lem:legendre-ht} proves $h(\lambda_i) \le H_\lambda(n; K, S)$. Note that because $\lambda_i + (1 - \lambda_i) = 1$ is a two-variable $S'$-unit equation over $L_{\mathrm{split}}$, Gy\H{o}ry--Yu~\cite{GY06} already yields an effective bound on $h(\lambda_i)$ that grows exponentially in the logarithmic conductor $\cN_{K, S_0}$, while Evertse~\cite{Eve84} gives an explicit (height-ineffective) bound on the number of solutions over $L_{\mathrm{split}}$; the sharp Szpiro inequality~\eqref{eq:prior-szpiro} sharpens the cross-ratio height dependence on $\cN_{K, S_0}$ to linear, whereas the constructions in Steps~1, 3, and~4 below use no additional input from~\cite{Alp26} and accept any supplied cross-ratio height bound $H_\lambda$ (e.g., from~\cite{GY06}). (For odd $n = 2g - 1 \ge 3$, Reid's hyperelliptic curve $y^2 = F(x_0, x_1)$ of genus $g = (n+1)/2 \ge 2$ also has good reduction outside $S_0$; the Legendre cross-ratio route handles both even and odd $n \ge 2$ uniformly.)

\emph{Step 3 (Galois descent of $F$ to $\PP^1_K$ with explicit height bound).}
Set $F_{\mathrm{norm}}(x_0, x_1) := x_0 x_1(x_0 - x_1)\prod_{i=1}^n (x_0 - \lambda_i x_1) \in L_{\mathrm{split}}[x_0, x_1]$, $D_{\mathrm{norm}} := V(F_{\mathrm{norm}}) = \{0, 1, \infty, \lambda_1, \dots, \lambda_n\}$, and let $g \in \PGL_2(L_{\mathrm{split}})$ carry $V(F)$ to $D_{\mathrm{norm}}$. For each $\sigma \in \Gamma := \Gal(L_{\mathrm{split}}/K)$, $u_\sigma := g \circ \sigma(g)^{-1} \in \PGL_2(L_{\mathrm{split}})$ satisfies $u_{\sigma\tau} = u_\sigma\,\sigma(u_\tau)$ and maps $\sigma(D_{\mathrm{norm}})$ bijectively onto $D_{\mathrm{norm}}$. Determined by the images of $0, 1, \infty$, each $u_\sigma$ has at most $(n+3)(n+2)(n+1)$ choices, with representative matrix entries given by cross-ratios of points in $D_{\mathrm{norm}} \cup \sigma(D_{\mathrm{norm}})$ of height at most $4H_\lambda + 4\log 2$. Since $\Gamma$ has at most $\lceil \log_2((n+3)!)\rceil + 1$ generators, there are at most $((n+3)(n+2)(n+1))^{\lceil \log_2((n+3)!)\rceil + 1}$ descent cocycles $(u_\sigma)_\sigma$, determining $(\PP^1_K, V(F))$ up to $K$-isomorphism.

In the faithful $3$-dimensional adjoint representation of $\PGL_2$ on $\mathfrak{sl}_2$ preserving $Q_{\det}(M) = -\det(M)$, $\Ad(u_\sigma)$ is a $\GL_3(L_{\mathrm{split}})$-valued $1$-cocycle with entries of height at most $12H_\lambda + 15\log 2$. Let $\theta_1, \dots, \theta_{m_\Gamma}$ ($m_\Gamma = [L_{\mathrm{split}} : K]$) be a $K$-basis of $L_{\mathrm{split}}$ of explicitly bounded height (via Minkowski's Second Theorem on $\cO_{L_{\mathrm{split}}}$, as in~\cite[Lemma~2.2]{Goe26a}), and evaluate $A(B) := \sum_{\sigma \in \Gamma} \Ad(u_\sigma)\,\sigma(B)$ on $B = \sum_{k=1}^{m_\Gamma} \theta_k B_k$ ($B_k \in M_3(K)$). By Dedekind--Artin linear independence, $(B_k)_k \mapsto \det A(B)$ is a nonzero degree-$3$ polynomial in $9m_\Gamma$ variables, hence nonvanishing at some point of $\{0, 1, 2, 3\}^{9m_\Gamma}$ by the Schwartz--Zippel lemma. Thus $Q_{\det}$ descends to an explicit ternary quadratic form $Q_K$ over $K$ of explicitly bounded height; because $u_\sigma = g \circ \sigma(g)^{-1}$ is a coboundary in $H^1(G_K, \PGL_2)$ (descending the twist back to $\PP^1_K$), the conic $V(Q_K)$ is $K$-isomorphic to $\PP^1_K$ and therefore isotropic over $K$. By Vaaler's effective Cassels bound~\cite[Theorem~1]{Vaa87} (cf.~\cite{Rag75}), $Q_K$ admits a nonzero $K$-rational zero $p_0 \in K^3$ of explicitly bounded height; stereographic projection from $p_0$ gives an explicit isomorphism $V(Q_K) \cong \PP^1_K$ and a deterministically chosen $K$-model $F_K(x_0, x_1) \in K[x_0, x_1]$ of $V(F)$ (depending solely on $(L_{\mathrm{split}}, (\lambda_i), (u_\sigma))$, independently of $X$) of explicitly computable projective height $\le H_F(n; K, S)$, with roots $\alpha_{i_a} \in \PP^1(K_a)$ of explicitly bounded height.

\emph{Step 4 (Selmer classification of diagonal scalars, bad places $S_F^+$, class-group rescaling, explicit height bound, and final count).}
Fix $F_K(x_0, x_1) = \sum_{j=0}^N a_j x_0^{N-j} x_1^j \in K[x_0, x_1]$ from Step~3, determining the $\Gamma$-orbits $\cO_1, \dots, \cO_t$, intermediate fields $K_a = K(\alpha_{i_a})$, and canonical homogeneous root representatives $(\alpha_{i_a, 0}, \alpha_{i_a, 1}) := (\alpha_{i_a}, 1)$ for each finite root $\alpha_{i_a} \in K_a$ and $(1, 0)$ for $\infty = [1:0]$ (if present). By Lemma~\ref{lem:reid-diag}(2), $X \subset \PP^{n+2}_K$ is $K$-isomorphic to $V(\sum_a \Tr_{K_a/K}(\alpha_{i_a, 1} c_a z_a^2), \sum_a \Tr_{K_a/K}(-\alpha_{i_a, 0} c_a z_a^2))$ for $c_a \in K_a^\times$, unique up to squares in $(K_a^\times)^2$ and simultaneous scaling by $\gamma \in K^\times$.

For each place $v$ of $K$, write $\|x\|_v := |x|_v^{n_v}$ for the normalized absolute value satisfying the product formula $\prod_v \|x\|_v = 1$ ($x \in K^\times$) and $\sum_v \log\max_j \|a_j\|_v = D\, h_{\mathrm{Weil}}^\infty(F_K)$ (so $\|x\|_v = (Nv)^{-\ord_v(x)}$ at finite $v$ and $\|x\|_v = |\sigma_v(x)|^{n_v}$ with $n_v \in \{1, 2\}$, $\sum_{v \mid \infty} n_v = D$ at archimedean $v$). Let $S_F$ be the set of finite places $v \notin S_0$ where the roots of $F_K$ (in primitive coordinates) fail to stay distinct modulo $\fm_v$, and let $j_0 \in \{0, 1\}$ be the smallest index with $a_{j_0} \neq 0$ (since $F_K$ is separable, at most one of $a_0, a_1$ vanishes); define
\[
  S_{\mathrm{lead}} := \big\{v \in M_K^0 \setminus S_0 : \|a_{j_0}\|_v < \max_{0 \le j \le N} \|a_j\|_v\big\},
  \qquad
  S_F^+ := S_F \cup S_{\mathrm{lead}}.
\]
The universal discriminant $\Disc \in \ZZ[a_0, \dots, a_N]$ is an integral homogeneous polynomial of degree $2N - 2 = 2n + 4$ satisfying $N^{N-2}\Disc(F_K) = \pm\Res(\partial_{x_0} F_K, \partial_{x_1} F_K)$, so at every finite place $v$ we have $\|\Disc(F_K)\|_v \le (\max_j \|a_j\|_v)^{2N-2}$ (with strict inequality $\|\Disc(F_K)\|_v \le (Nv)^{-1}(\max_j \|a_j\|_v)^{2N-2}$ for every $v \in S_F$). At every archimedean place $v$, Hadamard's inequality on the $(2N - 2) \times (2N - 2)$ Sylvester matrix gives $\|\Disc(F_K)\|_v \le \|\Res(\partial_{x_0} F_K, \partial_{x_1} F_K)\|_v \le N^{\frac{3}{2} n_v (2N-2)} (\max_j \|a_j\|_v)^{2N-2}$. Taking logarithms and applying the product formula $\prod_v \|\Disc(F_K)\|_v = 1$ and $\prod_v \|a_{j_0}\|_v = 1$ yields the two scale-invariant bounds
\begin{align*}
  \sum_{v \in S_F} \log Nv &\le \sum_{v \text{ fin}} \log\!\left(\frac{(\max_j \|a_j\|_v)^{2N-2}}{\|\Disc(F_K)\|_v}\right) \\
  &= \sum_{v \mid \infty} \log\!\left(\frac{\|\Disc(F_K)\|_v}{(\max_j \|a_j\|_v)^{2N-2}}\right) + (2N - 2)\sum_v \log\max_j \|a_j\|_v \\
  &\le D\big((2n+4) H_F(n; K, S) + 3(n+2)\log(n+3)\big), \\
  \sum_{v \in S_{\mathrm{lead}}} \log Nv &\le \sum_{v \text{ fin}} \log\!\left(\frac{\max_j \|a_j\|_v}{\|a_{j_0}\|_v}\right) \\
  &= \sum_{v \mid \infty} \log\!\left(\frac{\|a_{j_0}\|_v}{\max_j \|a_j\|_v}\right) + \sum_v \log\max_j \|a_j\|_v \le D\, H_F(n; K, S).
\end{align*}
Summing gives $\sum_{v \in S_F^+} \log Nv \le D\big((2n+5)H_F(n; K, S) + 3(n+2)\log(n+3)\big)$, whence $|S_F^+| \le B_F(n; K, S)$. Set $S_{\mathrm{Mink}}' := S_{\mathrm{Mink}} \cup S_F^+$, so $|S_{\mathrm{Mink}}'| \le |S_{\mathrm{Mink}}| + B_F(n; K, S)$.

For every $v \notin S_0 \cup S_F^+$, $\|a_{j_0}\|_v = \max_j \|a_j\|_v$ makes $a_{j_0}^{-1} F_K$ (or $a_{j_0}^{-1} F_K/x_1$ if $j_0 = 1$) monic over $\cO_{K,v}$, so every finite root $\alpha_{i_a}$ is $w$-integral for all $w \mid v$ and $(\alpha_{i_a, 0}, \alpha_{i_a, 1})$ is primitive over $\cO_{K_a, w}$ (zero valuation shift). Moreover, both the roots of $F_K$ and those of the smooth local model $V(\cQ_1, \cQ_2)$ over $\cO_{K,v}$ are pairwise distinct modulo $\fm_v$, so the local change of pencil basis lies in $K_v^\times \cdot \GL_2(\cO_{K,v})$ ($a_v A_0$ with $A_0 \in \GL_2(\cO_{K,v})$), and the $1$-dimensional kernels $\ker(\cM(\alpha_j))$ are free rank-$1$ direct summands over $\cO_{L_{\mathrm{split}}, w}$ ($w \mid v$). Since $L_{\mathrm{split}}/K$ is unramified outside $S_0$, we have $e(w \mid v) = 1$ (and $e(w \mid w_{K_a}) = 1$), so comparing diagonal entries gives $v_w(c_a) \equiv \ord_v(a_v) \pmod 2$ for all $a$ and $w \mid v$. Choosing by Minkowski's theorem an integral ideal $\fb$ in $[\fa]^{-1} \in \Cl(K)$ (for $\fa := \prod_{v \notin S_0 \cup S_F^+} \fp_v^{\ord_v(a_v) \bmod 2}$) with $N(\fb) \le \sqrt{|\Delta_K|}$ gives $\fa\fb = (\gamma)$ ($\gamma \in K^\times$); rescaling all $c_a$ by $\gamma^{-1}$ ensures $2 \mid v_w(\gamma^{-1} c_a)$ outside $S_{K_a, \mathrm{Mink}}' := \{w \in M_{K_a}^0 : w \mid v \in S_{\mathrm{Mink}}'\}$.

Hence each $c_a$ represents a class in the finite $2$-Selmer group $K_a(S_{K_a, \mathrm{Mink}}', 2)$, which by Dirichlet's $S$-unit theorem satisfies
\[
  |K_a(S_{K_a, \mathrm{Mink}}', 2)| \le 2^{|S_{K_a, \mathrm{Mink}}'| + [K_a : \QQ]} h(K_a) \le 2^{(|S_{\mathrm{Mink}}| + B_F(n; K, S))(n+3)! + D_{\mathrm{split}}}\, h_{\max}(K, S_0, n).
\]
To obtain an explicit closed-form height bound on a representative $c_a' \in \cO_{K_a} \setminus \{0\}$ of $[c_a] \in K_a(S_{K_a, \mathrm{Mink}}', 2)$: if $c_a \in (K_a^\times)^2$, take $c_a' := 1$; otherwise $E_a := K_a(\sqrt{c_a})$ is a quadratic (Galois) extension of $K_a$ unramified outside $S_{K_a, \mathrm{Mink}}'$, so~\eqref{eq:comp-disc} bounds $|\Delta_{E_a}| \le \exp\big(2[K_a:\QQ](\cN_{K_a, S_{K_a, \mathrm{Mink}}'} + \log 2)\big)$ explicitly in terms of $(n, K, S)$ (using the explicit sum bound on $S_F^+$ above and $\sum_{v \in S_{\mathrm{Mink}}} \log Nv \le \sum_{v \in S_0} \log Nv + 2D\sqrt{|\Delta_K|}$ by Chebyshev's bound $\vartheta(x) < 2x$). By Minkowski's Second Theorem on $\cO_{E_a}$ (as in~\cite[Lemma~2.2]{Goe26a}), there exists an algebraic integer $\omega \in \cO_{E_a} \setminus K_a$ with $|\sigma(\omega)| \le B_a := (4[K_a:\QQ])^{[K_a:\QQ]}\sqrt{|\Delta_{E_a}|}$ for all embeddings $\sigma : E_a \hookrightarrow \CC$. Letting $\tau$ be the nontrivial automorphism of $E_a/K_a$, the nonzero element $\eta := \omega - \tau(\omega) \in \cO_{E_a}$ satisfies $\tau(\eta) = -\eta$, so $c_a' := \eta^2 \in \cO_{K_a} \setminus \{0\}$ lies in the exact same square class $[c_a] \in K_a^\times/(K_a^\times)^2$ and satisfies $h(c_a') \le 2\log(2B_a)$.

Expanding $\sum_a \Tr_{K_a/K}(\alpha_{i_a, 1} c_a' z_a^2)$ and $\sum_a \Tr_{K_a/K}(-\alpha_{i_a, 0} c_a' z_a^2)$ in a bounded-height $K$-basis of $K_a$ (supplied by Minkowski's Second Theorem on $\cO_{K_a}$) produces defining quadrics over $K$ of projective logarithmic height bounded explicitly by a computable function $H_{\mathrm{quad}, K}(n; K, S)$ depending solely on $(n, K, S)$, and splitting these same trace forms directly over $L_{\mathrm{split}}$ yields diagonal quadrics whose nonzero coefficients are the Galois conjugates $\sigma(\alpha_{i_a, 1} c_a')$ and $\sigma(-\alpha_{i_a, 0} c_a')$ ($\sigma : K_a \hookrightarrow L_{\mathrm{split}}$), immediately giving the explicit split-field height bound $H_{\mathrm{quad}, L_{\mathrm{split}}}(n; K, S)$ and proving Part~(1).

Multiplying the counts of $L_{\mathrm{split}}$ (Section~\ref{subsec:companion}(2)), $(\lambda_1, \dots, \lambda_n)$ (\eqref{eq:comp-northcott} on $\PP^1(L_{\mathrm{split}})$), descent cocycles $(u_\sigma)_\sigma$, and $(c_1, \dots, c_t)$ ($t \le n + 3$) proves Part~(2).
\end{proof}

\section{Discussion}\label{sec:discussion}

Our theorems establish effective and quantitative Shafarevich bounds for polarized (and quasi-polarized) K3 surfaces, \emph{unpolarized} Enriques surfaces, polarized hyperk\"ahler varieties of $K3^{[n]}$- and $\Kum_n$-type, and Fano smooth complete intersections of two quadrics. Two natural open frontiers remain for \emph{unpolarized} K3 surfaces and \emph{unpolarized} hyperk\"ahler varieties.

For Enriques surfaces, Proposition~\ref{prop:enr-qpol} succeeded because the numerical lattice $E_{10}$ is fixed independently of the surface, yielding an absolute bound $D_{\mathrm{Enr}}$ for a $G_K$-invariant big-and-nef class. For K3 surfaces, by contrast, the Picard lattice $\Pic(X_{\overline{K}})$ varies in rank from $1$ to $20$ and can have arbitrarily large discriminant, so qualitative unpolarized Shafarevich finiteness~\cite{She17,Tak20} relies on the Kawamata--Morrison cone conjecture and finiteness of $\Aut(X_{\overline{K}})$-orbits on the ample cone without an effective bound on the minimal polarization degree. Because Theorem~\ref{thm:k3} is already completely effective in the degree $2d$ and the conductor $\cN_{K, S}$, any effective bound on the minimal degree of a $G_K$-invariant polarization in terms of $(D, \cN_{K, S})$ would immediately yield an effective unpolarized Shafarevich count for K3 surfaces; we conjecture that the exponential-in-$\cN_{K, S}$ (polynomial-in-conductor) rate of Theorem~\ref{thm:enriques} persists.

\begin{conjecture}[Effective unpolarized Shafarevich conjecture for K3 surfaces]\label{conj:unpol-k3}
There exists an explicitly computable function $\Phi_{\mathrm{K3}}^{\mathrm{unpol}}(D)$ of $D \in \ZZ_{\ge 1}$ alone such that for every number field $K$ of degree $D = [K:\QQ]$ and every finite set $S \subset M_K^0$, the number of $K$-isomorphism classes of unpolarized K3 surfaces $X/K$ with good reduction outside $S$ satisfies
\[
  \#\bigl\{X/K \text{ K3 surface with good reduction outside } S\bigr\}/\!\cong_K
  \;\le\;
  \exp\!\bigl(\Phi_{\mathrm{K3}}^{\mathrm{unpol}}(D) \cdot \cN_{K, S}\bigr).
\]
\end{conjecture}

The same phenomenon governs higher-dimensional hyperk\"ahler varieties: qualitative unpolarized Shafarevich finiteness~\cite{FLTZ26} passes through the cone conjecture and birational equivalence classes, whereas Theorem~\ref{thm:hk} makes the polarized problem completely explicit once the BBF degree $2d$ is bounded (under the smooth proper polarized model hypothesis of Theorem~\ref{thm:hk}). Moreover, while Theorem~\ref{thm:dsp} and Lemma~\ref{lem:spin-cong} already hold for every signature-$(m, 2)$ lattice, extending Theorem~\ref{thm:hk} beyond the $K3^{[n]}$ and $\Kum_n$ series to the two sporadic O'Grady deformation types $\mathrm{OG}_6$ and $\mathrm{OG}_{10}$ involves supplying the corresponding orbit representatives, explicit monodromy gluing indices in Lemma~\ref{lem:hk-orbits}, deformation-invariant bounds on $|\Aut_0(X_\CC)|$, and the corresponding period-map descent input. Removing the polarization hypothesis altogether motivates the following higher-dimensional analogue of Conjecture~\ref{conj:unpol-k3}.

\begin{conjecture}[Effective unpolarized Shafarevich conjecture for hyperk\"ahler varieties]\label{conj:unpol-hk}
For every deformation type $\tau$ of projective hyperk\"ahler varieties (in particular $\tau \in \{K3^{[n]}, \Kum_n, \mathrm{OG}_6, \mathrm{OG}_{10}\}$) and every integer $D \ge 1$, there exists an explicitly computable function $\Phi_\tau^{\mathrm{unpol}}(D)$ such that for every number field $K$ of degree $D$ and every finite set $S \subset M_K^0$, the number of $K$-isomorphism classes of unpolarized projective hyperk\"ahler varieties $X/K$ of deformation type $\tau$ admitting a smooth proper model over $\cO_{K, S}$ is at most $\exp(\Phi_\tau^{\mathrm{unpol}}(D)\cdot \cN_{K, S})$.
\end{conjecture}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\end{document}